\documentclass[11pt,letterpaper]{article}
\usepackage[margin=.93in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Q}{\mathbb Q}
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{fieldthm}{Corollary B}

\newtheorem*{mainresult}{Theorem}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\pa}{\mathfrak p}
\newcommand{\qqI}{\mathfrak q}
\newcommand{\pr}{\mathop{\rm Pr}}
\newcommand{\Grad}{\nabla}
\numberwithin{equation}{section}
\hypersetup{pdftitle={A structural theorem for tight Szemerédi--Trotter configurations},bookmarksnumbered=true}
\definecolor{stepink}{RGB}{19,63,87}
\newcommand{\proofstep}[2]{%
  \clearpage\phantomsection
  \addcontentsline{toc}{part}{Step #1\texorpdfstring{\quad}{ }#2}%
  \markright{Step #1\quad #2}%
  \noindent{\color{stepink}\large\bfseries Step #1\par}
  \vspace{2pt}\noindent{\huge\bfseries #2\par}
  \vspace{4pt}\hrule height .5pt\vspace{9pt}\noindent\ignorespaces}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.35em}{2em}}
\renewcommand*\l@part[2]{\addpenalty{-\@highpenalty}%
  \vskip .72em plus .2em\relax
  \begingroup\parindent\z@\rightskip\@pnumwidth
  \parfillskip-\@pnumwidth\bfseries\color{stepink}%
  #1\nobreak\hfill\nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries A structural theorem for tight\\[4pt] Szemerédi--Trotter configurations}
\end{center}
\begin{abstract}
We propose a proof of an inverse theorem for the Szemerédi--Trotter bound in the range
where the mixed term dominates. If $n$ real points and $m$ real lines determine more than
$\epsilon m^{2/3}n^{2/3}$ incidences, two dual projective boxes over a number field capture
a positive fraction of the points, lines and incidences. Projective rigidity and an estimate
for the number of points in a real disk bound the field degree. We then use congruences to
bound the heights of the coordinates and construct the boxes with prescribed side lengths.
\end{abstract}

\paragraph{Definitions.}
Embed the affine plane by $(x,y)\mapsto[x:y:1]$. For nonzero columns $v,w\in\R^3$ write
$[v]$ for the projective point represented by $v$ and $\ell_w$ for the projective line
$\{[v]:w^{\mathsf T}v=0\}$. Both notations always require a nonzero representative.
An \emph{incidence} between a point set $\cP$ and a line set $\cL$ is a pair
$(p,\ell)\in\cP\times\cL$ with $p\in\ell$. Write $I(\cP,\cL)$ for the number of incidences.

We use a quantitative version of Currier's nice bases \cite[p.~2]{Currier}.
A \emph{real $K$-nice basis} is a $\Q$-linearly independent list
$\Lambda=(\lambda_1,\ldots,\lambda_d)$ in $\R$ with $1\le d\le K$ and
\[
 \lambda_i\lambda_j=\sum_{k=1}^d c_{ijk}\lambda_k,\qquad
 c_{ijk}\in\Z,\quad |c_{ijk}|\le K .
\]
For $U\ge1$ put
\[
 G_U(\Lambda)=\bigg\{\sum_{i=1}^d a_i\lambda_i:
                  a_i\in\Z,\ |a_i|\le U^{1/d}\bigg\}.
\]

\begin{mainresult}
For all $\epsilon>0$, there exists $K\geq 1$ with the following property.
Let $\cP$ be a set of $n$ points and $\cL$ be a set of $m$ lines in $\R^2$, where
\[
 Km^{1/2}<n<m^2/K \qquad\text{and}\qquad I(\cP,\cL)>\epsilon m^{2/3}n^{2/3}.
\]
There exist a real $K$-nice basis $\Lambda$, parameters $X,Y,Z,A,B,C\geq 1$ which satisfy
\[
 XYZ=n \qquad\text{and}\qquad ABC=m \qquad\text{and}\qquad XA=YB=ZC=m^{1/3}n^{1/3},
\]
and a matrix $M\in\GL_3(\R)$ such that the following holds.
Let $\cP'\subseteq\cP$ be the set of points of the form $[Mp]$ for
$p\in G_X(\Lambda)\times G_Y(\Lambda)\times G_Z(\Lambda)$ and let
$\cL'\subseteq\cL$ be the set of lines of the form $\ell_{(M^{-1})^\intercal q}$ for
$q\in G_A(\Lambda)\times G_B(\Lambda)\times G_C(\Lambda)$. Then
\[
 |\cP'|\geq n/K \qquad\text{and}\qquad |\cL'|\geq m/K \qquad\text{and}\qquad
 I(\cP',\cL')\geq m^{2/3}n^{2/3}/K .
\]
\end{mainresult}

\clearpage
\begingroup
\small
\tableofcontents
\medskip

\paragraph{Parameters and conventions.}
In the proof we write $P,L$ for point and line sets and $M^{-\mathsf T}=(M^{-1})^\intercal$.
For the original sizes $n,m$ put
\[
 T=(nm)^{1/3},\qquad r=T^2/m,\quad s=T^2/n,\qquad
 T=rs,\quad n=r^2s,\quad m=rs^2 .
\]
We write $A\lesssim B$ if $A\le CB$ for an absolute constant $C$, and $\lesssim_\theta$ for
dependence on $\theta$. The symbol $\asymp$ denotes bounds in both directions. When hypotheses
or parameters are fixed for a whole argument we state the permitted dependencies there. All
logarithms are natural.

We repeatedly use the real Szemerédi--Trotter theorem \cite{ST},
\[
 I(P,L)\lesssim |P|^{2/3}|L|^{2/3}+|P|+|L| .
\]
In particular, on $k$ points the lines containing at least $h\ge2$ points number
$O(k^2/h^3+k/h)$ and carry $O(k^2/h^2+k)$ incidences. Apply the incidence bound to these lines,
using the pair bound for bounded $h$. All upper bounds apply to prescribed subsets of the
incidences. One can interchange points and lines by projective duality.

\endgroup
\clearpage
\section*{The inverse problem and unit distances}
\addcontentsline{toc}{section}{The inverse problem and unit distances}
Guth and Silier \cite{GS} constructed sharp examples for the Szemerédi--Trotter theorem
by taking Cartesian products of generalized arithmetic progressions in real quadratic
fields. Currier \cite{CurrierMore,Currier} gave analogous constructions over number fields
of arbitrary degree. The inverse problem asks how much of this product structure is
forced by $\epsilon T^2$ incidences. For $m=n$, Dasu, Sheffer and Shen
\cite[Problem~2]{DSS} asked whether the point set of every sharp example is, up to simple
transformations, a product of two generalized arithmetic progressions of bounded rank.

For certain Cartesian products, Sheffer and Silier \cite{SS} found large families of
parallel or concurrent lines. Katz and Silier \cite{KS} used cell decompositions to
describe large subconfigurations for $m=n$.

Our theorem gives a projective version of this product structure. After applying $M^{-1}$,
the affine part of the point box consists of pairs $(u/w,v/w)$ with $u\in G_X(\Lambda)$,
$v\in G_Y(\Lambda)$ and $0\ne w\in G_Z(\Lambda)$. Each fixed denominator gives a Cartesian
product. The same basis controls the line coefficients, and the two boxes together
capture a positive fraction of the incidences.

To bound the heights of the coordinates, we compare distances at all places of the field.
OpenAI's use of the product formula for unit distances \cite[Section~4]{OpenAI}
motivated this comparison. We use no theorem from that paper. Here the minors of two
point representatives define their joining line and detect congruences between the
points, giving the height identity \eqref{join:identity}.

\section*{How the proof fits together}
\addcontentsline{toc}{section}{How the proof fits together}
Suppose the theorem fails for fixed $\epsilon$ along a sequence with $K\to\infty$.
Then $r,s\to\infty$ since $r^3=n^2/m$ and $s^3=m^2/n$. It suffices to construct the
boxes with a fixed constant on a subsequence.

\begingroup
\newcommand{\outlineitem}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\outlineitem{1. Projective rigidity.}
A realization assigns new coordinates to the vertices while preserving the prescribed
incidences. A weighted incidence bound shows that two sufficiently close complex
realizations agree up to a projectivity on most of the graph (Theorem~\ref{rig:main}).

\outlineitem{2. Choice of coordinates.}
With the weights fixed, we choose coordinates at each place so
that sufficiently small balls and strips carry arbitrarily little mass (Theorem~\ref{twostage:main}).

\outlineitem{3. The field degree.}
Most real points have only $O(s)$ neighbors within distance $1/r$
(Theorem~\ref{heat:main}). Using a grid at this scale, we cover the complex realizations by boundedly
many neighborhoods. Step 1 bounds the number of projective classes, and field
embeddings give a degree bound.

\outlineitem{4. Heights and short pairs.}
Suppose a fixed upper quantile $E$ of the logarithmic excess of
$H,H^*$ over $n^{1/3},m^{1/3}$ tends to infinity. For many pairs $p,q$ with join $\ell$ we obtain
\[
 \log\frac{H(p)H(q)}{H^*(\ell)}
    =\sum_v d_v\log\frac1{\operatorname{dist}_v(p,q)}
    \ \ge\ \log r+E .
\]
The equality follows from the exterior product and product formula, with $d_v$ the
local degree. Step 3 gives pairs for which the real drawing contributes $\log r+o(E)$.
Comparing realizations at the other places forces the excess to come from large primes.

\outlineitem{5. Counting congruences.}
Many points in a small square share a reduction. Lemma~\ref{collision:nearby}
bounds a weighted sum of squares of the fractions of lines whose reductions pass through these points.

\outlineitem{6. The contradiction.}
Enlarge a disk until a residue class has density about $\alpha$.
Counting incidences gives a lower bound of order $\sqrt\alpha$ for the average
line fraction in Step 5. Each of arbitrarily many density levels contributes order $nE$
to a sum bounded by $O(nE)$.

\outlineitem{7. Exact widths.}
Bounded excess bounds the discriminant by Theorem~\ref{disc:main}.
Dual lattices produce the boxes, and one common congruence absorbs the constant
factors in their widths.
\par\endgroup

\clearpage\pagestyle{myheadings}

\proofstep{1}{Projective rigidity}
Our first goal is local uniqueness. Give the incidences a probability law for which a norm
inequality is almost sharp on constants. After balancing a realization, the incidence equations
force equality in the second variation of that inequality. Its third variation then rules out
motions other than projectivities. The precise conclusion is Theorem~\ref{rig:main}.

\section{Choosing weights on the incidence graph}\label{sec:weights}
Consider a sequence of real configurations with $r,s\to\infty$ and at least $\epsilon T^2$
prescribed incidences. We may prescribe just a subset of all incidences and use the full graph
for upper bounds. The sizes $n,m$ may be upper bounds, by padding with isolated vertices. These
have zero incidence probability. Real projective configurations may always be put in an affine
chart avoiding the finitely many points at infinity.

\paragraph{The two limits.}
Write $N$ for the input index and $j$ for the stage at which we choose weights. First take
$N\to\infty$ with $j$ fixed, and only then take $j\to\infty$. At stage $j$ each incidence has
probability at most $C_j/T^2$, so a fixed positive probability gives a fixed positive fraction
of $T^2$ incidences. Increasing $j$ improves the norm inequality. We must keep these two uses
separate.

\paragraph{Choice of the weights.}
Write $\mathbb E_P,\mathbb E_L$ for uniform averages over the two vertex sets. For each integer
$B\ge1$ let $M_B$ be the maximum of
\[
 T^{-2}\sum_{p\in\ell} a(p)b(\ell),\qquad
 0\le a,b\le B,\qquad
 \mathbb E_P a^{3/2}\le1,\quad \mathbb E_L b^{3/2}\le1 .
\]
Here and below sums over $p\in\ell$ range only over input incidences. Passing to a subsequence,
assume that each $M_B$ has a limit $m_B$. In fact
\[
 \epsilon\le m_B\lesssim (1+\log B)^{2/3}.
\]
For the upper bound group the values of $a$ into $[0,1]$ and the dyadic intervals
$(2^{i-1},2^i]$, and similarly for $b$. For a group of relative size $\alpha_i$ and upper
endpoint $A_i$ we have $\sum_i A_i^{3/2}\alpha_i\lesssim 1$. Apply the Szemerédi--Trotter
theorem \cite{ST} to each pair of groups. The linear terms tend to zero for fixed $B$, and the
mixed term gives the product of $\sum_i A_i\alpha_i^{2/3}\lesssim(1+\log B)^{1/3}$ and the
corresponding sum for $b$.

For each integer $j\ge 2$ choose a fixed integer $B_j$ such that $m_{jB_j}\le(1+1/j)m_{B_j}$.
Otherwise iteration at the powers of $j$ contradicts the growth bound. At stage $j$ choose
maximizing $a,b$ at cutoff $B_j$, and take the input size sufficiently far out that
$M_{jB_j}\le(1+2/j)M_{B_j}$. Define a probability law on incidences by
\[
 \omega(p,\ell)=\frac{\mathbf1_{p\in\ell}\,a(p)b(\ell)}{T^2 M_{B_j}} .
\]
Write $\mu,\kappa$ for its marginals on points and lines. Errors tending to zero as
$j\to\infty$ must be uniform for all sufficiently late inputs at each $j$. We can test this by
taking diagonal sequences with $j\to\infty$ and arbitrarily late inputs at each $j$.

\begin{lemma}\label{lem:weights}
For all functions $f$ on points and $g$ on lines with $|f|,|g|\le1$,
\[
 |\mathbb E_\omega fg|\le
 \|f\|_{L^{3/2}(\mu)}\|g\|_{L^{3/2}(\kappa)}+o(1).
\]
For fixed $j$ every incidence has mass at most $C_j/T^2$. At this fixed stage a family of
$o(n)$ points or $o(m)$ lines has marginal mass $o(1)$ as the input size tends to infinity. The
same holds for any collinear point set and any concurrent line set.
\end{lemma}
\begin{proof}
Let $\mu_0(p)=a(p)^{3/2}/n$ and $\kappa_0(\ell)=b(\ell)^{3/2}/m$. These measures have mass at
most one. Multiply $a$ by $|f|/\max(\|f\|_{L^{3/2}(\mu_0)},1/j)$ and do the same for $b$ and
$g$. The new weights are admissible at cutoff $jB_j$, so the desired inequality holds with the
two measures $\mu_0,\kappa_0$ and error $O(1/j)$. In particular these measures have total mass
$1-o(1)$. Substitute $g=1$, $f=(1+t\mathbf1_E)/(1+t)$ with $0<t<1$. Taylor expansion gives
$\mu(E)\le\mu_0(E)+O(t+(jt)^{-1})$ uniformly in $E$. Use $t=j^{-1/2}$ and then complements.
This proves total variation convergence to the actual marginal, and the same proof works on the
line side. The bound on a single incidence is immediate from $M_{B_j}\ge\epsilon$. The
remaining claims follow from the incidence bound, Szemerédi--Trotter and the elementary bound
$n+m$ for incidences involving a collinear point set or concurrent line set.
\end{proof}

\section{Balancing and local uniqueness}\label{sec:rigidity}

For each index $j$, let $P_j$ and $L_j$ be finite sets and let $\omega_j$ be
a probability measure on $P_j\times L_j$. Its marginals are $\mu_j,\kappa_j$.
We omit the index where convenient and discard vertices of zero marginal mass.
For a pair of vertex subsets $U=(A,B)$ write $|U|_*=\mu(A)+\kappa(B)$,
and write $\omega(A,B)$ for their joint probability.
Throughout this section assume
\begin{align}
 \max_p\mu(p)+\max_\ell\kappa(\ell)&=o(1), \label{rig:atoms}\\
 \E_\omega f(p)g(\ell)&\le
 \|f\|_{L^{3/2}(\mu)}\|g\|_{L^{3/2}(\kappa)}+o(1)
 \label{rig:endpoint}
\end{align}
for every sequence of uniformly bounded nonnegative test functions $f,g$.
In particular the additive error on indicator functions is uniform in the
two sets. The prescribed incidences are the pairs of positive joint probability.

\paragraph{Realizations and distance.}
We use unit columns $x_p,y_\ell\in\C^3$ to represent a point and the
Hermitian normal to a line. Thus a line with row of coefficients $a$
has normal $a^*/\|a\|$. A realization satisfies $y_\ell^*x_p=0$
on every prescribed incidence. It is injective if the projective labels are distinct on each
side. Extra incidences are allowed. An invertible matrix $M$ acts on points
by $M$ and on normals by $(M^*)^{-1}$, followed by normalization.
Write $X=xx^*$ and $Y=yy^*$ for the corresponding projectors, and put
\[
 d(x,x')^2=1-|x^*x'|^2=\tfrac12\|xx^*-x'x'^*\|_{\rm HS}^2.
\]
We use the same notation for projective labels or projectors. A realization
is \emph{balanced} if $\E_\mu X=I/3$. In this section $I$ is the identity
matrix. The squared distance of two realizations is
\[
  D^2=\E_\mu d(x,x')^2+\E_\kappa d(y,y')^2 .
\]
All statements also apply with real labels and real projectivities.

\begin{theorem}\label{rig:main}
Under \eqref{rig:atoms}--\eqref{rig:endpoint} the following conclusions hold.
\begin{enumerate}
\item For large $j$ every injective realization can be balanced. Uniformly
over balanced injective realizations, the conditional expectations satisfy
\begin{equation}
 \E_\omega(Y\mid p)=(I-X)/2+o_{L^2(\mu)}(1),\qquad
 \E_\omega(X\mid\ell)=(I-Y)/2+o_{L^2(\kappa)}(1).
 \label{rig:isotropy}
\end{equation}
\item The projective marginal laws of balanced injective realizations are
uniformly diffuse. For example,
\[
 \lim_{a\downarrow0}\limsup_{j\to\infty}
 \sup_{\text{realizations},\,z}\mu_j\{p:d(x_p,z)\le a\}=0 ,
\]
where the supremum is over balanced injective realizations and projective
points $z$. The dual assertion holds. Moreover, for each $\gamma>0$,
\begin{equation}
 \lim_{a\downarrow0}\limsup_{j\to\infty}\sup_{\text{realizations}}
 \kappa_j\{\ell:\sup_z \Pr_\omega(d(x_p,z)\le a\mid\ell)>\gamma\}=0 ,
 \label{rig:angular}
\end{equation}
and likewise with the roles interchanged.
\item There are subsets $P_j^\circ\subset P_j$, $L_j^\circ\subset L_j$
of marginal masses $1-o(1)$, independent of the realizations, and a constant
$\delta>0$ such that for large $j$ any two injective realizations with
the first balanced and $D<\delta$ agree on $P_j^\circ,L_j^\circ$ after one
projective transformation.
\end{enumerate}
\end{theorem}

All asymptotic assertions here are sequential. In particular a failure of
uniformity would let us select a violating sequence. We prove the theorem
in several steps.

\subsection{Small conditional atoms and balancing}

We first bound the mass on a line, then use this bound to find a balanced frame.
For fixed $0<b<1$, partition $P$ into at most $2/b+1$ classes $A_i$
of mass at most $b$ for large $j$, by \eqref{rig:atoms}.
For fixed $\gamma>0$ let $B_i=\{\ell:\Pr(p\in A_i\mid\ell)>\gamma\}$.
Using \eqref{rig:endpoint} on $A_i,B_i$ gives
\[
 \kappa(B_i)\le \gamma^{-3}\mu(A_i)^2+o(1).
\]
Indeed one can take a convergent subsequence of the two masses and solve
the resulting scalar inequality. Summing and letting $b\downarrow0$ shows
that $\E_\kappa\max_p\Pr(p\mid\ell)=o(1)$. The same proof works on the
other side. Thus the total mass of point labels on any exact projective line
in an injective realization is $o(1)$. At most one line vertex represents
that line, and each other line contains at most one of the specified points.
This estimate is uniform in the line and the realization.

We now put the point measure in radial isotropic position. For the real and complex
versions of this normalization see Auderset, Mazza and Ruh \cite[Theorems~1 and~3]{AMR}.
We include the argument. For a fixed large $j$, minimize
\[
 \Phi(M)=\sum_p\mu(p)\log\|Mx_p\|
\]
over positive Hermitian matrices of determinant one. For a sequence tending to infinity take a subsequence with convergent
ordered eigenframes and write the eigenvalues as $e^{a_1}\ge e^{a_2}\ge
e^{a_3}$, with $\sum a_i=0$. Classify a point by the first nonzero
coordinate in the limiting frame. If that index is $i$, then
$\log\|Mx_p\|\ge a_i-O(1)$ along the subsequence. The constant may depend
on the finite realization. The masses $b_1,b_2,b_3$ of the classes satisfy
$b_1>1/3$ and $b_1+b_2>2/3$ by the preceding subspace bound.
Consequently
\[
 \sum_i b_i a_i=(b_1-1/3)(a_1-a_2)+(b_1+b_2-2/3)(a_2-a_3)\longrightarrow+\infty.
\]
A minimum exists. Polar decomposition lets us vary the minimizer by left
multiplication by $\exp(tA)$ for every traceless Hermitian $A$. Differentiating
at zero gives the claimed balance. The same proof with symmetric matrices
works in the real case.

\subsection{Equality in the second and third variations}

We record the consequence of \eqref{rig:endpoint} used for the rigidity
argument. Any weak limit of jointly sampled finite-dimensional records of
the two vertices satisfies the exact inequality for all nonnegative
$L^{3/2}$ tests of the respective records. Indeed it holds first for
nonnegative bounded continuous tests. Approximate indicators and bounded
measurable functions in marginal $L^1$ by uniformly bounded continuous
functions, and then use monotone truncation.

\begin{lemma}\label{rig:variations}
For a limiting law, every centered pair of real functions $f,g$ in the
respective $L^2$ spaces satisfies
\[
 \E fg\le\tfrac14(\E f^2+\E g^2).
\]
If equality holds, then $\E(g\mid\text{first record})=f/2$ and
$\E(f\mid\text{second record})=g/2$. If also $f,g\in L^3$, then
$\E f^3+\E g^3=0$. The equalities hold for each real linear
combination of equality pairs.
\end{lemma}
\begin{proof}
Apply the exact inequality to $|1+tf|,|1+tg|$ for real $t$. Its left
side is at least $1+t^2\E fg$. On the right, for a centered $L^3$ variable,
\[
 \|1+tf\|_{3/2}
   =1+\tfrac14 t^2\E f^2-\tfrac1{24}t^3\E f^3+o(|t|^3).
\]
This follows by expanding $|1+u|^{3/2}$ about zero and using dominated
convergence for the remainder, bounded by a constant times $|u|^3$ after
the cubic term. The version to second order works for $L^2$ in the same
way. The quadratic inequality follows. Its zero set is the kernel of a
positive semidefinite form. Varying either entry by an arbitrary centered
test gives the conditional expectations. At equality both signs of $t$
force the cubic coefficient to vanish.
\end{proof}

Consider the limiting projectors in a sequence of balanced realizations.
The pair $X-I/3,-(Y-I/3)$ has mean zero on the first side and pointwise
Hilbert--Schmidt inner product $1/3$, by orthogonality. Each squared norm is
$2/3$. Centering the second side does not change the inner product in
expectation. Lemma~\ref{rig:variations} applied to the real components
therefore forces $\E Y=I/3$ and equality for every component pair.
We can include in the records the bounded matrices
$\E_\omega(Y\mid p)$ and $\E_\omega(X\mid\ell)$ of the finite systems.
In the limit these are the conditional expectations given the corresponding
records, by testing against continuous functions of those records. The
equality statement now gives \eqref{rig:isotropy}, since the squared
errors are bounded continuous functions of the records.

\subsection{Removing small exceptional sets}

We need estimates even on sets of mass smaller than the additive error in
\eqref{rig:endpoint}. Fix $\tau=2^{-24}$ and choose $0<\rho<1/100$
so small that $(u/2)^{4/3}\le \tau u/4$ for $0\le u\le 2\rho$.
Equation \eqref{rig:endpoint} then gives
\begin{equation}
 \omega(A,B)\le \tau |(A,B)|_*/4+o(1)
 \quad\text{if } |(A,B)|_*\le 2\rho .                 \label{rig:small}
\end{equation}
Start from any prescribed exceptional vertices of total mass $o(1)$.
One may delete a further mass $o(1)$ so that on the remaining sets
$P',L'$ both properties below hold.
\begin{align}
 &\text{Each vertex gives conditional probability at most }1/100
       \text{ to deleted neighbors}, \label{rig:prune1}\\
 &\omega(A,B)\le\tau |(A,B)|_*
  \quad (A\subset P',\ B\subset L',\ |(A,B)|_*\le\rho).
 \label{rig:prune2}
\end{align}
Indeed repeatedly delete a vertex violating \eqref{rig:prune1} or both
sets in a violation of \eqref{rig:prune2}. If the deleted pair so far
has mass $u$, its internal incidence mass is at least $\tau(u-o(1))$.
The contributions from the successive steps are disjoint. Thus while
$u\le2\rho$, \eqref{rig:small} implies $u=o(1)$ uniformly over all
steps. Each step adds at most $\rho$ for large $j$, so $u$ cannot cross
$\rho$. The procedure is finite. The marginal laws restricted to the
remaining sets retain their original normalization throughout.

\subsection{Nearby realizations and infinitesimal motions}

We prove local uniqueness together with its infinitesimal version. The
latter will apply in Section~\ref{twostage:sec} to labels that may coincide.
For the linearization of point--line incidences in projective rigidity, see
Berman et al.\ \cite[Eq.~(3)]{Berman}.

\begin{lemma}\label{rig:tangent}
Consider finite laws satisfying \eqref{rig:endpoint}, allowing arbitrary
vertex masses. Let $x,y\in\C^3$ be unit point and line labels with
$y^*x=0$ on the support and $\E X=I/3+o(1)$. Use retained sets $P',L'$
of combined missing mass $o(1)$ satisfying
\eqref{rig:prune1}--\eqref{rig:prune2}, on which both errors in
\eqref{rig:isotropy} have operator norm at most $1/100$ at each
vertex for the original conditional laws.
\begin{enumerate}
\item If the retained point labels contain a projective frame, any
sequence of realizations on the retained sets at restricted distance
$D=o(1)$ agrees there with the given labels after a projectivity
for all sufficiently large indices.
\item For all sufficiently large indices, every assignment $u,v\in\C^3$
to the respective retained vertices
with
\[
 u\perp x,\qquad v\perp y,\qquad y^*u+v^*x=0
\]
on the retained incidences has the form
\[
 u=(I-X)Bx,\qquad v=-(I-Y)B^*y
\]
for one complex matrix $B$.
\end{enumerate}
\end{lemma}

Such retained sets always exist. The second variation proof of
\eqref{rig:isotropy} uses only the limiting balance and orthogonality.
Delete the exceptional vertices and prune as above. Even with large
vertex masses a vertex violating \eqref{rig:prune1} has mass at most
$100$ times the mass already deleted, so while this mass is $o(1)$
no such step can cross $\rho$. In the injective setting above, every
retained point set contains a frame, meaning four points with no three
collinear. Indeed the mass on any line tends to zero.

\begin{proof}
Suppose one assertion fails along a subsequence. In the first case
take the infimum of the restricted distance over projectivities of
the comparison labels. If it were zero on a given input, the four
corresponding comparison points would also form a frame, since their
images approach a frame. The projectivity between ordered frames
depends continuously on the frames, so the limiting projectivity
would give exact agreement. Choose a projectivity giving distance
$t>0$ at most twice the infimum. Thus $t\to0$. Write the transformed
unit labels, with suitable phases, as
\[
 \widehat x=\alpha x+t u,\qquad \widehat y=\beta y+t v,\qquad
 \alpha,\beta\ge0,\quad u\perp x,\quad v\perp y .
\]
In the second case subtract the orthogonal projection onto the space
of motions given by matrices, in the sum of the two marginal $L^2$
spaces on the retained sets. These motions solve the equations.
Normalize the remaining nonzero solution to have norm one.

In either case extend $u,v$ by zero off the retained sets. Then
$\E\|u\|^2+\E\|v\|^2=1$. We first show that the sixth moments are
bounded. At a retained point with $u\ne0$, the conditional mean of
$|y^*u|^2$ is at least $.49\|u\|^2$. Thus with conditional probability
at least $1/5$ the line is retained and $|y^*u|\ge\|u\|/2$. On retained
incidences $|y^*u|\le\|v\|$ in both cases, since in the first
\[
 t|y^*u|=|y^*\widehat x|\le d(y,\widehat y)=t\|v\|.
\]
The dual estimate also holds. Put
$q(R)=\mu\{\|u\|>R\}+\kappa\{\|v\|>R\}$. The sets defining $q(R/2)$
carry joint mass at least $q(R)/10$. For $R\ge 2/\sqrt\rho$ their
combined mass is at most $4/R^2\le\rho$, so \eqref{rig:prune2} gives
$q(R)\le 10\tau q(R/2)$. Since $10\tau<2^{-6}$, iteration proves
the moment bound.

Pass to a joint weak limit of $(x,u)$ and $(y,v)$. Moments through
order four converge, and \eqref{rig:isotropy} holds exactly conditional
on these enlarged records, by testing against bounded continuous
functions. In both cases $y^*u+v^*x=0$ almost surely. For the first,
the equation on retained incidences is
$\beta y^*u+\alpha v^*x=-t v^*u$, with $\alpha,\beta\to1$ in
probability. The omitted incidences have vanishing probability.

We claim that this limiting motion comes from a matrix. Subtract its
orthogonal projection onto the motions given by matrices and, if the
residual is nonzero, normalize it again to norm one. Denoting this
residual by $u,v$, put $F=u x^*$ and $G=-y v^*$. Orthogonality to the
matrix motions gives $\E F+\E G=0$. In the real Hilbert space with
inner product $\ip AB=\Rea\tr(A^*B)$,
\[
 \E\ip FG=-\Rea\E(u^*y)(v^*x)
 =\E |y^*u|^2=\tfrac12\E\|u\|^2
 =\tfrac12\E\|v\|^2=\tfrac14.
\]
Writing $M=\E F=-\E G$, the second variation applied to the centered
components gives
$1/4+\|M\|_{\rm HS}^2\le(1-2\|M\|_{\rm HS}^2)/4$.
Thus $M=0$ and every real component pair of $F,G$ attains equality.

Polarize the cubic identity of Lemma~\ref{rig:variations} on these pairs
and the pairs of components of $(X-I/3,-(Y-I/3))$. Combining real and
imaginary parts gives
\[
 \E X\otimes F\otimes\overline F=\E Y\otimes G\otimes\overline G .
\]
Here the $I/3$ terms cancel because the conditional equalities give
identical second moments of the real components of $F$ and $G$.
Contract by $A\otimes B\otimes\overline C\mapsto\tr(C^*AB)$.
The first side vanishes since $XF=0$, whereas the second equals
$\E\|G\|^2=1/2$ since $YG=G$. This proves the claim.

Consequently for a fixed matrix $B$ the original normalized motions
on the retained sets satisfy
\[
 u=(I-X)Bx+o_{L^2}(1),\qquad
 v=-(I-Y)B^*y+o_{L^2}(1)
\]
by convergence of second moments. This contradicts orthogonality and
unit norm in the second case. In the first case the projectivity
$\exp(tB)$ applied to the reference labels gives, after normalization
and a choice of phases,
$x+t(I-X)Bx+O_B(t^2)$ and $y-t(I-Y)B^*y+O_B(t^2)$.
Since $1-\alpha\le t^2\|u\|^2$ and $1-\beta\le t^2\|v\|^2$,
the fourth moment bound puts these images at distance $o(t)$ from
the comparison labels. The inverse projectivity is uniformly Lipschitz,
so it improves the comparison distance to $o(t)$, again a contradiction.
\end{proof}

\subsection{Excluding atomic limiting laws}

Take a weak limit of balanced injective realizations in the compact space
of pairs of projectors. Denote the marginal laws by $\mu_\infty,\kappa_\infty$.
Orthogonality, the limiting inequality and conditional isotropy all hold.

Suppose first that $x_0$ is a point atom. The pencil of line normals
$y\perp x_0$ has positive mass. Remove from the pencil all atoms of
$\kappa_\infty$. On the remaining diffuse part every point label different
from $x_0$ determines the line uniquely as the join with $x_0$.
This event has zero probability. To see this, partition the diffuse part
into Borel sets $B_i$ of masses at most $b$ and let $A_i$ be the disjoint
sets of point labels different from $x_0$ whose joins with $x_0$ belong
to $B_i$. The event has probability at most
\[
 \sum_i(\mu_\infty(A_i)\kappa_\infty(B_i))^{2/3}
 \le \left(\sum_i\mu_\infty(A_i)\right)^{2/3}
      \left(\sum_i\kappa_\infty(B_i)^2\right)^{1/3}
 \le b^{1/3}.
\]
Let $b\downarrow0$. A positive mass on the diffuse part would now give
a single conditional point label there, contrary to
$\E(X\mid Y)=(I-Y)/2$. Thus every point atom has only line atoms as
neighbors almost surely. The dual statement follows in exactly the same
way, using the intersection of two lines. The two sets of atoms therefore
have the same mass $a$ and joint mass $a$. The limiting inequality gives
$a\le a^{4/3}$, so if there are atoms the law is purely atomic.

Assume the latter case. Approximate the limiting laws by finite lists of
their atoms carrying masses tending to one. For each fixed pair of lists
choose disjoint neighborhoods on each side with radii as small as desired
and boundaries of limiting marginal mass zero. They can be chosen so that
no orthogonal pair occurs in the product of neighborhoods of any two
nonorthogonal centers. This uses finiteness and continuity. By passing
sufficiently slowly through the lists along the sequence, the neighborhoods
have radii tending to zero, their unions omit mass $o(1)$, and the numbers
of neighborhoods times the corresponding maximal vertex masses tend to
zero by \eqref{rig:atoms}. Label every vertex inside them by the center of
its neighborhood. These new labels form a realization of all retained
incidences and are uniformly close to the reference labels.

Delete the omitted vertices and the vertices violating the $1/100$
isotropy threshold in Lemma~\ref{rig:tangent}. The total cost is $o(1)$
by \eqref{rig:isotropy}. Apply the preceding pruning procedure and then
Lemma~\ref{rig:tangent}. It identifies the new labels with the injective
reference labels by one projectivity on all remaining vertices. This is
impossible, since an injective set of central labels has point mass at most
the number of central labels times the maximum vertex mass, which tends
to zero. Thus all limiting marginal laws are diffuse.

If uniform diffuseness failed, compactness of the projective space would
give a convergent subsequence of centers of shrinking balls of mass bounded
away from zero, and the limiting center would be an atom. For
\eqref{rig:angular}, cover the projective plane by balls of radius $a$
centered at a maximal $a$-separated set. Every radius-$a$ ball is contained
in a ball of radius $2a$ about one of these centers. The enlarged balls
have bounded overlap by ordinary packing of the projectors in a
fixed-dimensional Euclidean space. For fixed $a$ their number is bounded
independently of $j$. The indicator argument at the start of the proof
bounds the exceptional line mass by
\[
 \gamma^{-3}\sum_i\mu\{x\in B_i\}^2+o_a(1)
 \lesssim \gamma^{-3}\sup_z\mu\{x:d(x,z)\le 2a\}+o_a(1),
\]
where $B_i$ are the enlarged balls. Taking the two limits proves
\eqref{rig:angular} and its dual.

\subsection{A common subset independent of the realizations}

We finish the proof of Theorem~\ref{rig:main} by making the agreement set
independent of both realizations. First discard vertices assigning
conditional mass more than $1/100$ to a single neighbor. Their total
mass tends to zero by the small conditional atom argument above.
Apply \eqref{rig:prune1}--\eqref{rig:prune2} to obtain $P^\circ,L^\circ$
independently of any realization.

If the uniform assertion fails, there is a sequence of pairs of injective
realizations with the first balanced, $D\to0$, and no projectivity giving
agreement on $P^\circ,L^\circ$. Remove the complement of this pair of
subsets and the vertices failing the $1/100$ isotropy threshold for the
first realization. Apply the pruning procedure again, starting with these
exceptional vertices. Lemma~\ref{rig:tangent} gives one projectivity yielding
agreement on the resulting subsets of total missing mass $o(1)$.

Let $A,B$ be the sets of remaining disagreements inside $P^\circ,L^\circ$
after this projectivity. Each point of $A$ has at most one neighbor in
$L^\circ\setminus B$, since two distinct agreeing lines determine an
agreeing point. Likewise each line of $B$ has at most one neighbor in
$P^\circ\setminus A$. Each such neighbor has conditional mass at most
$1/100$, and the conditional mass outside the common subsets is at most
$1/100$. Thus $\omega(A,B)\ge .49 |(A,B)|_*$. Since $|(A,B)|_*=o(1)$,
\eqref{rig:prune2} for the common subsets forces both sets to be empty.
This proves the last assertion.

\proofstep{2}{Choosing coordinates at all places}
Local uniqueness uses errors that vanish as the stage $j$ increases. For counting we must fix
$j$ so that a set of positive probability still contains a fixed proportion of the incidences.
We show that, even at that fixed stage, suitably chosen coordinates keep the points and lines
from concentrating in arbitrarily small regions. The real case is needed first. The finite
places will control congruences in Steps 5 and 6.

\section{Uniform spread at all places}\label{twostage:sec}
Keep the notation of Step 1.
Each input is a prescribed subgraph of the real incidence graph on at most $n$ points and $m$
lines. Here $j$ is the stage, and $N$ indexes inputs within the stage.
As $N\to\infty$ at fixed $j$, both $r=T^2/m$ and $s=T^2/n$ tend to infinity,
where $T=(nm)^{1/3}$. For the initial laws on incidences we require just two
bounds. At fixed $j$ each incidence has mass at most $C_j/T^2$. On tests with
values in $[0,1]$ we have
\begin{equation}
 \E_\omega f g\le
     \|f\|_{L^{3/2}(\mu)}\|g\|_{L^{3/2}(\kappa)}+o(1).
 \label{twostage:endpoint}
\end{equation}
Here and throughout this section $o(1)$ means that the upper limit of the
absolute value as $N\to\infty$ tends to zero as $j\to\infty$. The error
in \eqref{twostage:endpoint} is uniform in the tests. We may first restrict
the incidences to prescribed vertices of combined missing mass $o(1)$ and
renormalize, since this changes the laws in total variation by $o(1)$.

\paragraph{Local frames.}
At an archimedean place use unit columns $x$ and line normals $y$,
so incidence means $y^*x=0$. Use a balanced frame, $\E_\mu xx^*=I/3$.
Distance is $\sqrt{1-|x^*x'|^2}$ on points and likewise on normals.
A strip of radius $t$ about a line with unit normal $y$ is $|y^*x|\le t$.
A pencil neighborhood is defined by the same inequality with $x$ fixed.

At a finite place use a finite extension $K$ of $\mathbb Q_p$ with
$|p|=p^{-1}$. Write $\mathcal O,\pi,k$ for its valuation ring,
uniformizer and residue field. Use columns $x$ and line rows $a$, with
incidence $ax=0$. Choose primitive lifts, of sup norm one, and put
$d(x,x')=\|x\wedge x'\|_\infty$, and similarly on rows. Below distance
one this is the sup norm of the difference in a common chart with a
unit coordinate set to $1$. It is an ultrametric. Strips and pencil
neighborhoods are defined by $|ax|\le t$. Reduction means projective
reduction of primitive lifts modulo $\pi$. A frame is \emph{semistable}
if the point mass reducing into any proper nonzero residue subspace
of vector dimension $d$ is at most $d/3$.

\begin{theorem}\label{twostage:main}
After removal of vertices of combined marginal mass $o(1)$ and restriction
and renormalization of the incidence law, the following holds at every sufficiently
large \emph{fixed} stage $j$. For each $\epsilon>0$ there are $P_0,k_0,N_0$,
allowed to depend on $j,\epsilon$, with the following conclusions on every
input $N\ge N_0$. They hold for all injective realizations of the retained
incidences, uniformly over local fields, in every balanced archimedean or
semistable finite frame. Such frames exist.
\begin{enumerate}
\item At an archimedean place every point ball, line ball, strip and pencil
neighborhood of radius $2^{-k_0}$ has marginal mass at most $\epsilon$.
\item At a place over $p>P_0$ every reduced point, reduced line, residue
line of points and residue pencil of lines has marginal mass at most
$\epsilon$.
\item At a place over $p\le P_0$ the same bound holds for point balls,
line balls, strips and pencil neighborhoods of radius $p^{-k_0}$.
\end{enumerate}
There is no hypothesis on the local degrees. In the last assertion the
modulus is $p^{k_0}\mathcal O$, which need not be $\pi^{k_0}\mathcal O$.
\end{theorem}

The order of the quantifiers permits $\epsilon$ to be chosen after the
stage. We will first take limits within a stage. If even a very small atom
survives, an exact small-set estimate makes the entire limiting law a law
of atomic labels, apart from records with a single conditional neighbor.
Only then do we send $j$ to infinity and use the variations of
\eqref{twostage:endpoint}.

\subsection{Pruning and two estimates at fixed stage}

Remove points of mass below $1/(jn)$ and lines of mass below $1/(jm)$. These deletions cost at
most $2/j$. Use them as the initial exceptional sets in \eqref{rig:prune1}--\eqref{rig:prune2},
with the same $\tau=2^{-24}$ and $\rho$. The maximum vertex mass tends to zero at each fixed
stage by the incidence bound. Thus the pruning argument applies along every diagonal sequence
and removes combined mass $o(1)$.

Restrict and renormalize. Continue to denote the resulting probabilities
by $\omega,\mu,\kappa$. Equation \eqref{twostage:endpoint} still holds,
and two further bounds hold for every sufficiently large stage and
all sufficiently late inputs there. First,
\begin{equation}
 \omega(A,B)\le 2\tau(\mu(A)+\kappa(B))
       \quad\text{if }\mu(A)+\kappa(B)\le\rho/2.       \label{twostage:small}
\end{equation}
Indeed each retained vertex lost at most $1/100$ of its conditional mass.
Second, at each fixed stage the incidence bound, the marginal floors and
Szemerédi--Trotter in the original drawing give
\begin{equation}
 \omega(A,B)\le D_j(\mu(A)\kappa(B))^{2/3}+o_N(1),
 \label{twostage:ST}
\end{equation}
where $o_N(1)$ tends to zero at fixed $j$ uniformly in $A,B$.
Here $|A|\lesssim_j n\mu(A)$, $|B|\lesssim_j m\kappa(B)$ and
$(n+m)/T^2\to0$.

In particular, for disjoint $A_c$ and disjoint $B_c$ with
$\max_c\kappa(B_c)\le b$, for any fixed $b>0$,
\begin{equation}
 \sum_c\omega(A_c,B_c)\le D_j(2b)^{1/3}+o_{N,j,b}(1).
 \label{twostage:match}
\end{equation}
Group the indices successively until the $B$-mass reaches $b$, then
start another group. The grouped masses are at most $2b$, and there
are at most $1/b+1$ groups. Apply \eqref{twostage:ST} to the enlarged
rectangles and use Hölder to bound the sum of mixed terms by
$(\sum\mu(A))^{2/3}(\sum\kappa(B)^2)^{1/3}$. There is a dual estimate.
In a limiting law of measurable records at fixed $j$, the analogous
bounds hold without the $o_N(1)$ errors. For \eqref{twostage:small}
one may use the smaller threshold $\rho/4$ to avoid boundary issues.
For clarity, we only use records in compact metrizable spaces, such as
countable products of finite sets. The assertions pass to weak limits
by approximating sets in marginal probability by continuity sets. For
\eqref{twostage:endpoint} use bounded continuous approximations to the
two tests. Its fixed-stage upper error may be retained as the upper
limit of the uniform input errors.

\paragraph{Existence of the frames.}
In any injective realization the mass on an exact line is $o_N(1)$ at
fixed stage. Indeed every incident line other than this one determines
a unique point on it. Apply \eqref{twostage:match} with the roles
interchanged and singleton point classes, then let $b$ decrease to zero.
The exceptional line vertex has mass $o_N(1)$. The archimedean balance
argument therefore applies. At a finite place minimize
\[
 \sum_x\mu(x)\log\|Mx\|_\infty-\tfrac13\log|\det M|
\]
over invertible matrices modulo scalars. For completeness write $M=UDV$
by elementary divisors with $U,V\in\mathrm{GL}_3(\mathcal O)$ and
diagonal absolute values in decreasing order. Along a sequence with
ratio of extreme entries tending to infinity take a subsequence with
convergent $V$. For each point the first nonzero limiting coordinate
gives a lower bound for its log norm by the corresponding diagonal
logarithm minus a fixed constant. The first class has mass greater than
$1/3$ and the first two together greater than $2/3$, by the exact
subspace bound. Subtracting the average of the three logarithms shows
the objective tends to infinity. Bounded ratios leave a compact set
modulo scalars. At a minimum, put a chosen residue subspace in the
first $d$ positions by an integral change of basis, and multiply those
positions by $\pi$. The norm drops by the factor $|\pi|$ precisely on
the points reducing into the subspace. Minimality gives semistability.

\subsection{How concentration propagates at a fixed stage}

Our goal is to show that even a tiny concentration forces almost all the mass to lie near
finitely many points or lines. First we take limits at a fixed stage and show that the
incidence relation propagates concentration. Then we increase the stage and use the variation
argument from Step 1.

Suppose the theorem fails at arbitrarily large stages $j$. At each such
stage take a sequence of violating inputs with $N\to\infty$, with the
exceptional mass bounded below by $\epsilon_j>0$. We can assume we are
in one of the following settings.
\begin{enumerate}
\item The labels are archimedean and the radii tend to zero.
\item The primes tend to infinity and we use reduced labels.
\item The prime $p$ is fixed within the stage and the radii tend to zero.
\end{enumerate}
Indeed, once the reduced assertion holds above a cutoff for a given
tolerance, only finitely many primes remain for that tolerance.
In the second setting use the discrete metric and the trivial absolute
value on the residue fields, equal to one off zero. A shrinking ball
then means a single reduced label. We work first at fixed $j$.

\paragraph{Extracting the atoms.}
We give the subsequence argument also for use later with scalar labels.
Sample an incidence according to $\omega$ and let $Z_N$ be a label of
one endpoint in a metric space that may vary with $N$. We
can pass to a subsequence and select at most countably many sequences
of centers $z_{i,N}$ at pairwise positive limiting distances. Record
the distances $d(Z_N,z_{i,N})$, truncated at one, and take a joint
weak limit of these records. We call the event of zero limiting
distance to $z_i$ an atom if it has positive probability. The centers
can be chosen so that all are atoms and the list is exhaustive in
the following sense. For any $b>0$ there is a finite initial list
such that for every $t>0$ and some $\eta>0$,
\begin{equation}
 \limsup_N\sup_z\Pr\bigl(d(Z_N,z)<\eta,\
    d(Z_N,z_{i,N})>t\ \text{for all listed }i\bigr)<b .
 \label{spread:exhaust}
\end{equation}
To see this, at each step take the supremum of the masses of new atoms
separated
from the preceding centers, allowing passage to any further subsequence
on which the distances have limits in distribution. Choose a center
attaining at least half the supremum, stopping if it is zero. The selected masses sum
to at most one by separation. Thus the successive suprema tend to zero.
Take a diagonal subsequence preserving the limits for each finite list.
Once the supremum is below $b$, failure of \eqref{spread:exhaust}
would give a new atom of mass at least $b$ by choosing balls with radii
tending to zero and taking a further limit. Its center stays separated
from the list by at least $t$ in the limit. This proves the assertion.
All the records below can be added by further subsequences, since we
use only countably many real variables truncated to compact intervals.

A consequence of \eqref{twostage:match} will be useful. If a prediction
of $Z_N$ from the opposite vertex has limiting distance zero from $Z_N$,
then almost surely on this event $Z_N$ belongs in the limit to one of
the atoms. For the ultrametrics, outside the neighborhoods in
\eqref{spread:exhaust} use the partition into balls of radius $\eta/2$.
The predicted and actual balls agree when the distance is below $\eta/2$. Thus the limiting
probability of a match outside
the neighborhoods is at most $D_j(2b)^{1/3}$ by
\eqref{twostage:match}. For the archimedean metric use cells of diameter
less than $\eta$ from a maximal separated net of spacing $\eta/3$.
Each predicted cell has only a bounded number of possible nearby cells
by Euclidean packing of the projectors. Apply the same estimate to
each of these choices, with a bounded factor. These bounds pass to
the open events where the prediction error is less than a fixed
sufficiently small radius and the listed distances exceed $t$.
Let $t\downarrow0$ and then $b\downarrow0$. The argument also works
on prescribed subsets of the two vertex sets, using the original masses.

Apply this construction to both point and line labels. If the failure
was for strips about a sequence of lines, include also the distance
to those lines on the line side and the absolute point--line pairing
with them on the point side. On the event of vanishing pairing either
the incident line approaches the specified line, giving a line atom if
this has positive mass, or their intersection predicts the point with
vanishing error. Indeed for unit or primitive lifts $a,h$ of the two rows
and $ax=0$,
\[
 d(x,\ker a\cap\ker h)\le |hx|/d(a,h)\qquad (d(a,h)>0)
\]
by the exterior product identity. Here we identify the one-dimensional
intersection with its projective point. Thus there is an atom on some
side. The pencil case uses joins. A failure for balls already gives an
atom by \eqref{spread:exhaust}.

\paragraph{The field of the centers.}
At an archimedean place take convergent centers and ordinary limiting
projective labels over $F=\C$. At finite places use either the residue
fields when the primes grow or the full local fields when $p$ is fixed.
Choose primitive representatives of the centers, with a fixed unit
coordinate set to one for each center after passage to a subsequence.
By another diagonal choice make the absolute values of all rational
polynomials in their coordinates converge. Each polynomial is defined
and bounded for all sufficiently late inputs. Identify expressions
whose difference tends to zero in absolute value. The resulting ring
is a domain by multiplicativity, and we let $F$ be its fraction field.
It has characteristic zero since every nonzero rational constant has
positive limiting absolute value. Each element has bounded representatives
by rational evaluation since nonzero denominators stay bounded away
from zero. This construction allows us to adjoin further countable
lists of bounded sequences later, preserving the field already obtained.

Write $X_i,A_h$ for the point columns and line rows of the atoms over
$F$. Distinct atoms on the same side have distinct labels by separation.
In the joint weak limit include on each side the absolute pairings with
every opposite center. Say a record is incident to such a center if
the limiting pairing is zero. For two atoms this agrees with incidence
over $F$. A record incident to two distinct opposite atoms is itself
an atom almost surely on that event. Indeed the two centers have a minor
bounded away from zero, so the label approaches their intersection or
join. Any positive mass there is covered by the exhaustive list.

Consider a line record incident to $X_i$ that is not an atom.
It is paired only with point atom $i$, almost surely. Otherwise the
join of the point with $X_i$ predicts this line with vanishing error,
by the dual exterior product estimate. This contradicts the prediction
bound above. The dual assertion holds as well. Thus the atoms together
with the records incident to opposite atoms form a union of components
of the limiting incidence law. Their two marginal masses and joint
mass are the same number $a_j>0$. The complementary mass $1-a_j$
is also a joint mass. By \eqref{twostage:small} neither mass can
belong to $(0,\rho/8]$, whereas \eqref{twostage:endpoint} gives
$a_j\le a_j^{4/3}+o(1)$. Hence $a_j=1$ for every sufficiently
large stage.

\subsection{Balancing the limiting labels}

We show that the atoms alone carry mass $1-o(1)$ on each side as
$j\to\infty$. In the archimedean case use the limiting labels, already
balanced. In the other cases embed the countable field $F$ in $\C$
by choosing algebraically independent images of a transcendence basis
and extending algebraically. Use these complex labels on the atoms.
Given a remaining point record, sample a complex point on its unique
designated line atom with the unitarily invariant probability there.
For a remaining line record use the corresponding distribution on
its designated pencil. Make the draws independently given the records.
This preserves incidence and \eqref{twostage:endpoint}, the latter
by conditional expectation and Jensen's inequality.

The resulting complex point law assigns mass at most $1/3$ to a point
and $2/3$ to a line. In the finite cases the point bound follows from
semistability since the auxiliary draws have no point atoms. For an
atom line its mass is the probability of incidence with that atom,
again bounded by semistability. Indeed a pairing tending to zero at
fixed $p$ implies incidence after reduction, as does a vanishing pairing
in the varying residue fields. Any other complex line receives mass
only from point atoms. If it contains at least two, their join is
defined over $F$. Every finite list of atoms on this join reduces
into a single residue line for all late inputs, including sufficiently
small neighborhoods of the atoms. This proves the line bound.

In the finite cases, to obtain approximate balance mix the point law
with proportion $1/j$
of the unitarily invariant law on $\PP^2(\C)$. Both subspace bounds
become strict, so the balancing minimization of Section~\ref{sec:rigidity} applies.
Indeed along any escaping sequence divide the log norms by the
Euclidean norm of the log eigenvalues. Pass to limiting eigenframes
and normalized log eigenvalues and apply Fatou's lemma with lower
bound $-1$. The same sum by parts gives a strictly positive lower
limit, hence coercivity. Balancing this mixture puts the original
mean projector within $O(1/j)$ of $I/3$.

The second variation now gives \eqref{rig:isotropy} up to $o(1)$ in
$L^2$ conditional on the records including any auxiliary draws.
As before it suffices to take weak limits of the projectors and their
conditional means. Every record outside the atoms has a deterministic
opposite projector. Its operator norm is one, whereas the prescribed
conditional mean has norm $1/2$. Thus the combined mass outside the
atoms is $o(1)$.

Choose finite lists of atoms at each stage covering all but $o(1)$ mass.
Keep the input vertices in disjoint neighborhoods of these centers
shrinking sufficiently slowly that the individual masses converge to
the atom masses at fixed $j$. This is possible by taking continuity
radii successively, or using equality for reduced labels. Every retained
incidence has incident centers once $N$ is large, since each nonzero
center pairing stays bounded away from zero.

In the archimedean case replace the labels there by the centers.
This produces a realization uniformly close to the original one.
Along a sufficiently late diagonal the original labels satisfy
\eqref{rig:isotropy}. Delete the omitted vertices and the exceptions
to its $1/100$ threshold and prune as in Section~\ref{sec:rigidity}.
Lemma~\ref{rig:tangent} gives exact projective agreement on the
remaining vertices. This contradicts injectivity, since at fixed $j$
the number of centers is fixed and the maximal vertex mass tends to
zero. This excludes archimedean failures.

For later use, in the finite cases all but $o(1)$ marginal mass of
vertices give conditional mass at most $.6$ to each single opposite
listed center. Indeed assign the balanced complex center labels to
the retained vertices and arbitrary labels elsewhere. Their point
mean is $I/3+o(1)$, and orthogonality fails on at most $o(1)$ incidence
mass. Thus the limiting second variation gives \eqref{rig:isotropy}
again, now for the individual input vertices. Conditional mass above
$.6$ on a single center would force operator norm above $.6$.

\subsection{The first nonzero motion at a finite place}

We show that after optimizing the projective coordinates, the first
displacements from the listed centers would give a nonprojective
infinitesimal motion over $F$. This will contradict
Lemma~\ref{rig:tangent} after embedding the coefficients in $\C$.

\paragraph{Exact lifts of the centers.}
We first choose lifts $X_{i,N},A_{h,N}$ over the actual local fields
that satisfy every incidence between the listed centers exactly and
have their designated coordinates equal to one. They must give the
specified reductions for growing primes and differ from the chosen
representatives by quantities tending to zero for fixed $p$.

To see this, write the finitely generated field of the listed coordinates
as $\Q(z,\theta)$ for a transcendence basis $z$ and a primitive element
$\theta$ with monic minimal polynomial $H(z,T)$ over $\Q(z)$.
Use rational expressions in $z,\theta$ for the coordinates. For growing
primes lift the representatives of $z$ arbitrarily to integral elements.
The representative of $\theta$ is a simple residue root of $H$ since
$H_T(z,\theta)\ne0$. Thus Hensel's lemma \cite[Theorem~7.32]{Milne} gives an exact lift.
For fixed $p$ the representatives satisfy
\[
 |H(z_N,\theta_N)|\longrightarrow0,\qquad
 \liminf_N |H_T(z_N,\theta_N)|>0 .
\]
Rescaling the variable and polynomial by fixed powers of $p$ if needed
makes the arguments and coefficients integral. Hensel's lemma in the
form $|H(t)|<|H'(t)|^2$ then gives an exact root at distance tending
to zero from the representative. Rational evaluation gives the required
lifts in both cases. Indeed the denominators stay nonzero, and every
required identity after clearing denominators is a multiple of $H$ in
$\Q(z)[T]$. The finitely many denominators in these divisions also
remain nonzero.

\paragraph{Choosing a scale.}
Set $\alpha=\rho/100$. In the actual input normalize the designated
coordinate of each retained vertex to one. Transform the input by a
common matrix congruent to $I$ modulo $\pi_N$ for growing primes, or
modulo $p$ for fixed $p$, and normalize again. These matrices form a
compact group preserving the charts. Hold the center lifts fixed
while transforming the input.
Minimize the radius $r_N$ in chart sup norm covering the retained
vertices about their respective centers except for combined mass at
most $\alpha$. The minimum exists and is positive for large $N$ by
injectivity and the vanishing maximal vertex mass. The identity gives
$r_N\le |\pi_N|$ for growing primes and $r_N\to0$ for fixed $p$.
Choose $s_N$ of absolute value $r_N$, and at the minimum write
\[
 x=X_{i,N}+s_N u,\qquad a=A_{h,N}+s_N w.
\]
The displacements vanish in their designated coordinates. On every
retained incidence,
\begin{equation}
 A_{h,N}u+wX_{i,N}=-s_N w u.                         \label{twostage:motion}
\end{equation}

We can keep all but $o(1)$ mass with displacement norms at most one
for growing primes and at most a finite $R_j$ for fixed $p$. To prove
this let $q_N(R)$ be the combined mass of retained vertices with norms
exceeding $R$, so $q_N(1)\le\alpha$. For a suitable $C_j\ge1$, a point with $\|u\|>C_jR$ sees
at most one line center among neighbors with $\|w\|\le R$. Indeed
$|A_{h,N}u|=|wx|\le R$ on these incidences. Two distinct incident rows
are independent on the plane of zero designated coordinate, since
their common kernel is spanned by the center. The finitely many inverse
matrices have bounded norm for fixed $p$, and norm at most one for
growing primes by independence after reduction. Thus one can take
$C_j=1$ in the latter case. Enlarge $C_j$ if needed for the dual assertion.

The $.6$ bound implies that the two sets defining $q_N(R)$ have joint
mass at least $.2q_N(C_j R)-o(1)$ for $R\ge1$, allowing for omitted
neighbors and counting each incidence at most twice. The error is
independent of $R$. Therefore \eqref{twostage:small} yields
\[
 q_N(C_jR)\le 10\tau q_N(R)+o(1).
\]
Iterating $j$ times gives the claim with $R_j=C_j^j$.

\paragraph{A finite law of displacements.}
Keep these bounded displacements. Use their reductions for growing
primes. For fixed $p$ keep the actual displacements, so the right side
of \eqref{twostage:motion} tends uniformly to zero. For every incident
pair of listed centers $i,h$, the scalar $-A_{h,N}u$ at the point
therefore predicts $wX_{i,N}$ at the line with vanishing error on
the incidences between these centers. Apply the atom extraction and
prediction argument to these finitely many scalar labels at fixed $j$.
Up to additional incidence mass at most $1/j$ in the limit, finitely
many scalar values suffice for each pair. More precisely the two
scalars on every kept incidence agree with a common chosen value for
growing primes and lie within $o_N(1)$ of one for fixed $p$, by taking
neighborhoods shrinking sufficiently slowly.

All but $o(1)$ marginal mass gives conditional probability above $.9$
to the kept incidences. By the $.6$ bound, except on further mass
$o(1)$ each such point has neighbors at two different line centers.
The two scalar values there determine its displacement, exactly in
the residue fields or to within $o_N(1)$ for fixed $p$, by the inverse
matrix bounds just proved. The dual argument applies to lines.
Consequently finitely many choices of center and displacement on
each side suffice at this stage. Assign each covered vertex one
such choice, breaking ties arbitrarily.

Pass to limiting joint masses of these finite choices, restricting
to incidences with both vertices covered and renormalizing. Enlarge
$F$ by the bounded displacement representatives as above. On every
pair of positive joint mass, \eqref{twostage:motion} gives
\[
                    A_h u+wX_i=0\quad\text{over } F.
\]
These finite laws still satisfy \eqref{twostage:endpoint} since tests
pull back to the inputs and only $o(1)$ total mass was lost.

\paragraph{Improving the scale.}
Extend the embedding into $\C$ to the enlarged countable field,
and use the same complex balancing projectivity on the centers.
The point projector mean is still $I/3+o(1)$. Transform each displacement
by the same linear map as its center, divide by the norm of that
transformed center and project perpendicular to its unit lift.
For rows take conjugate transposes to obtain normals. Incidence
annihilates the parallel components in the linearized equation, so
these motions satisfy Lemma~\ref{rig:tangent}. Apply its second part
after the indicated pruning. On returning to the original coordinates
we obtain one matrix $B$ satisfying
\begin{equation}
 u-BX_i\in F X_i,\qquad w+A_hB\in F A_h              \label{twostage:B}
\end{equation}
outside records of combined mass $o(1)$. Indeed taking exterior products
with the centers gives linear equations for $B$ over the embedded field.
Consistency over $\C$ implies consistency over $F$ by row reduction.

For growing primes lift the residue representatives of $B$ arbitrarily
to integral matrices $B_N$. For fixed $p$ take bounded representatives.
Apply $I-s_N B_N$ to the actual columns and its inverse on the right to
the rows. This is an allowed transformation for all large $N$. After
renormalizing the designated point coordinate $d$ to one, the new
displacement at the old scale is
\[
 u-B_NX_{i,N}+(B_NX_{i,N})_d X_{i,N}+\text{error}.
\]
The row formula is $w+A_{h,N}B_N-(A_{h,N}B_N)_d A_{h,N}$ up to the
same kind of error. By division in these charts the errors vanish
after reduction for growing primes and tend uniformly to zero for
fixed $p$, since the displacements under consideration are bounded
at fixed stage. The displayed main terms also vanish in the respective
limits by \eqref{twostage:B} and the zero designated coordinates.
Hence the new chart distances are at most $r_N|\pi_N|$ for growing
primes and at most $r_N/p$ for fixed $p$ on these records. The uncovered
mass is less than $\alpha$ for every sufficiently large stage and all
late inputs in the subsequence. This contradicts the minimality of $r_N$
and proves Theorem~\ref{twostage:main}.

\proofstep{3}{Real disks and the field degree}
We now turn local uniqueness into a bound on the number of realizations. The key new estimate
is Theorem~\ref{heat:main}. In suitable coordinates most points have only $O(s)$ neighbors at
distance $1/r$. This permits a finite approximation to averaging on lines. We will use the same
estimate in Step 4 to count pairs on a common line.

\paragraph{Realizations.}
For sets $P,L$ of points and lines write $E$ for the set of prescribed incidences. A complex
realization assigns to each point a point of $\PP^2(\C)$ and to each line a projective line,
respecting the incidences in $E$. It is injective if each of the two assignments is injective.
Additional incidences are allowed. Two realizations agree projectively on subsets $P',L'$ if
one projectivity takes all the first labels there to the corresponding second labels.

\begin{mainthm}
For every $\epsilon>0$ there exist $D,C<\infty$ and $c>0$ with the following property. Let
$P,L$ be sets of $n$ distinct real points and $m$ distinct real lines such that
\[
 D\sqrt m<n<m^2/D,\qquad |E|\ge\epsilon(nm)^{2/3}.
\]
There are $P'\subset P$, $L'\subset L$ with at least $c(nm)^{2/3}$ incidences between them and
$|P'|\ge cn$, $|L'|\ge cm$. The restrictions to $P',L'$ of all injective complex realizations
of $E$ fall into at most $C$ projective equivalence classes.
\end{mainthm}

\begin{fieldthm}
With the same hypotheses, after one real projectivity the points in $P'$ and lines in $L'$ are
defined over a single number field $F\subset\R$ of degree $[F:\Q]\le C$.
\end{fieldthm}

Currier, Solymosi and Yu \cite[Theorem~1.3]{CSY}, using the rigidity theory of
Dvir, Garg, Oliveira and Solymosi \cite{DGOS}, bounded the local dimension of the space
of complex realizations of the prescribed collinear triples on a positive proportion of
the points. Theorem A bounds the number of projective classes on both sides, counting
only restrictions of realizations of the full graph. A realization of the induced
graph on $P',L'$ need not extend. If we started with prescribed incidences only, the lower
bound on $P',L'$ also counts only those incidences.

\section{Real directions in the chosen coordinates}\label{sec:real-reg}

We now connect the probability law from Step 2 with ordinary counts in an affine chart. Use the
pruned law $\omega$ on incidences, with marginals $\mu,\kappa$. Recall that
\begin{equation}\label{real:floors}
 \mu(p)\gtrsim_j 1/n,\qquad \kappa(\ell)\gtrsim_j 1/m,\qquad
 \omega(p,\ell)\lesssim_j T^{-2}.
\end{equation}
Work in a balanced real drawing. The directions at a projective point are the lines through it,
parametrized by their unit normals in its perpendicular plane, modulo sign. Use the analogous
convention in the dual plane.

\begin{lemma}\label{real:regular}
The following statements hold on both sides of the graph.
\begin{enumerate}
\item Given $\zeta>0$, there are $\xi,\lambda>0$ such that, for every sufficiently large stage
and sufficiently late input there, outside point mass $\zeta$ every arc of length $\pi/2-2\xi$
has conditional probability at least $4\lambda$.
\item Fix a sufficiently large stage $j$. At each point of a subset of $\gtrsim_j n$ points
choose $\asymp_j s$ distinct incident lines from the retained graph. In any bounded chart
obtained by rotation and central projection, the uniform measure on these points and the
uniform conditional direction measures satisfy the two diffuseness assumptions of
Sections~\ref{rev:sec} and~\ref{heat:sec}.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first part, apply Theorem~\ref{rig:main} to the pruned laws. Choose $0<h<\pi/8$ using
\eqref{rig:angular}, so that outside mass $\zeta/2$ the two $h$-neighborhoods of any pair of
directions have total conditional mass at most $1/4$. By \eqref{rig:isotropy}, outside another
$\zeta/2$ the conditional mean of $e^{2i\theta}$ is as small as desired for sufficiently large
stages. Here $\theta$ is the angle in any orthonormal basis of the pencil.

Suppose a shortened arc has mass below $4\lambda$. Rotate coordinates to center it at the
minimum of $\cos(2\theta)$. The negative part has expectation at most $4\lambda+2\xi$. Outside
this arc and the $h$-neighborhoods of the zeros, the cosine is at least $\sin(2h)$ if $\xi<h$.
Its positive part thus has expectation at least $(3/4-4\lambda)\sin(2h)$. Choose $\xi,\lambda$
small in terms of $h$ to obtain a contradiction.

For the second part, Theorem~\ref{twostage:main} and \eqref{real:floors} give diffuseness of
the uniform point measures. Partition the dual plane into pieces of diameter $O(u)$ from a
maximal $u$-separated net. Each ball of radius $O(u)$ meets boundedly many pieces. For fixed
$u$, each piece contains $m_i\le\delta m$ lines for late inputs, with $\delta\to0$ as
$u\downarrow0$, by the same theorem. For fixed $\tau>0$ the number of incidences in pieces
supplying more than $\tau s$ lines to a point, counted at that point, is at most
\[
 \lesssim\ \sum_i (m_i^2/(\tau s)^2+m_i)
       \lesssim ns(\delta/\tau^2+1/r)
\]
by dual Szemerédi--Trotter. An arc of length $u$ at any one point maps into a dual ball of
radius $O(u)$. The pieces it meets supplying at most $\tau s$ lines each account for $O(\tau
s)$ lines there. Average over points and let $u$ and then $\tau$ tend to zero.
\end{proof}

\paragraph{Passing to the affine plane.}
Choose a finite cover by sufficiently small projective disks. In each disk rotate its center to
the affine origin and use central projection. At the center the differential is an isometry.
Thus, throughout the disk, every affine arc of length $\pi/2-\xi$ pulls back to an arc of
length at least $\pi/2-2\xi$. Losing at most $\lambda$ of the conditional mass in lines at a
point satisfying part 1 still leaves $\gtrsim_j s$ lines in every such arc, by
\eqref{real:floors}.

\section{A reverse doubling estimate for real disks}\label{rev:sec}

In this section and the next $i$ indexes inputs at a fixed stage and $N$ denotes the size of
the point set. We consider a sequence with $n=r^2s$, $m=rs^2$ and $r,s\to\infty$. Let $P$
consist of $N\asymp n$ distinct points in a fixed bounded real disk. Let $L$ consist of at most
$m$ lines with prescribed incidences, between $cs$ and $Cs$ at each point. For $\ell\in L$
choose a unit direction $u_\ell$, viewed modulo sign. Use closed Euclidean disks.

\paragraph{Direction assumptions.}
For fixed $a,\xi>0$, at each point every angular arc of length $\pi/2-\xi$ contains at least
$as$ prescribed directions. If $\nu_p$ denotes the uniform measure on the prescribed directions
at $p$, assume
\[
 \lim_{b\downarrow0}\limsup_{i\to\infty}
 \frac1N\sum_{p\in P}\sup_{|J|\le b}\nu_p(J)=0 ,
\]
where $J$ ranges over angular arcs and the directions are counted modulo sign. Constants may
depend on these hypotheses.

\subsection{One chord estimate for both disk arguments}

For a disk $D=B(z,u)$ write $D^-=B(z,\theta u)$, where $0<\theta<1$ is fixed so that
$\arccos\theta\ge \pi/2-\xi$. The next estimate will also apply in Step 6. It only needs the
lower bound on directions.

\begin{lemma}\label{rev:chord}
For any $P'\subseteq P$ and $0<\tau<1$ one can mark at most $2\tau ns$ prescribed incidences
based in $P'$ as bad so that the following holds simultaneously for every disk $D$ with
$k=|P\cap D|\ge A_0s$, where $A_0>0$ is fixed. If $(p,\ell)$ is a good incidence based in
$P'\cap D^-$, then
\[
 \#\{q\in P'\cap D:(q,\ell)\text{ is prescribed}\}
       \gtrsim_{a,A_0}\tau\sqrt{k/s}.
\]
\end{lemma}
\begin{proof}
Put mass $1/r$ at each prescribed point of $P'$ on $\ell$, giving a measure $\mu_\ell$. Put
mass $1/m$ at each intersection with another nonparallel line of $L$, with multiplicity, giving
$\omega_\ell$. Declare $(p,\ell)$ bad if some interval $I\subseteq\ell$ containing $p$ has
$\mu_\ell(I)<\tau\omega_\ell(I)$. A minimal subcover of the bad points from a finite list of
witnessing intervals has overlap at most two. Of any three intervals with a common point one
lies in the union of the other two. Hence the bad mass on each line is at most $2\tau$, and
$mr=ns$ gives the total.

For a good incidence as in the lemma take $I=D\cap\ell$. From any point of $D$ off this chord
the directions meeting $I$ fill an arc of length at least $\arccos\theta$ by the inscribed
angle theorem. At a point of $I$ every direction works. Thus the $k$ points of $P\cap D$ supply
$\gtrsim_a ks$ incidences with lines distinct from $\ell$ meeting $I$. Szemerédi--Trotter gives
$\gtrsim_{a,A_0}\sqrt k\,s^{3/2}$ such lines. Indeed the mixed term gives this bound, and the
linear term in the number of lines gives $\gtrsim_a ks$, which suffices since $k\ge A_0s$.
Therefore
\[
 r\mu_\ell(I)\ge r\tau\omega_\ell(I)
     \gtrsim_{a,A_0} \tau (r/m)\sqrt k\,s^{3/2}
     =\tau\sqrt{k/s}.
\]
The crossing lines here use all of $P$, even when $P'$ is smaller.
\end{proof}

\begin{center}
\begin{minipage}[c]{.34\linewidth}
\centering
\begin{tikzpicture}[scale=1.62, every node/.style={font=\small}]
 \coordinate (q) at (-.75,-.12);
 \coordinate (a) at (.30,.95394);
 \coordinate (b) at (.30,-.95394);
 \coordinate (p) at (.30,-.10);
 \fill[stepink!5] (0,0) circle[radius=1];
 \fill[stepink!12] (0,0) circle[radius=.43];
 \fill[orange!16] (q)--(a)--(b)--cycle;
 \draw[stepink,thick] (0,0) circle[radius=1];
 \draw[stepink,dashed] (0,0) circle[radius=.43];
 \draw[orange!75!black,semithick] (a)--(q)--(b);
 \draw[orange!75!black] (q)++(-38.46:.22) arc(-38.46:45.65:.22);
 \draw[stepink,very thick] (a)--(b);
 \fill (a) circle[radius=.022] node[above right,inner sep=1pt] {$A$};
 \fill (b) circle[radius=.022] node[below right,inner sep=1pt] {$B$};
 \fill (p) circle[radius=.023] node[left,inner sep=2pt] {$p$};
 \fill (q) circle[radius=.022] node[left,inner sep=1pt] {$q$};
 \node at (-.11,.18) {$D^-$};
 \node at (.71,.24) {$D$};
 \node at (.50,-.40) {$\ell$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.62\linewidth}
\small
\textbf{The chord seen from $q$.}
The line through $p\in D^-$ cuts out the chord $AB$. Its distance from the center is at most
$\theta$ times the radius of $D$. Thus the smaller central angle subtended by $AB$ is at least
$2\arccos\theta$. For $q\in D$ off the chord, the angle $AqB$ is at least half that much. This
is why the same direction bound works throughout the outer disk.
\end{minipage}
\end{center}

\subsection{Growth under enlargement}

\begin{theorem}\label{rev:main}
Given $A_0,\eta>0$, there are constants $C_1>1$, $\delta>0$ and sets $P_1\subset P_0\subset P$
with $|P_1|\ge(1-\eta)N$ such that for every $p\in P_1$ and $t>0$,
\[
 A_0s\le k=|P_0\cap B(p,t)|\le\delta N
 \quad\Longrightarrow\quad |P_0\cap B(p,C_1t)|>2k .
\]
\end{theorem}

\begin{proof}
We force new points on the lines meeting the small disk by counting their intersections with
other lines. Assume $\eta<1/2$. Discard at most $\eta N/4$ points to obtain $P_0$ where every
arc of length $b_0$ contains at most $\epsilon_0s$ prescribed directions at each point. The
direction assumptions allow us to choose $\epsilon_0>0$ as small as needed and then take
$b_0>0$ sufficiently small. All implicit constants below may depend on $A_0,\eta$ and the
original hypotheses, independently of $\epsilon_0,b_0$.

Apply Lemma~\ref{rev:chord} with $P'=P_0$ and $\tau$ small. Outside $O(\tau)n$ centers in
$P_0$, every disk about the center contains at most $cs/2$ bad incidences per retained point on
average. Indeed cover the exceptional centers by witnessing disks of bounded overlap using the
centered Besicovitch covering lemma \cite[Theorem~2.7(1)]{Mattila}, and sum. Take $\tau$ sufficiently small that the remaining
centers $P_1$ satisfy the size requirement.

Fix $p\in P_1$ and $D_0=B(p,t)$ with population $k$ in the stated range. Suppose $B(p,C_1t)$
contains at most $2k$ retained points. Take a large integer $A>2$ and $\delta<1/(4A)$. Let $R$
be the least radius such that $D=B(p,R)$ contains at least $Ak$ retained points. Then $R>C_1t$
and the interior of $D$ contains fewer than $Ak$ retained points.

There are at least $csk/2$ good incidences in $D_0$. They lie on $\gtrsim_{c,A_0} s^{3/2}\sqrt
k$ distinct lines by Szemerédi--Trotter. Indeed, the mixed term gives this bound and the linear
term in the number of lines gives $\gtrsim_c sk$, which suffices by $k\ge A_0s$.

Take $C_1\ge1/\theta$, so $D_0\subset D^-$. Since $D$ contains at least $Ak$ points of $P$, the
chord estimate gives $\gtrsim_{a,A_0}\tau\sqrt{Ak/s}$ prescribed points of $P_0$ in $D$ on each
of these lines. At most two lie on the boundary circle. Since $k/s\ge A_0$, taking $A$
sufficiently large preserves at least half the lower bound in the interior.

Summing over the lines with good incidences in $D_0$ gives at least $c_0\sqrt A\,sk$ incidences
in the interior of $D$, with $c_0>0$ independent of $A,\epsilon_0,b_0,C_1$. At most $2Csk$ lie
in $B(p,C_1t)$. At each exterior point the directions meeting $D_0$ occupy an arc of length
$O(1/C_1)$, so at most $\epsilon_0sAk$ further incidences are possible if this length is at
most $b_0$. Choose $A$ with $c_0\sqrt A>4C$, then $\epsilon_0<c_0/(4\sqrt A)$ and finally $C_1$
sufficiently large. This is a contradiction.
\end{proof}

\section{Entropy and the populations of real disks}\label{heat:sec}

Keep the hypotheses of Section~\ref{rev:sec}. Assume also that the uniform point measures are
diffuse, in the sense that
\[
 \lim_{b\downarrow0}\limsup_i\sup_x |P\cap B(x,b)|/N=0 .
\]
All implicit constants in this section may depend on the fixed bounds and on the fixed
proportion in the contradiction below.

\begin{theorem}\label{heat:main}
For $p$ sampled uniformly from $P$ we have
\begin{equation}\label{heat:cap}
 \lim_{K\to\infty}\limsup_{i\to\infty}
 \pr\bigl(|P\cap B(p,1/r)|>K s\bigr)=0 .
\end{equation}
In particular, for every $\eta>0$ one can discard at most $\eta N$ points so that every disk of
radius $1/r$ contains at most $C_\eta s$ remaining points. For every fixed $A>0$ and every
sequence $t_i\to0$ of positive numbers we also have
$\pr(|P\cap B(p,t_i/r)|\ge A s)\to0$.
\end{theorem}

\begin{proof}
We show that overcrowding at scale $1/r$ would give a Gaussian local limit after smoothing.
Such a limit has finite mass, contradicting reverse doubling. The main step is to detect a
scale where the logarithm of the smoothed density has nearly scalar Hessian and a nonvanishing
gradient in rescaled coordinates.

\subsection{Entropy at scale $1/r$}

Suppose \eqref{heat:cap} fails. Along a subsequence, at least $\gamma N$ points see more than
$K_i s$ points in their disks of radius $\rho=1/r$, for fixed $\gamma>0$ and $K_i\to\infty$.
Take $P_1\subset P_0\subset P$ from Theorem~\ref{rev:main} with $A_0=1$ and $\eta=\gamma/4$.
Partition the plane into half-open squares of side $\rho$. Each of the indicated points lies
within $2\rho$ of a square containing at least $c K_i s$ original points, for an absolute
$c>0$. There are $\lesssim N/(K_i s)$ such squares, each with boundedly many neighbors at this
distance. Hence the neighboring squares (including the original squares) containing fewer than
$\sqrt{K_i}s$ points of $P_1$ account for $\lesssim N/\sqrt{K_i}$ points of $P_1$.

Draw $X$ uniformly from $P_1$. Write $B$ for its square and $k_b=|b\cap P_1|$ for the
population of a square $b$. We have
\[
 \mathcal E=\E\log(k_B/s)\to\infty,\qquad
 H(B)=\log(|P_1|/s)-\mathcal E=2\log r-\mathcal E+O(1),
\]
where $H$ denotes discrete entropy. Indeed, at least $\gamma N/2$ points of $P_1$ lie in
squares with $k_B\ge\sqrt{K_i}s$, and $\E\log^+(s/k_B)=O(1)$ since there are $O(r^2)$ occupied
squares and $k\log^+(s/k)\le s/e$.

Given $X=p$, draw a prescribed incident line $L$ with weights $w_{p\ell}\asymp 1/s$ summing to
one and satisfying
\begin{equation}\label{heat:isotropy}
 \sum_\ell w_{p\ell} u_\ell u_\ell^{\mathsf T}=I_2/2 .
\end{equation}
To see that these exist, represent the direction $u_\ell=(\cos\theta,\sin\theta)$ by
$e^{2i\theta}$. In every direction at least $as$ of these vectors have projection at least
$\sin\xi$. By separation, the convex set of means under probability weights at most $1/(as)$
contains the disk of radius $\sin\xi$ about zero. Thus we can mix in a small fixed proportion
of uniform weights and still obtain mean zero, which gives \eqref{heat:isotropy}.

Let $h_{b\ell}$ count the prescribed incidences of $\ell$ in $b\cap P_1$. By the entropy chain rule,
\[
 H(B\mid L)\ge H(X)+H(L\mid X)-\log m-\E\log h_{BL}
             \ge\log r-\E\log h_{BL}-O(1).
\]
Given $B=b$, each incidence has probability $\lesssim_{a,\xi,c,C}1/(k_b s)$. The rich-line
bound therefore gives, for $u\ge2$,
\[
 \pr\bigl(h_{BL}>u\max(1,\sqrt{k_b/s})\mid B=b\bigr)
 \lesssim_{a,\xi,c,C} u^{-2}+s^{-1}.
\]
Integrating in $d\log u$ up to $k_b$ gives
\[
 \E\log h_{BL}\le\tfrac12\E\log^+(k_B/s)+O(1+\E\log(k_B)/s)
             =\mathcal E/2+o(\mathcal E).
\]
Thus $H(B\mid L)\ge\log r-\mathcal E/2-o(\mathcal E)$.

\subsection{Gaussian smoothing}

We compare entropy growth in the plane with entropy growth along the incident lines.
For the use of heat flow and isotropic families of projections in entropy inequalities,
see Carlen and Cordero-Erausquin \cite[Section~3]{CCE}. Here we condition on the line
before smoothing along it.

For $t>0$ let $Y_t=X+\sqrt t Z$, where $Z$ is a standard Gaussian vector in $\R^2$ independent
of $(X,L)$. Denote the density of $Y_t$ by $f_t$ and its conditional density given $L=\ell$ by
$f_{\ell,t}$. Write $\bar f_t$ for the density obtained by starting instead with the uniform
law on $P_0$. Use the rescaled derivatives
\[
 D=\sqrt t\,\Grad,\quad b_t=D\log f_t,\quad A_t=D^2\log f_t,\quad
 \bar b_t=D\log\bar f_t,\quad S_{\ell,t}=u_\ell\cdot D\log f_{\ell,t}.
\]
Since $X\in\ell$ given $L=\ell$, the transverse coordinate has independent Gaussian noise and
$S_{\ell,t}$ depends only on the longitudinal coordinate. For functions of $t,Y_t,L$ abbreviate
\[
 \langle W\rangle=\int_{\rho^2}^1\E W(t,Y_t,L)\,\frac{dt}{t} .
\]
We often omit the subscript $t$ and evaluate the functions inside these brackets at $Y_t$. We claim
\begin{equation}\label{heat:energy}
 \langle |b|^2\rangle=2\mathcal E+O(1),\qquad
 \langle |S_L-u_L\cdot b|^2+|b-\bar b|^2\rangle=o(\mathcal E).
\end{equation}

To prove this, write $h$ for differential entropy. At the lower endpoint,
\[
 h(Y_{\rho^2})=H(B)+2\log\rho+O(1),\qquad
 h(u_L\cdot Y_{\rho^2}\mid L)=H(B\mid L)+\log\rho+O(1).
\]
Indeed, in dimension $d$, conditional on the mesh index, the entropy after smoothing is
$d\log\rho+O_d(1)$ by the Gaussian lower bound from conditioning on the original point and the
variance upper bound. Given the noisy observation, the mesh index has bounded conditional
entropy since its difference from the noisy index has bounded second moment. On a line the
square index and longitudinal mesh index determine each other up to bounded multiplicity.

At $t=1$ both differential entropies are bounded. By de Bruijn's identity
\cite{Stam,HNY}, their derivatives at $t>0$ are $\E|b_t(Y_t)|^2/(2t)$ and $\E|S_{L,t}(Y_t)|^2/(2t)$,
respectively. Thus $\langle|b|^2\rangle=2\mathcal E+O(1)$ and $\langle
|S_L|^2\rangle\le\mathcal E+o(\mathcal E)$. By \eqref{heat:isotropy},
\[
 \sum_\ell\pr(L=\ell)u_\ell u_\ell^{\mathsf T}f_{\ell,t}=I_2 f_t/2 .
\]
This gives $\E(u_Lu_L^{\mathsf T}\mid Y_t)=I_2/2$. Taking the divergence and multiplying by
$\sqrt t$ gives $\E(u_L S_L\mid Y_t)=b/2$, so $\langle |S_L-u_L\cdot b|^2\rangle=\langle
|S_L|^2-|b|^2/2\rangle$. Finally, since both densities evolve by the same heat equation, the relative
form of de Bruijn's identity \cite[Proposition~2.1]{HNY} gives
\[
 \frac{d}{dt}\int f_t\log(f_t/\bar f_t)
 =-\frac1{2t}\E|b_t(Y_t)-\bar b_t(Y_t)|^2 .
\]
This relative entropy lies between zero and $\log
2$ since $f_t\le2\bar f_t$. This proves \eqref{heat:energy}. All densities here are finite
Gaussian mixtures, so the integrations by parts have vanishing boundary terms.

\subsection{Detecting a nonconstant profile}

For a symmetric matrix $A$ put $A^\circ=A-\tfrac12(\tr A)I_2$ and use the Euclidean norm of its
entries. We show
\begin{equation}\label{heat:hessian}
 \langle |A^\circ|^2\rangle=o(\mathcal E),\qquad
 \langle |b|^4\rangle\gtrsim\mathcal E .
\end{equation}
We first record the derivative bounds
\begin{equation}\label{heat:moments}
 \langle |b|^6+|A|^2+|A|^3+|DA|^2\rangle\lesssim\mathcal E .
\end{equation}
At each $t>0$, $\log f_t(y)+|y|^2/(2t)$ is convex by the Gaussian mixture formula. On a sector
where $w\cdot b_t(y)\ge |b_t(y)|/2\ge R\ge2$ for a fixed unit vector $w$, translation by $\sqrt
t\,w$ increases $f_t$ by a factor at least $e^{R-1/2}$ and leaves $w\cdot b_t$ at least
$|b_t(y)|/4$. Cover by finitely many sectors and change variables. This bounds the integral of
$|b_t|^2 f_t$ on $|b_t|\ge 2R$ by $O(e^{-R})$ times its full integral. Hence for $2\le q\le6$
we have $\E |b_t(Y_t)|^q\lesssim\E |b_t(Y_t)|^2$.

For $k=2,3$, write $f_t$ as the convolution of $f_{t/2}$ with the Gaussian density of variance
$t/2$ per coordinate. Put one derivative on the first factor and the other $k-1$ on the second.
Then $D^k f_t/f_t$ is the conditional mean, given the sum of the two independent summands, of
$b_{t/2}$ on the first times a fixed polynomial in the standardized Gaussian on the second,
with fixed numerical factors. By Jensen's inequality its $q$th moment is $\lesssim\E
|b_{t/2}(Y_{t/2})|^2$ for $2\le q\le6$. Integration in $dt/t$ gives $O(\mathcal E)$ by
\eqref{heat:energy}. The extra interval $[\rho^2/2,\rho^2]$ contributes $O(1)$ since
$b_t(Y_t)=-\E(Z\mid Y_t)$ has second moment at most two. Expanding the derivatives of $\log
f_t$ now gives \eqref{heat:moments}. In the third derivative the mixed term is bounded using
$|b|^2 |D^2 f_t/f_t|^2\lesssim |b|^6+|D^2 f_t/f_t|^3$.

Let $v_\ell$ be a unit normal to $\ell$, and put $Q_\ell=u_\ell^{\mathsf T}A v_\ell$.
Differentiating the error $e_\ell=S_\ell-u_\ell\cdot b$ transversally gives $v_\ell\cdot D
e_\ell=-Q_\ell$. Integration by parts against $f_{\ell,t}$ yields
\[
 \langle Q_L^2\rangle=
 \big\langle e_L\big(v_L\cdot D Q_L+
                Q_L v_L\cdot D\log f_{L,t}\big)\big\rangle .
\]
The expression multiplying $e_L$ has integrated second moment $O(\mathcal E)$. Indeed $v_L\cdot
D\log f_{L,t}(Y_t)=-v_L\cdot Z$, and differentiating the Gaussian kernel twice gives
\[
 \E(|Z|^2\mid Y_t)=2+\tr A+|b|^2 .
\]
Since $|A|^2|b|^2\lesssim |A|^3+|b|^6$, \eqref{heat:moments} bounds both $\langle|DA|^2\rangle$
and $\langle |A|^2(2+\tr A+|b|^2)\rangle$. Cauchy--Schwarz and \eqref{heat:energy} give
$\langle Q_L^2\rangle=o(\mathcal E)$. Given $X,Y_t$ the directions retain their original
weights. On the arc between the eigenvectors of $A$ trimmed by $\xi/2$ at either end, $|Q_L|\ge
|A^\circ|\sin(\xi)/\sqrt2$. This arc has probability bounded below, proving the first part of
\eqref{heat:hessian}.

Differentiating $\E|b_t(Y_t)|^2/t$ in the heat equation gives $-\E |A_t(Y_t)|^2/t^2$. Indeed,
for $g=\Grad\log f_t$ we have $\partial_t g=\Delta g/2+(g\cdot\Grad)g$, and integration by
parts in $\partial_t\int f_t|g|^2$ gives $-\int f_t|\Grad g|^2$. Integrating with weight $t$
and using the endpoint bounds yields $\langle |A|^2\rangle=2\mathcal E+O(1)$. In dimension two,
for $h=\sqrt{f_t}$,
\[
 \int |D^2h|^2=2\int |(D^2h)^\circ|^2,\qquad
 D^2h=\tfrac12 h\big(A+bb^{\mathsf T}/2\big).
\]
The first equality follows by integrating the product of the two pure second derivatives by
parts twice. Consequently $\langle |A|^2\rangle\lesssim\langle |A^\circ|^2+|b|^4\rangle$,
proving \eqref{heat:hessian}.

\subsection{The limiting Gaussian contradicts reverse doubling}

Consider the measure $f_t(z)\,dz\,dt/t$ on $\rho^2\le t\le1$. By
\eqref{heat:energy}--\eqref{heat:moments} the set $c\le|b_t(z)|\le C$ has measure
$\gtrsim\mathcal E$ for suitable fixed $c,C>0$. Indeed its complement contributes at most
$c^2\langle |b|^2\rangle+C^{-2}\langle |b|^6\rangle$ to the fourth moment. On this set $z$ is
bounded since $\sqrt t\,b_t(z)=\E(X\mid Y_t=z)-z$.

Write $F(v)=f_t(z+\sqrt t\,v)/f_t(z)$, and define $\bar F$ similarly with $\bar f_t$. We can
choose $(t,z)$ in the indicated set along a subsequence so that $t\to0$, $r^2t\bar
f_t(z)\to\infty$, and
\begin{align*}
 \int_{|v|\le R}F|\Grad\log F|^2&\le C_0 R^3 &&(R\ge1),\\
 \int_{|v|\le R}F\bigl(|(\Grad^2\log F)^\circ|^2+
                  |\Grad\log F-\Grad\log\bar F|^2\bigr)&=o(1)
                     &&(R\text{ fixed}).
\end{align*}
In fact $t$ bounded away from zero costs bounded measure, and $r^2t\bar f_t(z)\le M$ costs
$O(M)$ in the bounded region since $f_t\le2\bar f_t$ and $\int_{\rho^2}^1dt/(r^2t^2)\le1$.
Integrating the two left sides against our measure and translating $z$ gives $O(R^2\mathcal E)$
and $o_R(\mathcal E)$, respectively. Apply Markov's inequality on dyadic radii, summing the
first errors with $C_0$ large and using a diagonal choice for the second.

We justify compactness. The convex function $\log F(v)+|v|^2/2$ vanishes at zero, so
$v\cdot\Grad\log F\ge\log F-|v|^2/2$. On $|v|\le R$ where $\log F>R^2/2+R$ the gradient has
norm at least one. The first integral bound thus bounds $\int_{|v|\le R}F$ for every fixed
$R\ge1$. We have
\begin{equation}\label{heat:posterior}
 e^{|v|^2/2} F(v)=\int e^{v\cdot q}\,d\tau(q),
 \qquad \tau=\operatorname{Law}\big((X-z)/\sqrt t\mid Y_t=z\big).
\end{equation}
Integrating on unit balls centered at $\pm M$ times each coordinate vector and using Jensen's
inequality bounds all exponential moments of $|q|$, uniformly for each fixed exponent. Thus $F$
has bounded derivatives of all orders and a positive lower bound on compact sets. Along a
subsequence it converges locally smoothly to $F_\infty>0$.

The second integral bound makes the Hessian of $\log F_\infty$ scalar. Its mixed derivative
vanishes, so the two equal pure derivatives depend on separate coordinates and are constant.
Hence for some $a\in\R^2$ and $\lambda\in\R$,
\[
 F_\infty(v)=\exp(a\cdot v+\lambda|v|^2/2),\qquad |a|\ge c .
\]
The first integral bound excludes $\lambda\ge0$ by growth along a sector about $a$. In
particular $F_\infty$ is integrable.

We also have $\bar F\to F_\infty$ locally uniformly. Indeed the gradients of $\log\bar F-\log
F$ tend to zero in local $L^2$. On each ball, subtract the mean from the convex function
$\log\bar F+|v|^2/2$. Poincar\'e's inequality bounds its $L^2$ norm, hence also its values and
slopes on smaller balls. For the latter facts, averaging on small balls gives an upper bound, a
large negative value forces comparably negative values on a smaller ball by convexity, and
secant slopes bound the interior slopes. The original value zero at the origin bounds the
subtracted mean. Local compactness and the gradient convergence now give the assertion.

Let $\mu$ be the uniform law on $P_0$, and divide its image under $x\mapsto(x-z)/\sqrt t$ by
$t\bar f_t(z)$ to obtain $\sigma_i$. By the barred version of \eqref{heat:posterior},
\[
 d\sigma_i(q)=2\pi e^{|q|^2/2}\,d\bar\tau(q),
\]
where $\bar\tau$ is the corresponding conditional law starting from $\mu$. Its exponential
moments are uniformly bounded as above. Pass to a weak limit of $\bar\tau$. Then $\sigma_i$
converges vaguely to a measure $\sigma$ whose convolution with the standard Gaussian density
equals $F_\infty$, by \eqref{heat:posterior} and the exponential moments. Integration gives
$0<\sigma(\R^2)<\infty$.

Since the conditional laws $\tau$ are uniformly tight and $X\in P_1$, there is $p_i\in P_1$
with $|p_i-z|\le C_2\sqrt t$ for fixed $C_2$. Let $C_1,\delta$ be the constants from
Theorem~\ref{rev:main}. Choose $R>C_2$ so the disk about zero of radius $R-C_2$ contains over
three quarters of the mass of $\sigma$, and both $R-C_2$ and $C_1R+C_2$ are continuity radii.
Comparing these disks with those about $p_i$ shows that enlarging $B(p_i,R\sqrt t)$ by $C_1$
increases its $P_0$ population by a factor less than two. The smaller population is $\gtrsim
|P_0|t\bar f_t(z)$, so its ratio to $s$ tends to infinity. Diffuseness gives the upper bound
$\delta N$ for all sufficiently large $i$. This contradicts Theorem~\ref{rev:main} and proves
\eqref{heat:cap}.

Discard points with more than $Ks$ neighbors in their radius-$1/r$ disks. Covering any such
disk by boundedly many half-radius disks yields the asserted cap, since each occupied
half-radius disk lies in a radius-$1/r$ disk about a remaining point. Finally take $A_0=A/2$
and an arbitrarily small exceptional proportion $\epsilon$ in Theorem~\ref{rev:main}. Outside
$O(\epsilon)N$ centers every centered disk retains at least half its points in $P_0$, by the
centered Besicovitch covering lemma applied to disks witnessing failure. At such a center in
$P_1$, a population of $As$ in a $t_i/r$ disk forces the population divided by $s$ in its $1/r$
disk to tend to infinity. Indeed iterate reverse doubling until the next enlargement exceeds
radius $1/r$ or the population passes $\delta N$. This contradicts \eqref{heat:cap} on any
fixed positive proportion of centers, proving the last assertion.
\end{proof}

\section{A finite cover for conditional averages}\label{sec:compact}

We now prove Theorem A by contradiction. We return to $j$ for the stage and $N$ for the input
index. If Theorem A fails, take counterexamples with $D=C=1/c\to\infty$. Use projective duality
to arrange $r\le s$ for this argument. Indeed the conclusion is symmetric under duality, and
both parameters still tend to infinity. Apply Steps 1 and 2, including the pruning, to this
sequence in the chosen orientation. Use the resulting incidence law $\omega$ throughout the
proof of Theorem A. It has the form
\[
 \omega(p,\ell)=a(p)b(\ell)/Z\quad\text{on its support},\qquad
 0\le a,b\le B_j,\quad Z\asymp_j T^2 ,
\]
since pruning restricts the two vertex sets and rescales by a common factor. For a function $f$
on points write $Kf(\ell)=\E_\omega(f(p)\mid\ell)$.

\begin{lemma}\label{lem:compact}
For every $\eta>0$, at each sufficiently large fixed stage $j$ and on every sufficiently late
input there, $\{Kf:|f|\le1\}$ has an $\eta$-net in $L^2(\kappa)$ with at most $C_{j,\eta}$
elements.
\end{lemma}

\begin{proof}
It suffices to treat real functions, since we can take the two parts of a complex function
separately. Choose a balanced frame in the original real drawing. Fix a small $\zeta>0$ in
terms of $\eta$. Throughout, omit incidences from conditional sums without changing the
denominator. Omitting total mass $O(\zeta)$ changes each conditional average by $O(\sqrt\zeta)$
in $L^2$, by Jensen's inequality.

\paragraph{1. Use the real disk bound.}
Take $j$ sufficiently large for Lemma~\ref{real:regular} with loss $\zeta$. For this fixed $j$,
discard points of degree exceeding $Cs$ and those failing the angular bound. The loss is at
most $2\zeta$ for sufficiently large $C=C(j,\zeta)$ by the dual rich-line estimate and
\eqref{real:floors}.

Divide the remaining points among the finitely many charts of Section~\ref{sec:real-reg}. In
each chart with a positive limiting fraction of $n$ points, Lemma~\ref{real:regular} gives the
hypotheses of Theorem~\ref{heat:main}, using all prescribed lines at those points. The point masses are
$O_{j,\zeta}(1/n)$ by the degree bound. Thus outside additional mass $\zeta$ we obtain
\begin{equation}\label{compact:cap}
      \#\{\text{retained points in any projective ball of radius }1/r\}
               \lesssim_{j,\zeta}s .
\end{equation}
Indeed, on each chart projective and Euclidean distances are comparable. To justify uniformity,
if no fixed bound worked, pass to a violating sequence on which all chart fractions converge.
Charts with zero limiting fraction cost $o(1)$ mass, and the theorem on the others gives a
fixed bound, a contradiction.

By averaging the line at infinity over rotations, put all but another $\zeta$ of point mass in
one bounded affine disk. Write $P_0$ for the points left. Keep only lines giving at least half
their conditional probability to $P_0$. The loss is $O(\zeta)$ and every such line contains
$\gtrsim_{j,\zeta} r$ points of $P_0$ by \eqref{real:floors}.

\paragraph{2. Count squares and separated pairs.}
Divide this disk by a square grid of side $B/r$, for a large fixed $B$. Each square $C$
contains $O_{j,\zeta}(B^2s)$ points by \eqref{compact:cap}. Thus $\sum_C
|C|^2\lesssim_{j,\zeta} B^2 T^2$, identifying squares with their points. The number of pairs
$(C,\ell)$ with at least one incidence is at most $\theta T^2$, where
$\theta\lesssim_{j,\zeta}1/B$, since a line crosses $O_{j,\zeta}(r/B)$ squares. Drop pairs with
more than $R$ incidences. By the rich-line estimate the cost in incidences is
\[
  \lesssim\sum_C (|C|^2/R^2+|C|)\lesssim_{j,\zeta} B^2 T^2/R^2+n .
\]
Choose $R$ large after $B$ to make the lost probability at most $\zeta$.

When choosing the stage take $\gamma>0$ from \eqref{rig:angular} so that outside line mass
$\zeta/2$ every point ball of radius $\gamma$ has conditional probability at most $\zeta/2$. If
we sample $\ell$ with law $\kappa$, then $p,q$ independently from $\omega(\cdot\mid\ell)$,
their probability of projective distance below $\gamma$ is at most $\zeta$.

Two squares supporting a pair at distance at least $\gamma$ determine a strip of width
$O_{B,\gamma,\zeta}(1/r)$ containing the portion in the bounded disk of every line supporting
such a pair. This follows by varying the two endpoints by at most the square diameters. The
strip contains $O_{j,B,\gamma,\zeta}(n/r)$ points of $P_0$ by \eqref{compact:cap}. Each
supporting line contains $\gtrsim_{j,\zeta} r$ of them, counting before the deletion of crowded
square--line pairs. Hence their number is
\[
 \lesssim_{j,B,\gamma,\zeta} (n/r)^2/r^3+(n/r)/r
       =s^2/r+s\le 2m/r^2 .
\]
This is the only use here of $r\le s$.

\paragraph{3. A finite approximation for a bounded matrix.}
We use the following observation twice. Given $|A_{ih}|\le M_0$ for a real symmetric $d\times d$ matrix, put
\[
    Q(z)=d^{-2}\sum_{i,h} A_{ih}z_i z_h .
\]
For any $\delta>0$ and any subset of $[-1,1]^d$ we can choose a bounded number of
representatives $z'$ in the subset so that every $z$ there satisfies $|Q(z-z')|\le\delta$ for
some representative. The bound depends only on $M_0,\delta$. Indeed $A/d$ has Hilbert--Schmidt
norm at most $M_0$, so only $O(M_0^2/\delta^2)$ eigenvalues have modulus above $\delta/8$. In
the norm $(d^{-1}\sum z_i^2)^{1/2}$ the cube lies in the unit ball. Cover its projection to
those eigenspaces by balls of radius $\sqrt{\delta/(8(1+M_0))}$ and choose a representative in
each occupied ball. The large and small eigenvalues each contribute at most $\delta/2$ to the
error.

\paragraph{4. Approximate inside each square.}
Let $S_{C\ell}$ be the points in square $C$ forming retained incidences with $\ell$, and put
$a(S)=\sum_{p\in S}a(p)$. Write $K_0$ for the retained conditional sums. Jensen's inequality
for the weighted averages on each line gives
\[
 \|K_0g\|_2^2\le
  \frac1Z\sum_{C,\ell:\,a(S_{C\ell})>0}
   \frac{b(\ell)}{a(S_{C\ell})}
         \left|\sum_{p\in S_{C\ell}}a(p)g(p)\right|^2 .
\]
Indeed the weight of each square average conditional on $\ell$ is
$b(\ell)a(S_{C\ell})/(Z\kappa(\ell))$, with the unused weight placed at zero. For $|g|\le2$ the
diagonal after expansion costs at most $4B_j^2$ per square--line pair before dividing by $Z$,
hence $O_j(\theta)$ in total. On each square the off-diagonal entries before division by $Z$
are bounded by $B_j^2$, since two points determine at most one line and
$a(p)a(q)/a(S_{C\ell})\le B_j$.

Apply the observation with accuracy $\delta$ to the cube of tests on $C$. For each $|f|\le1$,
concatenate the chosen representatives to get $f_0$. With $g=f-f_0$ we obtain
\[
 \|K_0(f-f_0)\|_2^2
     \lesssim_{j,\zeta}\theta+\delta T^{-2}\sum_C |C|^2
     \lesssim_{j,\zeta}\theta+\delta B^2 .
\]
Choose $B$ large enough and then $\delta$ small enough to make this at most $\zeta$. There are
now boundedly many choices per square.

\paragraph{5. Approximate all squares together.}
Index the pairs (square, representative) by $i=1,\ldots,d$, with
$d\lesssim_{j,\zeta,B,\delta}r^2$. Encode $f_0$ by a vector $z\in\{0,1\}^d$ selecting one
representative per square. This gives a linear map $U$ with $Uz=K_0f_0$. We apply the same
observation to the quadratic form $\|Uz\|_2^2$ after dropping close pairs.

Indeed sample $\ell,p,q$ as in part 2. The entry of the form for indices $i,h$ is the expected
product of the corresponding representative values at $p,q$, counted only when both incidences
are retained and each point lies in the indicated square. Dropping pairs at distance below
$\gamma$ changes the form by at most $4\zeta$ on differences of selection vectors, since their
point functions have modulus at most two. Each remaining entry has absolute value
\[
 \lesssim_{j,B,\gamma,\zeta}
 \frac{m}{r^2}\cdot R^2\cdot\frac1{mr^2}
 =\frac{R^2}{r^4}.
\]
These factors count supporting lines, pairs per line and the maximum probability of an ordered
triple, respectively. For the last bound use \eqref{real:floors}. Thus multiplying the entries
by $d^2$ gives a bounded matrix. The observation with accuracy $\zeta$ supplies boundedly many
selection vectors whose images approximate all the others with squared error at most $5\zeta$.
Combining the three errors proves the lemma for sufficiently small $\zeta$ in terms of $\eta$.
\end{proof}

\section{Bounding the number of realizations and the degree}\label{sec:degree}

We complete Theorem A. Closeness of $KX$ implies closeness of both projectors $X,Y$ by
conditional isotropy. This lets us apply Step 1 to realizations in the same part of a finite
cover.

\paragraph{Choosing the stage.}
For each $j$ take the input late enough that all marginal atoms are at most $1/j$, using
Lemma~\ref{lem:weights} and the fact that pruning retains mass $1-o(1)$. Apply
Theorem~\ref{rig:main} to the pruned law. Pruning changes all three probability measures by
$o(1)$ in total variation, so the hypotheses still hold. In particular, for some $\delta>0$, at
all sufficiently large stages on all sufficiently late inputs we can choose common subsets
$P^\circ,L^\circ$ of masses at least $.99$ as in part 3 of that theorem. Indeed if no such
$\delta$ existed, taking thresholds $1/k$ and stages $j_k\ge k$ with counterexamples would
contradict part 3 along a diagonal sequence. The same principle applies to the uniform errors
in part 1 and the choices of fixed angular scales in part 2. Take $\delta\le1$.

\paragraph{Covering all the realizations.}
Let $K^*$ denote conditional averaging from lines to points under $\omega$. For matrix-valued
functions take the $L^2$ norm using the Hilbert--Schmidt norm of the values. The estimates
\eqref{rig:isotropy} imply, for every balanced injective complex realization,
\[
 \|Y-(I-2KX)\|_2+\|X-(I-2K^*Y)\|_2=o(1).
\]
Fix $\eta=\delta/1000$. Take one sufficiently large stage $j$ so that the last error is at most
$\eta$, the preceding common subsets exist, and Lemma~\ref{lem:compact} applies at accuracy
$\eta$ to the original real drawing put in a balanced real frame. We henceforth fix this $j$.
The law and the two averaging operators are the same for every realization, including the real
drawing.

Balance each injective realization. For each of the nine complex entries of $KX$, choose an
approximating net element. This gives a bounded number of possible lists, independently of the
input size. Two balanced realizations giving the same list satisfy
\[
 \|KX_1-KX_2\|_2\le 6\eta,\qquad
 \|Y_1-Y_2\|_2\le14\eta,\qquad
 \|X_1-X_2\|_2\le30\eta .
\]
The last inequality uses that $K^*$ is a contraction on $L^2$ by Jensen's inequality. Thus
$D<\delta$. They agree projectively on $P^\circ,L^\circ$. Undoing the balancing transformations
preserves projective equivalence.

The common subsets carry joint mass at least $.98$, so by Lemma~\ref{lem:weights} they support
at least $c_jT^2$ incidences for some $c_j>0$. The Szemerédi--Trotter theorem implies
$|P^\circ|\gtrsim_j n$, $|L^\circ|\gtrsim_j m$, since $n+m=o(T^2)$. Every injective realization
of the original graph restricts to one of the realizations just considered. The subsets and the
bounds, now fixed independently of the input size, contradict the choice of sequence. This
proves Theorem A.

\paragraph{Passing from realizations to a number field.}
We prove Corollary B. By increasing the margin if needed, $P'$ contains four points in general
position. Indeed a collinear set supports at most $n+m$ incidences. Choose three noncollinear
points, then a fourth off the union of their three joining lines. Order these four points and
apply the unique real projectivity taking them to
\[
 [1:0:0],\quad[0:1:0],\quad[0:0:1],\quad[1:1:1].
\]
Normalize each point and line coefficient vector by making its first nonzero coordinate one.
Let $F$ be the subfield of $\R$ generated over $\Q$ by the normalized entries on $P',L'$. Let
$F_1$ be the corresponding field for the entire configuration in this frame.

Each embedding $F\hookrightarrow\C$ extends to $F_1$. To see this, map a finite transcendence
basis of $F_1/F$ to algebraically independent complex numbers over the image of $F$, and extend
through the finite algebraic extension by algebraic closedness. Such numbers exist since $F$ is
countable. Applying the resulting map to the normalized vectors preserves all incidences and
distinctness on both sides. Different embeddings of $F$ produce inequivalent restrictions,
since a projectivity fixing the four displayed points is the identity. Thus $F$ has at most $C$
embeddings. A finitely generated extension of $\Q$ of positive transcendence degree has
infinitely many embeddings by the same basis argument. Hence $F$ is a number field, and
separability gives $[F:\Q]\le C$.

\proofstep{4}{Heights and pairs on a common line}
The field has bounded degree. We bound its discriminant in terms of the point heights,
then show that excessive heights force many short pairs to agree modulo large prime
powers, as quantified in \eqref{join:window}.

\section{A discriminant bound for incidences over a number field}\label{disc:sec}

\paragraph{Local matrices and heights.} Let $F\subset\R$ be a number field of degree $d$ and
absolute discriminant $D$. For each place $v$ of $F$ above a place $w$ of $\Q$, let
$F_v$ be the completion, $d_v=[F_v:\Q_w]$ and $|\cdot|_v$ the absolute value extending
the usual one at $w$. For $z=(z_1,z_2,z_3)\in F_v^3$ put
\[
 \|z\|_v =
 \begin{cases}
  (|z_1|_v^2+|z_2|_v^2+|z_3|_v^2)^{1/2} & \text{if $v$ is real or complex},\\
  \max_{1\le i\le3}|z_i|_v & \text{if $v$ is finite}.
 \end{cases}
\]
At each place choose $M_v\in\GL_3(F_v)$, integral unimodular at almost all finite
places, with $\prod_v|\det M_v|_v^{d_v}=1$. For $0\ne x,y\in F^3$ define
\[
 H([x])=\prod_v\|M_v x\|_v^{d_v},\qquad
 H^*(\ell_y)=\prod_v\|M_v^{-\mathsf T}y\|_v^{d_v}.
\]
Rescaling either representative by $a\in F^\times$ multiplies its height by
$\prod_v|a|_v^{d_v}=1$ by the product formula \cite[Theorem~7.15]{Milne}.
These are the $d$-th powers of the twisted heights in Thunder \cite[Section~2]{Thunder},
with dual matrices for lines.

\paragraph{Field hypothesis.}
A projective frame consists of four points, no three collinear. Normalize an ordered frame in
$P$ to the three coordinate points and $[1:1:1]$ by a projectivity over $F$. We say the points
generate $F$ projectively if the ratios of nonzero coordinates in the normalized configuration
generate $F$ over $\Q$. This does not depend on the chosen frame, since changes from one
normalized frame to another use field operations on the normalized points.

\begin{theorem}\label{disc:main}
Fix $d$ and $c>0$. Suppose $P$ consists of $n=r^2s$ points of $\PP^2(F)$ generating $F$
projectively, and $L$ consists of $m=rs^2$ projective lines over $F$. Assume $I(P,L)\ge c
r^2s^2$ and $r,s$ are sufficiently large in terms of $c$. If $H(p)\le H$ for all $p\in P$, then
\[
 \log H\ge\tfrac13\log n+c_d\log D-O_{d,c}(1)
\]
for some $c_d>0$. The estimate is uniform in the local matrices. No upper bound on the heights
of the prescribed lines is needed.
\end{theorem}

\subsection{Counting scalars with local bounds}

We count scalars subject to local bounds. Separating the systems of bounds will
control the multiplicity of projective representatives in terms of the discriminant.

A system of radii is a tuple $R=(R_v)_v$ of positive reals, with $R_v\in |F_v^\times|_v$ at
finite places and $R_v=1$ at almost all of them. Its degree in multiplicative notation is
$|R|=\prod_v R_v^{d_v}$. For a fixed degree $H$, choose a maximal collection $\mathcal C$ of
systems $R$ satisfying $|R|=H$, separated in the following sense. Two different members $R,R'$
cannot satisfy, for any $a\in F^\times$,
\[
 R'_v=|a|_v R_v\quad(v\text{ finite}),\qquad
 |\log R'_v-\log R_v-\log|a|_v|\le1\quad(v\mid\infty).
\]
Such a collection exists by the maximal principle, or by greedy selection and the finite bound
below. For a fixed system $S$, let $N(RS)$ be the number of nonzero $x\in F$ with $|x|_v\le
R_vS_v$ for all $v$. Write $W=H|S|$.

\begin{lemma}\label{scalar}
For $W\ge1$ one has
\[
 1+N(RS)\lesssim_d 1+W^{1-1/d}+W/\sqrt D,
 \qquad
 \sum_{R\in\mathcal C} N(RS)\lesssim_d W(1+\log D)^{O_d(1)}.
\]
\end{lemma}
\begin{proof}
We prove the single-system estimate first. Write $T=RS$. The finite inequalities are equivalent
to $x\in\mathfrak a$ for a fractional ideal $\mathfrak a$ of norm
$\prod_{v\nmid\infty}T_v^{-d_v}$. Under the Minkowski embedding with the archimedean
coordinates divided by $T_v$, the resulting lattice has covolume $2^{-r_2}\sqrt D/W$, where
$r_2$ counts complex places \cite[Proposition~4.26]{Milne}. Every nonzero vector has sup norm at least $W^{-1/d}$ in these
scaled coordinates by the product formula. If the points in the product of the unit disks and
intervals span a real space of dimension at most $d-1$, packing in this space gives
$O_d(W^{1-1/d})$ points. If they span the full space, triangulate the convex hull using all
lattice points under consideration. The volume of each full-dimensional simplex is at least the
lattice covolume divided by $d!$, proving the estimate.

For the sum, a counted pair $(R,x)$ gives an integral ideal $\mathfrak b=(x)\mathfrak a^{-1}$
of norm at most $W$. At infinity put $u_v=\log(T_v/|x|_v)\ge0$. Then
\[
 \sum_{v\mid\infty} d_v u_v=\log(W/\Nm\mathfrak b).
\]
The finite ratios $T_v/|x|_v$ are determined by $\mathfrak b$. For a fixed $\mathfrak b$, all
the vectors $(u_v)$ in a given unit cube come from at most one $R$, by separation applied to
the ratio of two candidate elements. For that $R$ the elements in the same cube differ by a
unit whose conjugates all have modulus $\le e$. There are $O_d(1)$ such units by the
coefficient bound on their monic minimal polynomials. Thus the number of pairs giving a fixed
$\mathfrak b$ is $O_d((1+\log(W/\Nm\mathfrak b))^d)$. The number of ideals of norm $\le W$ is
$O_d(W(1+\log W)^{d-1})$. Indeed the number at each integer norm is bounded by the $d$-fold
divisor function, by comparing the Euler factors prime by prime, and the assertion follows by
the harmonic sum. We get the preliminary bound
\[
 \sum_{R\in\mathcal C} N(RS)\lesssim_d W(1+\log W)^{2d}.
\]
This applies to every finite subcollection, independently of maximality. Choose $S$ so that
$W=C_d\sqrt D$ with sufficiently large $C_d$. Minkowski's convex body theorem \cite[Theorem~4.19]{Milne} in the scaled
lattice gives $N(RS)\ge1$ for all $R$, so
$|\mathcal C|\lesssim_d\sqrt D(1+\log D)^{2d}$.
For $W\le D^d$ use the preliminary bound, and for $W>D^d$ combine this cardinality estimate
with the single-system estimate. This proves the claimed sum without any dependence on ideal
classes or on a choice of generators of the unit group.
\end{proof}

\subsection{Counting points on a line and in the plane}

We apply the scalar estimate one coordinate at a time in a basis adapted to a line. The
resulting count will also be used with modified local norms in Step 5.

For a line $\ell$ over $F$ write $h=H^*(\ell)$. We consider the points of height at most $H$,
assuming they span and at least two lie on $\ell$. Choose an $F$-basis $b_1,b_2,b_3$ of $F^3$
consisting of representatives of such points, with $b_1,b_2$ on $\ell$. Put
$V_i=\operatorname{span}_F(b_1,\ldots,b_i)$ and $V_0=0$. Denote by $g_{iv}$ the quotient norm
of $b_i$ modulo $V_{i-1}(F_v)$ for the local norm $x\mapsto\|M_vx\|_v$. Define
\[
 W_i=H\prod_v g_{iv}^{-d_v}.
\]
Every $W_i\ge1$ by the height bound on $[b_i]$. The determinant and exterior-square norm
identities for these nested subspaces give
\[
 W_1 W_2=H^2/h,\qquad W_3=Hh,\qquad W_1W_2W_3=H^3.
\]
Indeed the first two quotient lengths multiply locally to the norm of $M_v b_1\wedge M_v b_2$,
with the Euclidean exterior norm at infinity and the largest minor at finite places. These
identities follow by orthogonal reduction at infinity and integral unimodular elimination at
finite places. The cross product is $\det(M_v)M_v^{-\mathsf T}(b_1\times b_2)$ and $b_1\times
b_2$ represents $\ell$. The determinant identity for all three factors follows in the same way
and uses the product formula for $\det(b_1,b_2,b_3)$.

\begin{lemma}\label{height:count}
With this notation, the number of points of height at most $H$ on $\ell$ is
\[
 \lesssim_d W_1W_2 (1+\log D)^{O_d(1)}.
\]
For $0<\theta\le1/2$, if $W_1W_2\ge D^\theta$ and $W_3\ge D^\theta$, the total number of points
of height at most $H$ is
\[
 \lesssim_d H^3 D^{-\theta/(2d)}(1+\log D)^{O_d(1)}.
\]
Without either lower bound the total is $\lesssim_d H^3(1+\log D)^{O_d(1)}$.
\end{lemma}
\begin{proof}
For each projective point of height at most $H$, enlarge the archimedean bounds on its
representative to get a system of radii of degree $H$. By maximality of $\mathcal C$ we can
rescale the representative by an element of $F^\times$ to obtain one with local norms at most
$R_v$ at finite places and $e R_v$ at infinity for some $R\in\mathcal C$. Choose one such pair
of system and representative for each point.

For fixed $R$, count the representatives by their coordinates in the basis $b_i$, starting with
the last nonzero coordinate and continuing downwards. Define $S_{iv}=g_{iv}^{-1}$ at finite
places and $S_{iv}=2e g_{iv}^{-1}$ at infinity, and let $N_i(R)=N(RS_i)$. For last nonzero
coordinate $j$, the quotient inequality gives at most $N_j(R)$ choices. With all higher
coordinates fixed, the differences in coordinate $i$ satisfy the corresponding scalar
inequalities by the quotient norm of the difference of two representatives. Thus at most
$1+N_i(R)$ choices occur. The total for last index $j$ is bounded by
\[
 \sum_{R\in\mathcal C}N_j(R)\prod_{i<j}(1+N_i(R)).
\]
Use Lemma~\ref{scalar} to sum the $j$-th factor, and its single-system bound to estimate each
earlier factor by $O_d(W_i)$. The cases $j=1,2$ give the line bound, and including $j=3$ gives
the unrestricted bound. Under the two lower bounds, at least one of $W_1,W_2$ is at least
$D^{\theta/2}$, so its single-system estimate improves to $O_d(W_iD^{-\theta/(2d)})$. This
saves the indicated power for $j=3$, while the line bound already saves $1/W_3$. All arguments
also apply with the roles of points and lines reversed.
\end{proof}

\subsection{How rich lines force a discriminant bound}
\begin{proof}[Proof of Theorem~\ref{disc:main}]
We first show $D\lesssim_d H^{O_d(1)}$. The determinant of three independent point lifts shows
$H\ge1$. In a frame with ordered lifts $b_1,b_2,b_3,q$ define $D_i(x)$ to be
$\det(b_1,b_2,b_3)$ with column $i$ replaced by $x$. The normalized coordinate ratios of
another point with lift $x$ are
\[
 \frac{D_i(x)D_j(q)}{D_j(x)D_i(q)}.
\]
For each such defined value $z$, its scalar height $\prod_v\max(1,|z|_v)^{d_v}$ is at most
$H^6$. Indeed the numerator and denominator are products of two minors with exactly the same
multiset of column labels. Bound their local maximum by the corresponding product of local
norms, with the factor $|\det M_v|_v^{-2}$ canceling globally. By the field hypothesis these
ratios separate every pair of embeddings of $F$. Take at most $\binom d2$ of them separating
all pairs. A bounded integer linear combination separates all pairs simultaneously, since each
failure imposes a proper linear equation on its coefficients. This yields a primitive element
$\alpha$ of scalar height $A\lesssim_d H^{O_d(1)}$. The norm of its denominator ideal is an
integer $q_0\le A$ such that $q_0\alpha$ is integral. Each conjugate of this integral generator
has absolute value $\le A^2$. The bound on $D$ follows from the discriminant of its power
basis. In particular, for large $D$ we may fix $0<\kappa\le1/4$ depending only on $d$ such that
$H\ge D^\kappa$.

Prune the incidence graph by iteratively removing points of degree below $cs/4$ and lines of
degree below $cr/4$. The cost is at most half the incidences, so the surviving line count is
$\gtrsim_c m$ and the surviving point count is $\gtrsim_c n$ by the real Szemerédi--Trotter
theorem. For a collinear point set or a concurrent line family the incidence count is at most
$n+m$, so both surviving sides span once $r,s$ are large. Every surviving line has height $\le
H^2$, by the cross product of any two incident point lifts. Among any three independent
surviving lines at least one has height $\ge1$, by the determinant inequality, and likewise
among any three independent surviving points.

\paragraph{The two ranges of the line degree.}
For bounded $D$ the unrestricted estimate of Lemma~\ref{height:count} suffices. For large $D$
put $\theta=\kappa/(100d)$ and $\eta=\theta/(10d)$. Suppose for a contradiction that $H^3\le
nD^\eta$.
If $r\ge D^{2\theta}$, take a surviving line $\ell$ of height $h\ge1$. The line bound of
Lemma~\ref{height:count} gives
\[
 W_1W_2\gtrsim_{d,c}r(1+\log D)^{-O_d(1)}\ge D^\theta
\]
for sufficiently large $D$, and $W_3=Hh\ge D^\kappa$. Hence
\[
 n\lesssim_d H^3 D^{-\theta/(2d)}(1+\log D)^{O_d(1)},
\]
contradicting the assumption.

If $r<D^{2\theta}$ then $s=n/r^2\ge D^{3\kappa-\eta-4\theta}\ge D^{2\kappa}$. Apply
Lemma~\ref{height:count} in the dual plane to the surviving lines with height bound $H^2$,
taking as the distinguished dual line a surviving point of height at least one. This dual line
contains $\gtrsim_c s$ of the surviving dual points. Its first two scalar widths have product
at least $D^\kappa$ by the line bound, and the third width is at least $H^2\ge D^\kappa$.
Consequently
\[
 m\lesssim_{d,c} H^6D^{-\kappa/(2d)}(1+\log D)^{O_d(1)}.
\]
But $m=n^2/r^3\ge H^6 D^{-2\eta-6\theta}$, a contradiction since $2\eta+6\theta<\kappa/(2d)$.
This proves the claim with $c_d=\eta/3$.
\end{proof}

\section{The field and the height cutoff}\label{endgame:heights}

Return to the sequence of putative counterexamples with $K\to\infty$. We will reduce the
theorem to one upper bound on heights. Keep the original sizes $n,m$ throughout, padding by
isolated vertices when taking uniform averages.

\paragraph{1. Minimize the degree.}
By Corollary B, after a real projectivity there are subsets supporting $\gtrsim_\epsilon T^2$
incidences defined over a real number field of bounded degree. Choose the smallest integer $d$
achievable along any subsequence on subsets supporting a fixed positive fraction of $T^2$. The
field may vary with the input. Pass to such a subsequence and restrict to such subsets. No
further restriction with a fixed positive incidence proportion can decrease the degree on
infinitely many inputs.

\paragraph{2. Choose the local matrices.}
Apply Steps 1 and 2 afresh. At each sufficiently large fixed stage $j$, the retained graph
supports $\gtrsim_j T^2$ incidences. Normalize a frame of retained points, and let $F\subset\R$
be the field generated by all the resulting point and line coordinates, taking ratios in each
homogeneous vector. Its degree is at most $d$, hence exactly $d$ for all late inputs by
minimality.

Every embedding gives an injective realization. Use a balanced frame at each archimedean place,
with a real matrix at real places, and a semistable frame at each finite place. Almost all
finite matrices may be the identity. Indeed after choosing integral lifts on a given input the
nonzero minors are units outside finitely many places. Thus reduction preserves ranks there,
and the subspace bounds follow from those on exact points and lines in
Section~\ref{twostage:sec}. Scale one archimedean matrix by a positive scalar to make
$\prod_v|\det M_v|_v^{d_v}=1$. Use the heights $H,H^*$ of Section~\ref{disc:sec} in these
coordinates.

The pruned law $\omega$ and its marginals $\mu,\kappa$ satisfy
\begin{equation}\label{endgame:bounds}
 \mu(p)\gtrsim_j 1/n,\qquad \kappa(\ell)\gtrsim_j 1/m,
 \qquad \omega(p,\ell)\lesssim_j 1/T^2.
\end{equation}
In particular individual conditional probabilities are $O_j(1/s)$ at a point and $O_j(1/r)$ at
a line. We use \eqref{twostage:small} in the weaker form
\begin{equation}\label{endgame:small}
 \omega(A,B)\le \tfrac1{1000}(\mu(A)+\kappa(B))
 \quad\text{when } \mu(A)+\kappa(B)\le\rho_0
\end{equation}
for a fixed $\rho_0>0$.

\paragraph{3. Define the excess and the cutoff.}
For a point $p$ and a line $\ell$ define
\[
 e_P(p)=\log H(p)-\tfrac13\log n,\qquad
 e_L(\ell)=\log H^*(\ell)-\tfrac13\log m .
\]
Fix $0<a<\min(1/100,\rho_0/10)$ before choosing a sufficiently late
stage. Let $E$ be the largest of the finitely many excesses with
\[
 \mu\{e_P\ge E\}+\kappa\{e_L\ge E\}\ge a .
\]
Then $\mu\{e_P>E\}+\kappa\{e_L>E\}<a$. At least $1-a$ of the incidence
mass has both excesses at most $E$.

\paragraph{4. Prove that the low points generate the field.}
Call a point or line low if its excess is at most $E$. By \eqref{endgame:bounds} the low sets
support $\gtrsim_j T^2$ incidences. The low points thus contain a frame, since the points on
any three lines account for at most $3(n+m)=o(T^2)$ incidences. Normalize this frame over $F$
and let $F_0\subseteq F$ be the field generated by the resulting low points. Every line joining
two of them is also defined over $F_0$. Discarding low lines incident to fewer than two low
points costs at most $m=o(T^2)$ incidences. Hence $F_0=F$ for sufficiently late inputs by
minimality of the degree at this fixed stage. Theorem~\ref{disc:main} now gives
\begin{equation}\label{endgame:disc}
                 \log |\operatorname{disc} F|\lesssim_j 1+\max(E,0).
\end{equation}
Here both low set sizes are comparable to $n,m$ at fixed stage by
Szemerédi--Trotter, so their use in the discriminant estimate
changes the logarithms by $O_j(1)$.

If $E$ is bounded above on a subsequence at fixed stage, the box
construction in Section~\ref{endgame:boxes} applies to the low sets.
Suppose then that $E\to\infty$. Pass to a subsequence and use duality
if necessary so that $\mu\{e_P\ge E\}\ge a/2$. Under duality we
interchange $n,m$ and $r,s$, use $M_v^{-\mathsf T}$ for the new local
point matrices, and keep the resulting real drawing. All estimates on
marginals and conditional directions used below hold on both sides in
the original balanced real drawing.

\subsection{Two sets of lines at each point}

The smaller set of lines will yield a lower bound on congruences of
nearby points. We use a larger set to keep the spread of directions.
This distinction permits us to choose the cutoff mass $a$ before
fixing the accuracy of the angular estimates.

\begin{lemma}\label{endgame:choice}
For a sufficiently late fixed stage and all sufficiently late inputs
on the subsequence $E\to\infty$, there is a set $P$ of $\gtrsim_j n$
points in a fixed bounded affine chart of the distinguished real drawing,
and two sets $L_0(p)\subseteq L(p)$ of incident lines at each $p\in P$,
such that
\begin{align*}
 &E\le e_P(p)\le2E+O_j(1),\\
 &-E\le e_L(\ell)\le E\quad(\ell\in L_0(p)),\\
 &-E\le e_L(\ell)\le C_j E\quad(\ell\in L(p)),\\
 &s\lesssim_j |L_0(p)|\le |L(p)|\lesssim_j s .
\end{align*}
Each line occurs at most $O_j(r)$ times. There are fixed
$\xi,b>0$ such that every arc of Euclidean directions of length
$\pi/2-\xi$ at every $p\in P$ contains at least $bs$ lines of $L(p)$.
The uniform measures on $P$ are diffuse, and the uniform measures
$\nu_p$ on $L(p)$, viewed as directions, satisfy
\[
 \lim_{u\downarrow0}\limsup_{N\to\infty}
       \frac1{|P|}\sum_{p\in P}\sup_{|I|\le u}\nu_p(I)=0 ,
\]
where $N$ indexes the inputs at this fixed stage.
\end{lemma}

\begin{proof}
First handle the lines with $e_L>E$. The set $A$ of points
assigning them conditional probability greater than $1/4$ has mass at
most $4a$ by averaging. Apply \eqref{endgame:small} to $A$ and this
line set to see that $\mu(A)\le a/100$. At every point outside $A$
there are $\gtrsim_j s$ distinct lines with $e_L\le E$. Two of them,
say $\ell,\ell'$, have projective angular separation $O_j(1/s)$ by
packing on the pencil circle. The cross product and product formula
give
\[
 H(p)\le H^*(\ell)H^*(\ell')\sin\angle(\ell,\ell') .
\]
Indeed at each place take the exterior product of the transformed
coefficient columns. Its norm is bounded by the product of their
norms, with the displayed improvement at the distinguished place.
The determinant factors cancel by normalization. Since
$2\log m/3-\log s=\log n/3$, we have $e_P(p)\le2E+O_j(1)$.

Choose $\xi,\lambda$ in Lemma~\ref{real:regular} with loss $a/100$ on each side, taking
$\lambda<1/100$. Fix a sufficiently large stage for those conclusions. All further constants
may depend on this stage.

To remove a much smaller tail of lines, let $A_i,B_i$ be the sets
where the respective excesses exceed $3^i E$, for $i=0,1,\ldots$.
At any point giving at least half its conditional probability to lines
outside $B_i$, the same cross product argument gives excess at most
$2\cdot3^i E+O_j(1)$. Thus every point in $A_{i+1}$ gives at least
half its conditional probability to $B_i$, and dually for $B_{i+1}$
and $A_i$. Applying \eqref{endgame:small} twice gives
\[
 \mu(A_{i+1})+\kappa(B_{i+1})\le
       \tfrac1{100}\big(\mu(A_i)+\kappa(B_i)\big).
\]
Fix $I$ with $100^{-I}<\lambda/1000$ and put $C_j=3^I$. Then $\kappa(B_I)<a\lambda/1000$.

The lines with $e_L<-E$ have marginal mass $o(1)$.
Indeed, if they span the dual plane, the unrestricted counting
bound of the discriminant estimate gives at most
\[
 O_d\big(m e^{-3E}(1+\log |\operatorname{disc} F|)^{O_d(1)}\big)
   =o(m)
\]
such lines by \eqref{endgame:disc}. Apply Szemerédi--Trotter and
\eqref{endgame:bounds} to obtain the assertion. A pencil accounts
directly for at most $n+m$ incidences. Also, the lines of degree greater
than $C'_j r$ have arbitrarily small marginal mass on taking $C'_j$
large. This follows from the rich-line bound
$O(n^2/(C'_j r)^2+n)$ on their incidences. The dual bound applies to
points of degree greater than $C'_j s$.

Drop the lines of excessive degree and the lines outside
$[-E,C_j E]$ in excess, with total marginal loss below
$a\lambda/100$. Exclude points losing more than $\lambda$ in
conditional probability, points of excessive degree, points in $A$,
and points failing the angular bound. At least $a/3$ in marginal mass
with $e_P\ge E$ remains. The retained incident lines give $L(p)$,
and those among them with $e_L\le E$ give $L_0(p)$. Their cardinality
bounds, including the lower bound in each arc for $L(p)$, follow
from \eqref{endgame:bounds}. Each remaining point has mass $O_j(1/n)$
by its degree bound. Keep a disk of largest mass from the finite cover in
Section~\ref{sec:real-reg} and use its chart. The angular lower bound follows by the choice of
that chart. Part 2 of Lemma~\ref{real:regular} gives the two diffuseness assertions.
\end{proof}

\subsection{How congruences enter the proof}

We seek pairs of nearby real points that agree modulo many prime powers. We express
the total weight of these agreements in terms of heights and archimedean distances.

\paragraph{Reductions and layers.}
For a prime ideal $\pa$ write $q_\pa=\Nm\pa$. For $P=[x]$ rescale $M_\pa x$ locally to be
primitive. Its reduction
modulo $\pa^a$, up to multiplication by units, is denoted by
$[P]_{\pa^a}$. Use the dual matrices for lines. A \emph{layer}
$\pa^a$ with $a\ge1$ has weight $\log q_\pa$. For distinct points put
\[
 \mathfrak g(P,P')=\prod_\pa\pa^{k_\pa},\qquad
 k_\pa=\max\big(\{0\}\cup
        \{a\ge1:[P]_{\pa^a}=[P']_{\pa^a}\}\big).
\]
The product is finite by nonvanishing of a minor and integrality of the
frames with integral inverses almost everywhere.

\paragraph{An exact formula for the ideal.}
Let $p=[x]$ and $q=[y]$ be distinct. Their join $\ell$ has coefficient column
$x\times y$. The exterior-product identity
\[
 (M_v x)\times(M_v y)=(\det M_v)M_v^{-\mathsf T}(x\times y)
\]
follows by pairing both sides with $M_v z$ for arbitrary $z\in F_v^3$ and expanding the
determinant. The same cross product measures the projective distance
\[
 \operatorname{dist}_v(p,q)=
 \frac{\|(M_v x)\times(M_v y)\|_v}{\|M_v x\|_v\,\|M_v y\|_v}.
\]
At a finite place $\pa$ take primitive local lifts. Their three minors are all
divisible by $\pa^a$ exactly when the reductions agree modulo $\pa^a$, as one
sees by making a unit coordinate of the first lift equal to one. Thus the distance
is $|\pi|_\pa^{k_\pa}$ for a uniformizer $\pi$, where $|\pi|_\pa^{d_\pa}=q_\pa^{-1}$.
Multiplying over all places with exponents $d_v$ cancels the determinant factors
by our normalization and gives
\begin{equation}\label{join:identity}
 \Nm\mathfrak g(p,q)=\frac{H(p)H(q)}{H^*(\ell)}
             \prod_{v\mid\infty}\operatorname{dist}_v(p,q)^{d_v}.
\end{equation}

For example, over $\Q$ with all local matrices equal to the identity, choose primitive integer
columns $x,y$ representing $p,q$. Then $\Nm\mathfrak g(p,q)$ is the gcd of the three entries of
$x\times y$. Dividing by this gcd gives a primitive coefficient column of $\ell$. Thus
\eqref{join:identity} just says that the gcd is $\|x\|\|y\|\sin\angle(x,y)/H^*(\ell)$.

\paragraph{What remains to prove.}
When $\ell\in L_0(p)$ and $q$ is another chosen point on $\ell$, the height quotient in
\eqref{join:identity} is at least $re^E$. We seek many pairs with distinguished real distance
$r^{-1}e^{o(E)}$. If they also stay at distance at least $e^{-o(E)}$ at every other archimedean
place and every fixed finite place, almost all the resulting logarithmic norm must come from
growing primes. To achieve this we first rule out simultaneous concentration in two drawings.

\section{When a second realization agrees with the first}
\label{sec:real-label-transfer}

We show that concentration of a second realization on small real disks forces projective
agreement on a set of positive measure. To recover the second line label, we compare
pairs of lines drawn within a disk with pairs drawn independently from the full population.

\subsection{Groups of incidences and the limiting law}

Let $K$ be $\R$, $\C$ or a finite extension of $\Q_p$. Use angular
projective distance at archimedean places and the largest absolute
minor of primitive lifts at finite places. Suppose $r,s\to\infty$,
$n=r^2s$, $m=rs^2$. We have at most $n$ points in a fixed bounded
real affine chart and at most $m$ real lines. Give them labels
$X_p,Y_\ell$ in the point and line planes over $K$ with $X_p\in Y_\ell$
on the prescribed incidences. Suppose we have groups $F_i$ of
incidences satisfying the following bounds, with all constants fixed.
\begin{enumerate}
\item In group $i$ the real points lie within $C/r$ of $z_i$, and
the labels $X_p$ have diameter $o(1)$ uniformly in $i$. Each disk
of radius $1/r$ contains at most $C$ centers, counting multiplicities.
\item There are $\asymp r^2$ groups of sizes $N_i\asymp s^2$.
Each line represented occurs $\asymp r$ times in total and at most
$C$ times in each group.
\item For every fixed $u>0$ and all sufficiently late inputs, each
arc of length $u$ on the real direction circle contains at most
$CuN_i$ directions in group $i$, counting multiplicities.
\end{enumerate}
Write $C$ also for a common upper bound for the chart radius and all implied constants in these
three hypotheses. Sample uniformly among all occurrences in all groups. Let $\omega$
be a weak limit of the joint law of the real point and line $P,L$
and their second labels $X,Y$. The label spaces are standard Borel spaces,
so regular conditional distributions exist \cite[Theorems~6.3 and~6.4]{Kallenberg}.

\begin{lemma}\label{transfer:main}
Suppose under $\omega$ the conditional laws of $X$ given $(L,Y)$
and of $Y$ given $(P,X)$ are atomless almost surely. Then $K$ is
archimedean and, using $\R\subseteq K$, some projectivity $M$ over
$K$ satisfies
\[
 \Pr_\omega\{X=MP,\quad Y=M^{-\mathsf T}L\}>0 .
\]
Lines here are represented by their coefficient columns.
\end{lemma}

\paragraph{Verifying the direction and degree bounds.}
In the application the groups are disjoint sets of incidences
of total size at least $c_0 r^2s^2$ for fixed $c_0>0$, with the upper bounds in the first two
conditions. Every disk of radius $1/r$ contains $O(s)$ points. We explain how to obtain the
remaining bounds on a positive fraction of the incidences.
At a cost of at most $O(cr)$ incidences per line we can ensure that
at each surviving incidence $(p,\ell)$ every interval of length $h$
on $\ell$ containing $p$ and lying in a fixed larger chart contains
at least $crh$ original incidences of $\ell$. Indeed the bad intervals admit
a subcover of the bad points with overlap at most two. Sum their lengths
and choose $c>0$ sufficiently small.

For a fixed small arc length $u$, all surviving lines in the arc at
a given group have segments of length $1/(ru)$ through their incidences
in a common rectangle of dimensions $O(1/r)$ by $O(1/(ru))$.
The rectangle has $O(s/u)$ points by the disk bound, and each segment
has $\gtrsim_c 1/u$ points. The rich-line estimate gives
$O(us^2+s)=O(us^2)$ lines for late inputs. This suffices by bounded
multiplicity once we iteratively delete groups of size below $c's^2$
and lines of degree below $c'r$. Those deletions cost at most
$O(c'r^2s^2)$, so small $c'$ gives the required lower bounds as well.

\subsection{Recovering the two labels}

To prove Lemma~\ref{transfer:main}, choose a representative point label
$X_i$ in each group and write $\nu_i$ for the law of $B=(L,Y)$ of a
uniform occurrence in that group. Sample $i$ with probability
$N_i/\sum_jN_j$. Pass to a weak limit of
$(z_i,X_i,\nu_i)$, denoted by $Z=(P,X,\nu)$. This is possible by
compactness, including weak compactness of probabilities on the product
of the two line planes. Given $Z$, sample $B,B'$ independently with law
$\nu$. The resulting law of $(P,X,B)$ is $\omega$ by the diameter
bounds. In particular, almost surely $\nu$ is supported on pairs of
lines through $P$ and $X$, respectively. Put
\[
 \rho=\E\nu,\qquad D=\E(\nu\otimes\nu),\qquad
 \sigma=\text{the real line marginal of }\rho.
\]
Thus $D$ is the law of $(B,B')$. It is the weak limit of the finite
laws obtained by sampling twice independently in the chosen group,
since $\nu\mapsto\nu\otimes\nu$ is weakly continuous.

Almost surely given $Z$ the direction of $L$ has density at most $C$
on the direction circle. This follows from the arc bounds, passing
to the limit on a countable basis of open arcs. The point $P$ also
has bounded density, since a disk of fixed radius $t$ contains
$O((1+rt)^2)$ centers of masses $O(r^{-2})$. Thus the joint law of $P$ and the direction of $L$ has bounded
density relative to area times angle. In particular
$\sigma$ has bounded density relative to projective area. Indeed for
fixed direction, the normal offset of a line through $P$ is a linear
projection of $P$ in a bounded chart.

\paragraph{The crossing estimate.}
Let $\theta$ be the acute or right angle between $L,L'$, allowing
zero. A pair at positive angle can occur together in at most
$O(1/\theta)$ groups. The centers lie in the intersection of two strips
of width $O(1/r)$, covered by $O(1/\theta)$ disks of radius $1/r$.
Each group contributes at most $O(1/(r^2s^4))=O(1/m^2)$ probability
to that pair by the multiplicity bounds. Each represented line has
marginal probability $\gtrsim_C 1/m$. Consequently multiplying the law
of pairs from one group by $\theta$ gives a measure bounded by a
constant times the independent product of the full marginals.
This passes to the weak limit by continuous tests, since the real
lines meet a fixed bounded chart. Now $\theta>0$ almost surely
under $D$ by conditional independence and the direction density.
Both lines pass through $P$, so $d(L,L')\lesssim_C\theta$. Hence
\begin{equation}\label{transfer:cross}
 dD(B,B')\lesssim_C \frac{d\rho(B)\,d\rho(B')}{d(L,L')}.
\end{equation}

\paragraph{Finding a line map.}
Partition the target line plane into sets $y$ of diameter at most
$\delta$, each ball of radius $A\delta$ meeting $O_A(1)$ parts.
Use a separated net and nearest centers in the archimedean case
and disjoint balls in the ultrametric case. Write
\[
 a_y(Z)=\nu\{Y\in y\},\qquad \mu_y=\E a_y,\qquad
 g_y(l)=\Pr_\omega(Y\in y\mid L=l).
\]
Omit parts of mass zero. For a fixed separation $b>0$ chosen below, we claim that for all sufficiently fine
partitions
\begin{equation}\label{transfer:lower}
                     \sum_y\frac{\E a_y^2}{\sqrt{\mu_y}}\gtrsim_{C,b} 1 .
\end{equation}

To see this, sample a part with probabilities $\mu_y$, then two
independent records $Z,Z'$ conditional on $Y\in y$. For some fixed
$b>0$ the resulting probability of $d(X,X')>b$ is at least $1/2$.
Indeed the law of these two points converges as $\delta\downarrow0$
to two independent draws conditional on a common $Y$, which are
distinct almost surely by atomlessness. For continuous functions
of the two points separately this follows by approximating their
conditional means given $Y$ in marginal $L^2$ by continuous functions,
whose oscillations on each part tend uniformly to zero. Finite sums
of product tests approximate every continuous test on pairs.

For fixed separated records only $O_b(1)$ parts can have
$a_y(Z)a_y(Z')>0$. Two lines in the part through $X$ and $X'$
must be within $O_b(\delta)$ of their join, by solving with a
minor bounded below in terms of $b$. Taking expectation now over
\emph{independent unconditioned} records, H\"older's inequality gives
\[
 \tfrac12\le
 \E\sum_y \mathbf1_{d(X,X')>b}\frac{a_y(Z)a_y(Z')}{\mu_y}
 \lesssim_b
 \left(\sum_y\frac{(\E a_y^{3/2})^2}{\mu_y^{3/2}}\right)^{2/3}
 \le \left(\sum_y\frac{\E a_y^2}{\sqrt{\mu_y}}\right)^{2/3}.
\]
Here the first bound uses the number of admissible parts and the
last uses Cauchy--Schwarz. This proves \eqref{transfer:lower}.

On the other hand \eqref{transfer:cross} implies for every $R>1$
\[
 \E a_y^2\lesssim_C
 \iint\frac{g_y(l)g_y(l')}{d(l,l')}\,d\sigma(l)d\sigma(l')
 \lesssim_C R\sqrt{\mu_y}\int g_y^2\,d\sigma
               +\frac{\mu_y^{3/2}}{R}.
\]
Indeed within distance $R\sqrt{\mu_y}$ use $2uv\le u^2+v^2$ and
$\int_{d(l,l')\le t}d(l,l')^{-1}\,d\sigma(l')\lesssim_C t$ by bounded
density in dimension two. Outside use $\int g_y\,d\sigma=\mu_y$.
Divide by $\sqrt{\mu_y}$ and sum. By \eqref{transfer:lower}, fixing
$R$ sufficiently large gives $\int\sum_y g_y^2\,d\sigma\gtrsim_{C,b}1$.
As the mesh tends to zero this integral tends by dominated convergence
to the probability that two independent copies of $Y$ given $L$ agree.

Consequently $Y=G(L)$ on a set of positive probability for some
measurable $G$. Indeed generate the second copy by a measurable
function of $L$ and an independent uniform variable on $[0,1]$,
using conditional quantiles after a Borel embedding of the target
in $[0,1]$ \cite[Lemma~3.22]{Kallenberg}. Fix one value of the uniform variable by averaging.

\paragraph{Finding a point map.}
Restrict to $Y=G(L)$ and normalize. Given $(P,X)$, the direction of
$L$ still has an absolutely continuous law and $Y$ is still atomless,
since restriction preserves conditional absolute continuity.
Draw $(P,X)$ and then two lines independently given $(P,X)$.
Their images under $G$ are distinct almost surely and intersect in $X$.
The law of $(P,X)$ and the two directions is absolutely continuous with
respect to the restricted $(P,X)$ marginal times two copies of angular
measure. Thus by Fubini one can fix two directions for which this
recovery holds on a set of positive marginal mass. The real lines are then determined by $P$.
Taking $F(P)$ to be the
intersection of their images where defined gives $X=F(P)$ on this set.

\subsection{From measurable maps to a projectivity}

Restrict again to the positive part where both maps agree with the
labels and normalize. We show that on a further positive part these
maps come from one projectivity. The real incidence law is absolutely
continuous in point and direction, hence also in line and arclength
along it by a smooth change of variables. Moreover $F(P)$ given $L$
and $G(L)$ given $P$ are atomless by the original hypotheses and
the two restrictions.

\paragraph{Three pencils.}
Sample a line $H$ from its marginal, then a point $U$ conditional
on $H$, a line $l$ conditional on $U$, and a point $P$ conditional
on $l$, using the restricted law and making each draw independent of
the earlier history given its immediate predecessor. Almost surely
$G(H)\ne G(l)$ and $F(U)\ne F(P)$. Thus $F(P)\notin G(H)$, and
also $P\notin H$ almost surely. Given almost every $H,U$, the final
point has an absolutely continuous distribution by polar coordinates
about $U$.

For a typical fixed $H$ let $S_U$ be the set of points $P$ off $H$
where the restricted point density is positive, $F(P)\notin G(H)$
and the join $UP$ satisfies $F(U),F(P)\in G(UP)$.
Use Borel versions throughout. The preceding sampling shows that
$S_U$ has positive projective area for almost every $U$ given $H$,
since the last point has the restricted point marginal.
For three independent draws $U_i$ given $H$, the expected area of
$\bigcap_i S_{U_i}$ is the integral of the cube of the membership
probability, hence positive. Fix a triple giving positive area and
with the $U_i$ distinct and the $F(U_i)$ distinct.

By separate projective changes take $H,G(H)$ to infinity and the
three points on each to the vertical, horizontal and $x+y=0$
directions in order. On the intersection, now a set of positive
area all of whose positive-area subsets have positive point mass,
the three image lines through $F(x,y)$ give
\begin{equation}\label{transfer:cauchy}
         F(x,y)=(f(x),g(y)),\qquad f(x)+g(y)=h(x+y)
\end{equation}
for measurable $K$-valued functions. These are the intercepts under
$G$ of the lines indexed by $x,y,x+y$ in the three pencils.

\paragraph{The scalar equation.}
By the Lebesgue density theorem, a translation and a common rescaling
of the source coordinates, we may assume this set fills all but
$10^{-6}$ of the unit square centered at zero. For $|t|<1/10$ take
$x,y$ independently uniform on $I=[-1/4,1/4]$. Comparing
\eqref{transfer:cauchy} at $(x+t,y)$ and $(x,y+t)$ gives
\[
 f(x+t)-f(x)=g(y+t)-g(y)
\]
with probability at least $1-8\cdot10^{-6}$. Independence implies
that some $z(t)\in K$ is taken by each difference with probability
above $.999$. Indeed the agreement probability is bounded by the
largest atom of the first difference, and agreement on this atom
gives the second bound.

If $|t|,|t'|,|t+t'|<1/20$, take $x$ in $[-1/8,1/8]$.
The three differences of $f$ at $x$ with shifts $t,t+t'$ and
at $x+t$ with shift $t'$ attain their specified values simultaneously
for some $x$ by the union bound. Thus $z(t+t')=z(t)+z(t')$.
Translation is continuous in measure on bounded intervals for
measurable $f$, by uniform continuity on compact sets of arbitrarily
large relative measure given by Lusin's theorem. Hence $z(t)\to0$
as $t\to0$. The formula $A(x)=N z(x/N)$ for sufficiently large
integers $N$ extends $z$ locally to a continuous additive map on
$\R$, independent of $N$ by comparison with common multiples.

For two independent uniform $x,x'$ on $J=[-1/50,1/50]$, the residuals
$f(x)-A(x)$ and $f(x')-A(x')$ agree with probability above $.97$.
Indeed integrate the failure bound $.001|I|$ at shift $t=x'-x$
over $|t|\le |J|$ and divide by $|J|^2$. The same holds for $g$.
Thus both residuals are constant on respective subsets of $J$ of
relative length at least $.97$. Their product has area above $10^{-6}$,
so \eqref{transfer:cauchy} holds on a positive-area part of this
product. There $F$ is a constant vector plus $(A(x),A(y))$.

This part has positive probability under the point law and the target point law
is atomless, so $A$ is nonzero. This excludes the nonarchimedean
case by connectedness. In the archimedean case continuity and rational
linearity give $A(t)=ct$ for some $0\ne c\in K$. Undoing the changes
of coordinates gives $F(P)=MP$ on a set of positive point mass.
Restrict the incidence law to that set. Almost every remaining line
contains two distinct agreeing points with the required target
incidences, since its conditional point law is absolutely continuous
in arclength. Their images determine its target line, proving
Lemma~\ref{transfer:main}.

\section{Finding short pairs with many congruences}\label{sec:join}

Fix a sufficiently late stage of Section~\ref{endgame:heights} and suppose $E\to\infty$.
Use $P$ and $L_0(p)\subseteq L(p)$ from Lemma~\ref{endgame:choice}. All limits are
within this stage unless stated otherwise. The conclusions of Theorem~\ref{twostage:main}
apply on both sides, even if we exchanged points and lines.

\paragraph{A joint law at another place.}
For each input choose another archimedean place or a place above a fixed prime $p'$.
On a subsequence the completions are all isomorphic. Indeed $\Q_{p'}$ has
only finitely many extensions of bounded degree up to isomorphism
\cite[Proposition~7.64 and Remark~7.65]{Milne}.

Take any subset of $P$ with $O(s)$ points per disk of radius $1/r$. By
Theorem~\ref{heat:main} we can retain an arbitrarily large fixed fraction of $P$. Partition the chart into
half-open squares of side $B/r$, with $B\ge1$ fixed. We claim that on no subsequence can
$\gtrsim_{j,B}r^2$ squares each contain $\gtrsim_{j,B}s$ retained points whose labels at
the second place have diameter $o(1)$ uniformly in the squares.

Otherwise take the incidences of the indicated points with their lines in $L(p)$,
grouped by square. There are $\gtrsim_{j,B} T^2$ incidences. To apply
Lemma~\ref{transfer:main}, first bound the multiplicity of a line in each group.
In a square with $k=O_B(s)$ points, lines containing at least $M$ of them cost
$O(k^2/M^2+k)$ incidences. Sum over squares and take $M$ large. The interval test and
degree deletions in Section~\ref{sec:real-label-transfer} give the other group and degree bounds.

\paragraph{Conditional atomlessness.}
Take a weak limit $\Omega$ of uniform incidences in the selected groups, recording both labels
at each end. Also take weak limits $\mu_*,\kappa_*$ of the two full marginals on the same pairs
of labels. For all Borel sets of point records $A$ and line records $D$ we have
\[
 \Omega(A,D)\lesssim_{j,B}(\mu_*(A)\kappa_*(D))^{2/3}.
\]
Indeed at finite input size this holds with an additional $O_{j,B}(1/r+1/s)$ by
Szemerédi--Trotter and the marginal floors. Pass first to continuity sets and then approximate
for all the marginals. By Theorem~\ref{twostage:main}, the second line label under $\kappa_*$
is atomless. Partition its values into sets $D_i$ of mass at most $b$. Predicting the part of
this label from the point record gives disjoint sets $A_i$, so the probability of success is at
most
\[
       \sum_i\Omega(A_i,D_i)
       \lesssim_{j,B}\Big(\sum_i\mu_*(A_i)\Big)^{2/3}
                      \Big(\sum_i\kappa_*(D_i)^2\Big)^{1/3}
       \le b^{1/3}.
\]
Choose the most probable part conditionally and let $b\downarrow0$. This excludes any
conditional atom. Interchanging the roles gives the other hypothesis of
Lemma~\ref{transfer:main}.

\paragraph{Exact agreement and minimal degree.}
Lemma~\ref{transfer:main} excludes the finite place. At an archimedean place it gives a fixed
projectivity $M$ over $\C$ and a positive limiting mass of simultaneous agreement after that
projectivity. We detail why limiting agreement is impossible for a different embedding. There
are radii $\xi_N\to0$ and $\gtrsim_{j,B} T^2$ selected incidences with both projective
distances to agreement at most $\xi_N$, by weak convergence on fixed open neighborhoods and a
diagonal choice. On these incidences start the weight construction of Section~\ref{sec:weights}
again, now with a separate stage parameter. Use the real drawing in the bounded chart of
Lemma~\ref{endgame:choice} as reference and apply $M^{-1}$ to the second drawing with the dual
action on lines. At every fixed new stage balancing the reference points can be accomplished by
matrices of bounded condition number as $N\to\infty$, with the bound allowed to depend on that
new stage. Indeed a strip of any fixed small radius $t$ contains $O(nt)$ of the reference
points under consideration, hence has new marginal mass $O_{\rm stage}(t)$ by the degree and
incidence bounds. Hence any limiting point law gives every projective line mass zero. If the
condition numbers were unbounded, scale the matrices to operator norm one and take a singular
limit $A$. Since $\ker A$ has zero limiting mass, the balanced limit would be supported on the
proper subspace $\operatorname{im}A$, contradicting balance.

Apply the same balancing transformations to the comparison drawing. The distances tend to zero
at each fixed new stage. By the fixed-stage consequence of Theorem~\ref{rig:main} explained in
Section~\ref{sec:degree}, the two drawings agree exactly on subsets carrying a fixed positive
fraction of $T^2$ incidences for a fixed sufficiently large new stage.

Normalize a frame within the exact agreement subsets just obtained. Such a frame exists since a
line of points supports at most $n+m=o(T^2)$ incidences. The selected labels are projectively
equivalent under the two embeddings, as the balancing matrices and the comparison matrix can be
undone. Uniqueness of a projectivity on a frame now shows that all normalized ratios there
agree under the two embeddings. They therefore belong to a proper subfield of the real field of
definition, since the embeddings differ. This contradicts minimality, proving the exclusion.

\paragraph{Short pairs in the distinguished real drawing.}
Apply Theorem~\ref{heat:main} to retain a fixed large proportion of $P$, with every real disk
of radius $1/r$ containing at most $C s$ retained points. Use $L_0(p)$ to choose the incidences
for the short pairs. There are $\gtrsim_j T^2$ incidences. First remove, within each fine
square of side $1/r$, the incidences of lines having more than $M$ hits there. As above we can
take $M$ fixed so the lost fraction is small. Inside a square of side $B/r$, any line then has
at most $C_1 B$ remaining incidences, using the $O(B)$ fine squares it meets, for every integer
$B\ge1$. Choose the two grids aligned.

Fix a large integer $B$, and now also remove contacts of lines with $B/r$ squares that have
fewer than $c_1B$ remaining incidences. A line meets at most $O(1+r/B)$ such squares in the
chart, so this costs at most $O(c_1 T^2)$, small on choosing $c_1$ once and for all. Join each
surviving point on each such line to every other surviving point on the same line in the same
square, in both orders. There are $\gtrsim_j B n s$ directed edges in all, with at most $O(Bs)$
per source, at most $O(s)$ directions per source and at most $O(B)$ targets per direction. All
constants here can be fixed before $B$.

For any fixed $\delta>0$ the number of ordered pairs at distance below $e^{-\delta E}/r$ in all
squares is $o_B(ns)$. Indeed, except at $o(n)$ sources, the number per source is below $\eta s$
for each fixed $\eta>0$ by the second assertion of Theorem~\ref{heat:main}. The other sources
have $O(s)$ such neighbors by the cap estimate. At any other archimedean place, pairs at
distance tending uniformly to zero are also $o_B(ns)$ by the preceding exclusion. Otherwise,
since each square has $O_B(s)$ points, $\gtrsim_{j,B} r^2$ squares would each have $\gtrsim_B
s^2$ such pairs. In each one select the neighbors of a point contributing $\gtrsim_B s$ of
them. These neighbors have diameter tending to zero as required in the exclusion. The same
argument works at any fixed residue characteristic, on any sequence of places over it.

\paragraph{Only large primes remain.}
For each of our edges, Lemma~\ref{endgame:choice} and $n^{2/3}/m^{1/3}=r$ give
\[
       r e^E\le H(p)H(q)/H^*(\ell)\le r e^{5E+O_j(1)} .
\]

Fix an integer $h\ge2$. Drop edges with distinguished real distance below $e^{-E/h}/r$, with
any other archimedean distance below $e^{-E/h}$, or with distance below $e^{-E/h^2}$ anywhere
over a rational prime at most $h$. The preceding estimates show this costs $o_B(ns)$ edges for
fixed $h$. We may therefore take $h=Q_N\to\infty$ sufficiently slowly with the same negligible
loss. The distinguished real distance is also $O_B(1/r)$ by the squares. Thus the product in
\eqref{join:identity} is $r^{-1}e^{o(E)}$, and the logarithmic contribution to the ideal from
primes up to $Q_N$ is at most $dE/Q_N=o(E)$ since $\sum_{v\mid p'} d_v=d$ for each prime $p'$.

\paragraph{Conclusion of Step 4.}
For each sufficiently large fixed integer $B$ there are still $\gtrsim_j Bns$ directed edges,
with the same bounds per source and direction, and
\begin{equation}\label{join:window}
 \tfrac12 E\le \sum_{\pa\mid p',\,p'>Q_N}
                  \operatorname{ord}_\pa\mathfrak g(p,q)\log q_\pa
 \le \log\Nm\mathfrak g(p,q)\le 6E .
\end{equation}
The constants in the edge counts are independent of $B$.

\proofstep{5}{Counting congruences}
We need a lower bound for point coincidences and an upper bound for line incidences modulo
prime powers. Lemmas~\ref{fcrt:local} and~\ref{fcrt:large} show that many agreements come from
classes containing a fixed fraction of the points of a small square. Lemma~\ref{lem:budget}
bounds the weighted sum of squares of the corresponding line probabilities when the conditions
on a line are nested at each prime. Lemma~\ref{collision:nearby} removes this nesting
assumption after summing over disjoint groups of points.

\section{Congruences and small excess}\label{fcrt:sec}

We will count points with prescribed reductions using the height estimate
of Lemma~\ref{height:count}. The same count will apply to coefficient points of
lines. Use the number field $F$, absolute discriminant $D$, local
matrices, determinant normalization and heights $H,H^*$ of
Section~\ref{disc:sec}. Throughout the next four sections the degree $d$
is bounded and $E\to\infty$. Write $q_\pa=\Nm\pa$ for each prime ideal
$\pa$.

\paragraph{Counting in a class.}
Assume $\log D\le CE$. Suppose the points of height at most $X$ under
consideration all have a specified reduction at each prime power in an
ideal $\qqI$ of norm $Q$. Their number, if they span, is at most
\begin{equation}\label{fcrt:span}
                  e^{o(E)}X^3/Q^2 .
\end{equation}
On any line $\ell$ of height $h_\ell=H^*(\ell)$ the bound is
\begin{equation}\label{fcrt:on-line}
              1+ e^{o(E)}X^2/(Q h_\ell).
\end{equation}
In these estimates $e^{o(E)}$ absorbs fixed powers of $1+\log D$.

Indeed, at $\pa^a\Vert\qqI$ use an integral unimodular change sending the
specified reduction to $[0:0:1]$, then divide the first two coordinates
by $\pi^a$ for a uniformizer $\pi$. The local norm of every matched point
is unchanged. Restore determinant normalization by scaling one infinite
matrix. This gives height at most $XQ^{-2/3}$ on the matched points and
height at least $h_\ell Q^{-1/3}$ on every line, since the dual change at
the finite places costs at most a factor $Q$. Now apply Lemma~\ref{height:count}.
Its bound on a line needs only two points on that line. In the proof
one can complete their lifts to a basis arbitrarily, since only the
first two widths enter. Likewise, for a single primitive linear
congruence per prime power, divide just one coordinate. The count in
the spanning case is then
\begin{equation}\label{fcrt:linear}
                    e^{o(E)}X^3/Q .
\end{equation}

\subsection{The graph of agreements}

Let $V$ consist of $N\to\infty$ distinct projective points. Use a directed
graph of at least $\delta N^2$ edges between distinct points. Assign to
each edge some layers at which its endpoints agree, of total weight
between $cE$ and $CE$ with $c,\delta>0$. Include every lower power
of each assigned prime power on that edge. At a layer call a class
\emph{popular} if it contains at least $\beta N$ points of $V$. Write
$W(P,P')$ for the weight of the assigned popular agreements on an edge.
Our goal here and in Section~\ref{fcrt:large-sec} is to find constants $\beta,\delta_1>0$ such that
\begin{equation}\label{fcrt:popular}
                \sum_{(P,P')\ {\rm edge}} W(P,P')\ge\delta_1 N^2 E .
\end{equation}
Constants may depend on the fixed parameters of each statement.

We record a sampling observation for both proofs. If
\eqref{fcrt:popular} fails for every fixed $\beta$, pass to a subsequence
with $\beta\to0$ and left side $o(N^2E)$, by monotonicity. Sample a fixed
number of independent uniform points of $V$. On every directed edge
among the sampled positions omit the popular agreements and those at
which a third sampled position agrees. With probability $1-o(1)$ all
such edges retain weight at least $cE/2$. Indeed the expected popular
loss on any ordered pair of positions, counted as zero off the graph,
is $o(E)$. Conditional on the endpoints of an edge each other position
costs at most $\beta CE$ in expectation among the remaining layers.
Apply Markov's inequality. In particular, among edges directed from
one set of positions to a disjoint set, those retained at each layer
form a matching.

\begin{lemma}[Small excess]\label{fcrt:local}
Suppose $E=o(\log N)$, $\log D\le CE$ and
$H(P)\le X=N^{1/3}e^{CE}$ for $P\in V$. If at most $o(N^2)$ edges have joins through any given
point, uniformly in the point, then
\eqref{fcrt:popular} holds.
\end{lemma}

\begin{proof}
We will impose agreements with several independent points on a single
target. First choose a point $o$ through which all lines of height less
than one pass. Such a point exists since the product of the heights of
three independent lines is at least one by the determinant inequality.
If there are fewer than two such lines make any admissible choice over
$F$. Delete edges whose joins pass through $o$.

Here is a useful count for this choice of $o$. For a fixed $P\in V$ and any ideal $\qqI$ with $Q=\Nm\qqI\le X$,
\begin{equation}\label{collision:tail}
 \#\{P'\in V\setminus\{P\}:\qqI\mid\mathfrak g(P,P'),\ o\notin PP'\}\le e^{o(E)} X^3/Q^2 .
\end{equation}
Indeed the full set of matches includes $P$. If it spans use
\eqref{fcrt:span}. If it is collinear and contributes a second point,
its line has height at least one and \eqref{fcrt:on-line} suffices.

\paragraph{Sampling a target and its neighbors.}
Suppose \eqref{fcrt:popular} fails. Sample $t$ points
$P_1,\ldots,P_t$ and a target $P'$ independently and uniformly from $V$,
with $t$ fixed. By Jensen's inequality on the indegree of $P'$,
all $t$ pairs are surviving edges with probability at least
$(\delta/2)^t$. Apply the sampling observation. For each $i$ take the
product $\qqI_i$ of the highest powers of the primes retained on
$(P_i,P')$. These ideals are pairwise coprime, since at a shared prime
the smaller retained power would have had a third match. Thus with
probability bounded below the target satisfies the simultaneous
agreements with
\[
 e^{cE/2}\le Q_i=\Nm\qqI_i\le e^{CE},\qquad
 \qqI=\prod_i\qqI_i,\qquad Q=\Nm\qqI=\prod_i Q_i .
\]

Fix the $P_i$ and count all possible targets. For each array of ideals
the matches have a specified reduction at each prime power of $\qqI$.
If they span, or lie on a line of height at least $Q/X$, there are
at most $e^{o(E)}X^3/Q^2$ choices by
\eqref{fcrt:span}--\eqref{fcrt:on-line}, since $Q\le e^{tCE}=o(X)$.
This also covers singleton sets. The count of ideals of norm at most
$Y$ is $O_d(Y(1+\log Y)^{d-1})$ as in Lemma~\ref{scalar}. Hence summing
$Q_i^{-2}$ in dyadic intervals gives a total over these arrays of at most
\[
                X^3\exp(-tcE/2+o(E)).
\]

\paragraph{Counting the remaining collinear matches.}
It remains to count matches on lines $\ell$ of height $h_\ell<Q/X$.
All these lines pass through $o$. For a contributing line, each $P_i$
lies outside it by our edge deletion. The layers at which $P_i$ reduces
onto $\ell$ are the powers dividing an integral ideal of norm at most
$H(P_i)h_\ell\le e^{tCE}$. Indeed take the valuation of the pairing
of locally primitive lifts at each finite place, and apply the product
formula to the nonzero pairing of global lifts. Thus $\qqI_i$ has
only $e^{o(E)}$ choices for fixed $\ell$. Here an ideal of norm
$e^{O_t(E)}$ has $e^{o(E)}$ divisors uniformly in bounded degree.
The primes of bounded norm give a polynomial in $E$, and on the others
use $a+1\le2^a$ for each exponent $a$ and let the norm cutoff grow.

For clarity we sum the cost of all these lines. Each contains a target
other than $o$, so the pairing and the exterior product give
\[
                 1/X\le h_\ell\le XH(o).
\]
By the dual line bound of Lemma~\ref{height:count}, at most
$1+e^{o(E)}Y^2/H(o)$ lines through $o$ have height at most $Y$.
Summing on dyadic intervals from $1/X$ to $XH(o)$ gives
\[
  \sum_\ell h_\ell^{-1}\le e^{o(E)}X ,
\]
since the two geometric sums are bounded by constant multiples of
$X$ and $XH(o)/H(o)$ respectively. For each contributing array the
bound \eqref{fcrt:on-line} is at most $e^{o(E)}X^2/(Qh_\ell)$ since
$h_\ell<Q/X$ and $Q=o(X)$. Thus this last count is also at most
$X^3\exp(-tcE/2+o(E))$. For $tc/2>3C$ the two counts together are
$o(N)$, contradicting the positive probability above.
\end{proof}

\section{The determinant argument for larger excess}\label{fcrt:large-sec}

In this regime $H(P)\le e^{C_0E}$, so we can use a determinant to
count the simultaneous agreements of a fixed number of sampled points.
As in Heath-Brown's $p$-adic determinant method \cite{HB} and its global version
due to Salberger \cite{Sal}, we compare divisibility at finite places with the size
of the determinant at infinity. Here different prime powers may pair different columns.
We will use the same determinant for line congruences in the next section.

\paragraph{The determinant.}
For an integer $k\ge1$ let $M=\binom{k+2}{2}$. Write $v_k(x)$ for the
coefficient column of $(x_1X+x_2Y+x_3Z)^k$ in the monomial basis.
We also allow columns formed from products of $k$ possibly different
linear forms. If all the factors come from points of height at most
$X_0$ and $M$ such columns are independent, then
\begin{equation}\label{fcrt:det}
            \sum_\pa b_\pa\log q_\pa\le kM\log X_0+O_{d,k}(1),
\end{equation}
where $b_\pa$ is the valuation of their determinant after applying
$M_\pa$ to each factor and making it locally primitive. Indeed the
induced action of a matrix $A$ has determinant $(\det A)^{kM/3}$ by
triangularization. These factors cancel in the product formula by the
determinant normalization. The remaining factors from normalizing the
lifts at every place give the reciprocal product of all their heights.
At infinity the determinant on normalized lifts is bounded in terms of
$k$. This proves \eqref{fcrt:det}.

For columns $v_k(x_i)$, each layer contributes to $b_\pa$ at least the
size of any matching of pairs agreeing there, with the contributions
summed over all layers at $\pa$. Indeed for each column take the largest
exponent of agreement with an earlier one, or zero. In reverse order
subtract an appropriate unit multiple of the corresponding earlier
column wherever the exponent is positive. The resulting divisibilities
sum, layer by layer, to the number of columns minus the number of
distinct classes.

There is also a useful bound for a proper subspace $S$ spanned by some
of the columns $v_k(x)$ from $V$. Suppose $V$ spans the projective
plane. Fix $P'=[x']\in V$ with $v_k(x')\notin S$. The total weight of
layers where $P'$ agrees with \emph{any} point of $V$ whose column
belongs to $S$ is at most the right side of \eqref{fcrt:det}. To see
this, take a basis of $S$ from those columns and adjoin $v_k(x')$.
Complete the basis using products of forms from three independent
points of $V$. At each prime one can subtract from the column of $P'$
a unit multiple of the locally normalized power column giving the
deepest agreement. That column belongs to the transformed span of $S$,
so the determinant is unchanged. The new column is divisible by the
corresponding power and all others are integral, proving the bound.

\begin{lemma}[Larger excess]\label{fcrt:large}
For the graph of Section~\ref{fcrt:sec}, assume $H(P)\le e^{C_0E}$.
There is a degree $k$ depending only on $c,C_0$ with the following
property. Write $b$ for the mean outdegree. Suppose for every source
and every nonzero homogeneous polynomial of degree $k$, at most $b/4$
targets of that source lie in the zero set of the polynomial.
Then \eqref{fcrt:popular} holds.
\end{lemma}

\begin{proof}
Choose $k$ with $M=2t$ even and $t^2 c/2> kM C_0$, possible since
$M$ grows quadratically and is even for $k\equiv2\pmod4$.
The hypothesis implies that $V$ spans. Suppose
\eqref{fcrt:popular} fails and take the subsequence and thresholds
$\beta\to0$ from the sampling observation.

\paragraph{Remove concentrations on curves.}
Fix $\rho>0$ to be chosen shortly. While a proper subspace contains
the power columns of at least $\rho N$ remaining points, remove all
such points as one part, replacing the subspace by the span of those
columns. There are at most $1/\rho$ parts. Internal edges in these
parts use at most a quarter of all edges, since a nonzero linear
equation on the columns gives a nonzero homogeneous polynomial of
degree $k$ in characteristic zero.

For each removed part and any point outside its span, at each
nonpopular agreement there are at most $\beta N$ possible partners
in that part. The preceding subspace bound therefore gives total
nonpopular weight at most
\[
          2\rho^{-1}\beta N^2(kM C_0 E+O_{d,k}(1))=o(N^2E)
\]
on edges joining a part to later points in either order. Since the
popular weight is also $o(N^2E)$ and each edge has weight at least
$cE$, these edges number $o(N^2)$. At least $\delta N^2/2$ edges
remain within the final remainder.

\paragraph{Apply the determinant to a complete bipartite graph.}
Sample $2t$ independent uniform points of $V$ in two ordered lists of
length $t$. With probability at least $\gamma=(\delta/2)^{t^2}$ all
$t^2$ directed pairs from the first list to the second are edges in
the remainder. Indeed apply Jensen's inequality first to the fraction
of common targets of the first list, then to the indegree fractions
in this subgraph. The probability that all sampled points lie in the
remainder and their columns are dependent is at most $2t\rho$, by
exposing them up to the first dependence. Choose $2t\rho<\gamma/2$.
The sampling observation now gives an independent set of columns with
at least $cE/2$ retained on each of the $t^2$ edges. They form a
matching at each layer, so
\[
       t^2 c E/2\le\sum_\pa b_\pa\log q_\pa
                   \le kM C_0 E+O_{d,k}(1),
\]
a contradiction.
\end{proof}

\section{Congruences among lines crossing a small disk}\label{sec:budget}

Assume $r,s\to\infty$, $m=rs^2$, $\log D\le CE$ and either
$E=o(\log s)$ or $\log s\le C_*E$ on a fixed subsequence.
For a group $U$ of $\asymp s$ points in an angular disk of radius
$B/r$ at the distinguished real place, prescribe between $cs$ and
$C_0s$ lines at each point, incident to it and of height
$H^*\le m^{1/3}e^{C_0E}$. Let $\nu_U$ be the law obtained by sampling
a uniform point of $U$, then a uniform prescribed line at that point.

\paragraph{Conditions and assignments.}
A condition $J=(\pa,a,z)$ specifies a layer with $a\log q_\pa\le C_0 E$
and a primitive projective point $z$ modulo $\pa^a$. A line meets $J$
when its reduction annihilates $z$. Write $w_J=\log q_\pa$. From any
finite collection of conditions, assign to each line some of those
it meets. Assume that at each prime the assignments to one line form
a chain, meaning that each earlier point is the reduction of each
later one. One may include all missing prefixes. Let $b_J$ be the
$\nu_U$-probability of an assignment to $J$.

\begin{lemma}\label{lem:budget}
For every fixed $\beta>0$ and all sufficiently late inputs,
\[
                     \sum_{J:b_J\ge\beta} w_J b_J^2\lesssim_{d,C,C_0,C_*} E .
\]
The constant depends only on the field degree bound, the height
bounds and $C_*$ where applicable. In particular it is independent
of $\beta$, $B$ and the constants in $|U|\asymp s$.
\end{lemma}

\begin{proof}
We can add the prefixes to all assignments, which only increases the
sum. Keep the conditions with mass at least $\beta$, so the chains
still contain all their prefixes. At any one layer at most $1/\beta$
conditions remain.

Rotate the disk center to $[0:0:1]$ and multiply the last coordinate
of line columns by $r$, scaling all three by $r^{-1/3}$ to preserve
the absolute determinant. The last coordinate before this change is
$O_B(1/r)$ for a unit normal. Thus in the new frames the lines have
height at most
\[
                  X=s^{2/3}e^{(C_0+1)E}
\]
eventually. We will also use two facts about $\nu_U$. A nonzero
homogeneous polynomial of fixed degree $k$ in line coordinates
vanishes on a set of mass at most $k/|U|+k/(cs)$, since at most $k$
pencils are components and every other pencil contains at most $k$
zeros. Any $o(s^2)$ lines have mass $o(1)$ by Szemerédi--Trotter
on $U$.

\paragraph{Small excess.}
Suppose $E=o(\log s)$. For any selected primes let $h_\pa$ be the
largest retained exponent there. Assume first
$\sum_\pa h_\pa\log q_\pa\le KE$ for a fixed $K$. The possible lists
of deepest assignments at these primes number at most
\[
                   \prod_\pa (1+h_\pa/\beta)=e^{o(E)} ,
\]
by the same separation of bounded and large prime norms used for the
divisor count in Section~\ref{fcrt:sec}. Each list of total weight
$L$ including prefixes imposes one primitive linear congruence per
highest power with product of norms $e^L$. If its lines span the dual
plane, \eqref{fcrt:linear} bounds their number by
$s^2\exp(3(C_0+1)E-L+o(E))$. Otherwise their mass is $O(1/s)$ by the
pencil bound. Thus for $K_0=3(C_0+1)+1$, the probability that
$L>K_0E$ is $o(1)$, and $\E L\le (K_0+o(1))E$.

This applies to all primes together. Indeed, if the sum of the maximal
weights exceeded $2K_0 E/\beta$, select primes until first exceeding
this bound, with overshoot at most $C_0 E$. Their expected assigned
weight would exceed $2K_0 E$, since every prefix of a deepest condition
has mass at least $\beta$. This contradicts the preceding estimate
for $K=2K_0/\beta+C_0$. Applied to the full list, the same estimate
bounds $\sum_J w_J b_J$, as required.

\paragraph{Larger excess.}
Suppose $\log s\le C_*E$. Take $M=\binom{k+2}{2}$ independent
samples of law $\nu_U$, for a fixed $k$ large in terms of $\beta$.
Their degree-$k$ columns are independent with probability $1-o(1)$
by the polynomial estimate applied at each step. On independence
\eqref{fcrt:det} gives a total weighted valuation
$\lesssim_{C_0,C_*} kM E$ for late inputs, with constant independent of $k$.

Fix a prime and let $n_J$ count the samples assigned to $J$ there.
List the powers $u_1\le\cdots\le u_M$ of the last variable in the
degree-$k$ monomials, and put $G(n)=\sum_{i=1}^n u_i$. We claim
\begin{equation}\label{eq:treeval}
                 b_\pa\ge \sum_{J\ {\rm at}\ \pa} G(n_J),
\end{equation}
where $b_\pa$ denotes the determinant valuation in \eqref{fcrt:det}.
Indeed, expand by minors on the disjoint groups assigned to conditions
at the first layer, leaving the unassigned columns aside. In each
group an integral unimodular change of variables preserves the ideal
of minors on its columns by Cauchy--Binet in both directions. Make
the condition divisibility of the last coordinate by $\pi$. Divide
this coordinate by $\pi$ on the group. In any minor on its $n$ columns,
factoring from the rows gains valuation at least $G(n)$. Every deeper
condition in that group is again a primitive linear condition with
one less digit, since a lift $(\pi a,\pi b,1)$ becomes $(a,b,1)$.
Expanding each new minor over the disjoint child groups and repeating
proves \eqref{eq:treeval}.

Each exponent occurs at most $k+1$ times, so
$G(n)\ge n^2/(2(k+1))-n/2$. Conditional on independence,
$\E n_J\ge M b_J/2$ for all retained $J$ for late inputs, since
dependence costs $o(M)$ uniformly. Taking $k$ sufficiently large in
terms of $\beta$, Jensen's inequality gives
$\E G(n_J)\gtrsim kM b_J^2$ under the same conditioning.
Multiply \eqref{eq:treeval} by $\log q_\pa$, sum, and compare with
the determinant bound to finish the proof.
\end{proof}

\section{When two lines agree modulo a prime power}\label{sec:global-line-collisions}

Retain the height conventions and parameters above and set $n=r^2s$.
Take $\asymp m$ distinct lines $\mathcal L_0$ of height
$H^*\le m^{1/3}e^{C_0 E}$, each incident to at least $cr$ points of
a common set of size at most $n$. The \emph{allowed layers} satisfy
$q_\pa\ge Q$ and $a\log q_\pa\le C_0E$, where $Q\to\infty$.
Assume that the largest proportion of $\mathcal L_0$ in one reduction
class modulo $\pa$ is $o(1)$ uniformly at these primes. For distinct
lines $l,l'$ let $g(l,l')$ be the product of the highest allowed
powers at which they agree.

\begin{lemma}\label{collision:global}
There is a line $H$ in the real drawing, allowed to vary with the input,
such that
\[
 \sum_{\substack{l,l'\in\mathcal L_0,\ l\ne l'\\ l\cap l'\notin H}}
                  \log\Nm g(l,l')=o(m^2 E).
\]
\end{lemma}

\begin{proof}
Work in the dual plane with $N=|\mathcal L_0|$ and
$X=N^{1/3}e^{CE}$ for a sufficiently large fixed $C$. Any curve of
fixed degree $k$ contains $o(N)$ of these coefficient points uniformly.
Indeed its lines contribute at most $k(n+N)$ incidences since at most
$k$ pencils are components, and each contributes at least $cr$.
In particular only $o(N^2)$ ordered pairs have joins through any fixed
dual point, by partitioning the other points according to the joining
line with that point.

Pass to a subsequence with $\log N=O(E)$ or $E=o(\log N)$. It suffices
to obtain the conclusion after such passages by minimizing the sum
over $H$ on each input. In the first case each weight
$\log\Nm g(l,l')$ is $O(E)$ by completing the two points to an
independent triple and applying \eqref{fcrt:det} with $k=1$.
Take any $H$.

In the second case let $H$ correspond to the dual point $o$ of
\eqref{collision:tail}. For large fixed $K$ the pairs in the sum
of weight exceeding $KE$ contribute $o(N^2E)$. Indeed group the
prime-power factors of $g(l,l')$ into disjoint products of logarithmic
norm between $KE$ and $(2K+C_0)E$ by accumulating factors to reach
$KE$ and adjoining any last remainder to the last product. These
products are distinct and have norm at most $X$ eventually. By
\eqref{collision:tail} the total contribution is at most
\[
   (2K+C_0)E\,N e^{o(E)}X^3
        \sum_{\Nm\qqI\ge e^{KE}}(\Nm\qqI)^{-2}
   \le (2K+C_0)E\,N^2\exp((3C-K)E+o(E)),
\]
as required for $K>3C$.

A failure in either case would now give a positive fraction of ordered
pairs whose allowed agreements have total weight between two fixed
positive multiples of $E$. Take these pairs as edges, assigning exactly
those layers. The curve estimate verifies the hypothesis of
Lemma~\ref{fcrt:large} in the first case and the join estimate that
of Lemma~\ref{fcrt:local} in the second. Either lemma gives a popular
class at an allowed layer, contradicting the uniform hypothesis at
its first power.
\end{proof}

\subsection{Line coincidences in disjoint groups}

Let $P$ consist of at most $n$ points in the real drawing, with at most $C s$ members in each
disk of radius $1/r$. This set may differ from the point set witnessing richness of the lines
of $\mathcal L_0$ in Lemma~\ref{collision:global}.
Let $U$ range over pairwise disjoint sets of these points, each with
$\sigma s\le |U|\le C_2s$ and diameter at most $B/r$ for fixed
$\sigma>0,C_2,B$. At each point $p$ take between $c s$ and $C s$
prescribed incidences with lines of $\mathcal L_0$. Suppose these pencils
are diffuse in real angle in the following sense. For every
$\eta>0$ one can take a fixed $b>0$ so that for sufficiently late
inputs all but at most $\eta n$ points have at most $\eta s$ prescribed
lines in any angular interval of length $b$. Let $\nu_U$ be the
line law from sampling a uniform point of $U$ and then a uniform
prescribed line through it. At each prime let $h_{U,\mathfrak p}$
be the largest allowed exponent at which some line class has
$\nu_U$-mass at least a fixed $\beta>0$, or zero if none does.

\begin{lemma}\label{collision:cells}
Uniformly over the indicated families,
\[
   \sum_U |U|\sum_{\mathfrak p}
           h_{U,\mathfrak p}\log q_{\mathfrak p}=o(nE).
\]
\end{lemma}

\begin{proof}
We first bound the contribution of one group, then sum by counting separated pairs of lines.
For a single group we have
\begin{equation}\label{collision:single}
     \sum_{\mathfrak p}h_{U,\mathfrak p}\log q_{\mathfrak p}
              \lesssim_\beta E
\end{equation}
for every $U$. To see this, at each prime with positive exponent
choose a single heavy class at the largest exponent and a primitive
point annihilated by that line class modulo the indicated power.
Use this point and all its prefixes as conditions, assigning to each
line every condition it meets. This is a single chain per prime and
each condition has mass at least $\beta$. Lemma~\ref{lem:budget}
gives \eqref{collision:single}.

Fix $\eta>0$ small compared with $\beta$ and the degree constants.
By the real angular assumption, except on groups of total population
$O_\beta(\eta n)$, every real angular interval of length $b$ has
$\nu_U$-mass at most $\beta/4$. We use bounded charts for the groups. Rotate each group into a
bounded chart and use affine directions there. A fixed decrease in $b$ absorbs the bounded
distortion of pencil angles.

Also set aside all groups in which a pair of incident lines separated
in angle by at least $b/4$ intersects on $H$. Their intersection is at
distance $O_b(B/r)$ from the group, by elementary geometry. Thus the
points of all such groups lie within $O_b(B/r)$ of $H$, and their
population is $O_{b,B}(rs)=o(n)$ by the cap hypothesis. These two
exceptions cost $O_\beta(\eta nE)+o(nE)$ by \eqref{collision:single}.

In each other group remove the contributions to $\nu_U$ from lines
having more than $M$ incident points in $U$. The loss is at most
\[
   O\left(\frac{|U|^2/M^2+|U|}{|U|s}\right)
\]
by the Szemerédi--Trotter rich-line estimate, hence at most $\beta/8$
for a sufficiently large fixed $M$. Each remaining individual line
has mass at most $M/(c s|U|)\lesssim_{\beta,\sigma,C_2} s^{-2}$.
At each of the layers counted by $h_{U,\mathfrak p}$, use the
corresponding heavy class. It retains at least $7\beta/8$ mass.
The angular bound therefore gives $\gtrsim_{\beta,\sigma,C_2}s^4$
ordered pairs of distinct lines in this class separated by at least
$b/4$. Each pair agrees at the layer and its intersection is off $H$.

For any fixed pair counted in this way the possible groups lie within
$O_b(B/r)$ of its real intersection. The cap hypothesis and disjointness
give at most $O_{b,B,\sigma}(1)$ groups. Thus
\[
  s^4\sum_{U\ {\rm remaining}} \sum_{\mathfrak p}
                 h_{U,\mathfrak p}\log q_{\mathfrak p}
       \lesssim_{b,B,\sigma,\beta,C_2}
         \sum_{\substack{l,l'\in\mathcal L_0,\ l\ne l'\\ l\cap l'\notin H}}
                         \log\Nm g(l,l')
       =o(m^2 E).
\]
Multiply by $O(s)/s^4$ and use $m^2/s^3=n$. Finally let $\eta$
decrease to zero. This proves Lemma~\ref{collision:cells}.
\end{proof}

\subsection{Residue classes near a group of points}

We combine the preceding two estimates. We must allow two different
point classes to have many of the same incident line labels. We will
drop a short interval of exponents whenever a point class splits
into two classes which are both well represented nearby.

Retain the hypotheses and notation of Lemma~\ref{collision:cells}.
Let $P$ be the point set with the real disk upper bound, containing
all the groups $U$. For fixed $A,\gamma,\lambda>0$ let
$\mathcal T_U$ be any list of distinct triples
$t=(\mathfrak p,a,z)$ on the allowed layers, as in
Section~\ref{sec:budget}, satisfying
\[
 \begin{split}
 \#\{p\in P:\operatorname{dist}(p,U)\le A/r,\
                   p\bmod\mathfrak p^a=z\}&\ge\gamma s,\\
 b_t(U):=\nu_U\{\ell:\ell\text{ annihilates }z
                          \bmod\mathfrak p^a\}&\ge\lambda .
 \end{split}
\]
As before $w_t=\log q_{\mathfrak p}$. A class need only occur in
the indicated neighborhood. Its representatives need not belong to
$U$ itself.

\begin{lemma}\label{collision:nearby}
For sufficiently late inputs,
\[
                \sum_U |U|\sum_{t\in\mathcal T_U} w_t b_t(U)^2
                      \lesssim_{d,C,C_0,C_*} nE .
\]
The constant is independent of $A,B,\sigma,\gamma,\lambda$.
The dependencies on fixed height and degree bounds and the choice
of subsequence are as in Lemma~\ref{lem:budget}.
\end{lemma}

\begin{proof}
For a fixed group $U$ the indicated neighborhood contains at most
$C_{A,B}s$ points of $P$ by the disk upper bound. Fix a prime
$\mathfrak p$. Form the finite tree whose vertices are the listed
classes for this prime, all their prefixes, and the root of depth
zero. Depth means exponent. Each vertex other than the root has
at least $\gamma s$ representatives in the neighborhood. Incomparable
vertices have disjoint sets of representatives. Thus there are at
most $M=\max(1,\lceil C_{A,B}/\gamma\rceil)$ leaves and at most $M-1$
vertices with at least two children. Also every level has at most
$M$ vertices. The tree and these bounds are defined before making
any deletions.

Choose a fixed $\epsilon>0$ with $2M^2\epsilon\le\lambda/2$ and use
$h=h_{U,\mathfrak p}$ from Lemma~\ref{collision:cells} at mass
threshold $\epsilon$. For each vertex with two or more children,
of depth $d$, delete from the list for this prime all entries at
depths $d+1,\ldots,d+h$. The deleted contribution is at most
$M^2 h\log q_{\mathfrak p}$. Summed over primes and groups with the
weights $|U|$, this costs $o(nE)$ by Lemma~\ref{collision:cells},
since $M,\epsilon$ are fixed.

Consider the remaining list for this group and prime. If two
incomparable entries have last common ancestor at depth $d$,
both entries have depth at least $d+h+1$. Any line meeting both
conditions has a uniquely prescribed reduction modulo
$\mathfrak p^{h+1}$. For $d=0$, the two points are independent
modulo $\mathfrak p$, and we take their join modulo
$\mathfrak p^{h+1}$. For $d>0$, write their local lifts $X,X'$ with
the same unit coordinate normalized to one. Both $X$ and
$(X'-X)/\pi^d$ are annihilated modulo $\mathfrak p^{h+1}$, where
$\pi$ is a uniformizer. They are independent modulo $\mathfrak p$,
so again the reduction is unique. The exponent $h+1$ is allowed
since both entries reach it. The joint probability is therefore
less than $\epsilon$.

At this prime assign each line to a deepest remaining entry it meets, breaking ties
arbitrarily, and to all remaining prefixes of that entry. A line meeting $t$ fails to receive
$t$ only if it also meets an incomparable entry. There are at most $M$ minimal such entries,
since they are pairwise incomparable. Each has joint probability below $\epsilon$ with $t$.
Hence the assigned mass at $t$ is at least $b_t(U)-M\epsilon\ge b_t(U)/2\ge\lambda/2$.
Lemma~\ref{lem:budget} therefore gives
\[
                 \sum_{t\ {\rm remaining}} w_t b_t(U)^2\lesssim_{d,C,C_0,C_*} E .
\]
The estimate is uniform over the groups, by applying the lemma to
a worst group at each input. Summing with weights $|U|$ and adding
the deleted contribution proves the claim.
\end{proof}

\section{From short pairs to marked points}\label{sec:mark}

Use the set $P$ from Section~\ref{sec:join} after the disk bound, retaining the original
$L_0(p)\subseteq L(p)$ even where we omitted edges. Pass to a subsequence with $E=o(\log s)$ or
$\log s\le C_*E$ before choosing $B$.

\paragraph{1. Retain squares with many edges.}
Call the points of one $B/r$ square a block $V$. There are at least $c_0 B n s$ edges with
$c_0$ independent of $B$. Keep blocks containing at least $c_0 Bs|V|/2$ edges. They contain
$\gtrsim_j n$ points by the outdegree bound, and $c_0 Bs/2\le |V|\lesssim_j B^2s$ by simplicity
and the disk bound.

In each kept block rotate the center to the third axis at the distinguished real place and
apply $r^{-2/3}\operatorname{diag}(r,r,1)$. This preserves the determinant normalization and
multiplies all point norms in the block by at most $O_B(r^{-2/3})$. By
Lemma~\ref{endgame:choice} the new heights are at most $s^{1/3}e^{3E}$ for late inputs at fixed
$B$. The finite coordinates are unchanged.

\paragraph{2. Apply the two counts.}
Assign to each edge all agreeing layers $\pa^a$ over rational primes $p'>Q_N$. Their weight is
between $E/2$ and $6E$ by \eqref{join:window}.

If $E=o(\log s)$, use Lemma~\ref{fcrt:local} with $N=|V|\asymp_B s$ and \eqref{endgame:disc}.
Only $O_B(N)$ edges have joins through a given point, since each other source has just one
direction to it. If $\log s\le C_*E$, the height bound is $e^{(3+C_*/3)E}$. Choose $k$ from
Lemma~\ref{fcrt:large} before fixing $B$. From each source, a degree-$k$ curve contains
$O(k(B+s))$ targets. At most $k$ directions are components, with $O(B)$ targets each, and each
of the $O(s)$ other directions gives at most $k$ targets. Taking $B$ large and then $s$ large
makes this at most $c_0 Bs/8$, so the lemma applies.

In either case the popular agreements have total weight $\gtrsim_{j,B} s^2E$ in each kept block
for some fixed $\beta>0$. To bound the weight of the classes themselves, use
Lemma~\ref{lem:budget} in the original frames with group $V$ and lines $L(p)$, taking
$C_0\ge\max(6,C_j)$ to cover the height and layer bounds. In every block use the same list
of layers, the union of the layers assigned to edges anywhere in the graph. At each prime
with a popular class on this list in $V$, choose one such class of highest exponent.
Include all its prefixes. Assign each line every chosen condition it
meets. These form a chain per prime and each condition has mass at least $\beta$, since all
lines at a point of the chosen class meet it. Thus the total weight of these layers is
$O_\beta(E)$. There are at most $1/\beta$ popular classes per layer. The bounds are uniform by
considering a worst block at each input.

\paragraph{3. Record the assignments.}
For a layer $\pa^a$ used on some edge and a residue point $z$ put $t=(\pa,a,z)$, $w_t=\log
q_\pa$. Write $C_t$ for all points of $P$ reducing to $z$, and $B_t$ for the lines reducing
through $z$. Assign $t$ to every member of $C_t$ in every kept block where the class is
popular. Write $A_t\subseteq C_t$ for the assigned points and keep labels with
$A_t\ne\varnothing$. With $B$ now fixed,
\begin{equation}\label{mark:bounds}
 \sum_{t:p\in A_t} w_t\lesssim_{j,B} E,\qquad
 \sum_t w_t |A_t|\gtrsim_{j,B} nE,\qquad \sup_t |C_t|=o(n).
\end{equation}
The first bound follows from the weight estimate per block. For the second, divide
the edge sum by the maximum outdegree $O_B(s)$ and sum over the $\gtrsim_{j,B}n/s$
kept blocks. The third follows from Theorem~\ref{twostage:main} and
\eqref{endgame:bounds} since the residue characteristics grow. For each assigned pair $(p,t)$ a
disk centered at $p$ of radius $B_1/r$, with $B_1=2B$, contains the whole block, hence at least
$c_1s$ members of $A_t$ and at most $O_B(s)$ points altogether. We call it the marking disk.

\proofstep{6}{Comparing densities in real disks}
We now contradict $E\to\infty$. Start from the assigned pairs $(p,t)$ in \eqref{mark:bounds}.
Around each $p$ enlarge a disk until the proportion of points in $A_t$ reaches a chosen level.
We will show that the disks can be kept small and that each level makes a fixed contribution to
the same sum in Lemma~\ref{collision:nearby}.

\section{Two estimates for concentric disks}\label{sec:disk-labels}

Keep the points $P$ and the lines $L(p)$ from Section~\ref{sec:mark}, with $cs\le|L(p)|\le Cs$.
Recall that $A_t$ is the assigned subset of a full residue class $C_t$, and the lines of $B_t$
reduce to lines through its residue point. Define
\[
 b_t(p)=\frac{|L(p)\cap B_t|}{|L(p)|}.
\]
We use the same concentric disks $D^-\subset D$ as in Lemma~\ref{rev:chord}, choosing $\theta$
from the angular bound of Lemma~\ref{endgame:choice}. Write $k=|P\cap D|$. In the rest of this
step write $\mathcal B$ for the fixed bounds obtained through Section~\ref{sec:mark}, including
the chart and angular bounds. In particular $\mathcal B$ is independent of the density levels
and the deletion parameters.

\subsection{A lower bound for line incidences}

Fix any $P'\subseteq P$ and $0<\eta<1$. Apply Lemma~\ref{rev:chord} with $\tau=\eta$ and
$A_0=1$. Let $Z$ consist of the points outside $P'$ and the points in $P'$ with more than
$cs/2$ bad incidences. Thus
\begin{equation}\label{disk:bad-points}
 |Z|\le |P\setminus P'|+4\eta n/c .
\end{equation}
Whenever $k\ge s$, each point of $(P\cap D^-)\setminus Z$ has $\gtrsim_{\mathcal B} s$
prescribed lines each carrying $\gtrsim_{\mathcal B}\eta\sqrt{k/s}$ prescribed incidences in
$P'\cap D$.

Suppose $k\ge s$ and $u=|(A_t\cap D^-)\setminus Z|\ge c's$ with $c'>0$ fixed. All those lines
at these $u$ points belong to $B_t$. Szemerédi--Trotter gives $\gtrsim_{\mathcal B,c'}\sqrt
u\,s^{3/2}$ distinct such lines, as in the chord proof. Counting their incidences in the larger
disk and using $|L(p)|\le Cs$ gives
\begin{equation}\label{disk:sqrt}
            \sum_{p\in P'\cap D} b_t(p)\gtrsim_{\mathcal B,c'}\eta\sqrt{ku}.
\end{equation}

\subsection{A fourth-power bound for a residue class}\label{sec:local-class}

We need to know how many points of a thin residue class can lie outside the exceptional set $Z$
from \eqref{disk:bad-points}. The power four matters. In Section~\ref{sec:localize} summing the
populations of the disks will cost three powers of the reciprocal density.

\begin{lemma}\label{local:class}
Fix $P'\subseteq P$ at each input and $0<\eta<1$, and use the resulting $Z$ of
\eqref{disk:bad-points}. Consider any injective realization of the prescribed incidences over a
finite extension of $\Q_{p'}$, in any projective coordinates. Let $A$ consist of all points in
one projective residue class modulo $\pi^e$ for a uniformizer $\pi$ and $e\ge1$. For disks $D$
put $k=|P\cap D|$. If $p'\to\infty$, $k/s\to\infty$ and $|A\cap D|\le\alpha k$ for a fixed
$0<\alpha\le1$, then
\[
   |(A\cap D^-)\setminus Z|/k\le C_0\eta^{-6}\alpha^4+o(1).
\]
Here $C_0$ depends only on the degree and direction bounds, and the error tends to zero with
$\eta,\alpha$ fixed.
\end{lemma}
\begin{proof}
Put $H=\sqrt{k/s}$ and $M=Hs^2$. Thus $k=H^2s$ and $ks=MH=(kM)^{2/3}$. First we show that the
lines carrying many points outside $A$ contribute negligibly on $A$. We then apply the real
incidence bound twice.

\paragraph{Lines with many incidences outside the class.}
We prove a fact about the arithmetic labels in one disk. Fix $u>0$. Among the incidences based
in $A\cap D$, those whose lines
carry at least $uH$ prescribed incidences based in $(P\setminus A)\cap D$
number $o(ks)$. The proof applies to every choice of $u$ fixed before
taking the input limit.

Otherwise restrict to a subsequence where there are at least
$\epsilon ks$ such incidences for a fixed $\epsilon>0$.
They involve at most $k$ points and at most $CM/u$ lines, by the
point degree bound on all of $P\cap D$. By Szemerédi--Trotter
they involve $\gtrsim_{\epsilon,u,C} k$ points and
$\gtrsim_{\epsilon,u,C} M$ lines. Indeed the linear terms are
$o(ks)$ and $(kM)^{2/3}=ks$. Apply Lemma~\ref{lem:weights} and
Theorem~\ref{twostage:main} anew to this sequence of graphs, keeping
only these incidences. Their parameters on the two sides are comparable
to $H$ and $s$, respectively, so both tend to infinity. Choose a
sufficiently large \emph{fixed} stage in this application. After
the prescribed restriction and normalization we have a probability
law on these incidences with each incidence of mass $O_{\epsilon,u,C,j}(1/(ks))$.
In a semistable frame for the restricted graph, the point marginal
on each residue line, and the line marginal on each residue pencil
and on each individual residue line label, are all $o(1)$ uniformly,
since $p'\to\infty$. These statements use the new stage and frame
only for the present contradiction.

Write $T$ for the change from the new point coordinates to the original
ones. Compose on the left with an integral unimodular matrix taking the
original class to $[0:0:1]$ modulo $\pi^e$. Scale $T$ to be integral
with at least one unit entry. Each of its first two rows is divisible
by $\pi^e$. Indeed for every supported point with primitive lift $X$
in the new frame, each of the first two entries of $TX$ is divisible
by $\pi^e$, even if $TX$ is imprimitive. A row of smaller valuation
would give, on division by its common power of $\pi$ and reduction,
a residue line carrying all the supported points. This contradicts
the new spread bound. Hence the third row reduces to a nonzero row,
defining a residue line $h$. Every point of $P\setminus A$ reduces
into $h$ in the new frame. Otherwise the third entry of $TX$ would be
a unit, putting the point in the original class.

Omit lines reducing to $h$, of mass $o(1)$. The remaining mass accounts for
$\gtrsim_{\epsilon,u,C,j} ks$ incidences by the individual incidence bound. Thus
$\gtrsim_{\epsilon,u,C,j} M$ lines remain by Szemerédi--Trotter. Each has mass
$\gtrsim_{\epsilon,u,C,j}1/M$ by the marginal floors in Step 2, so only $o(M)$ reduce through
any one residue point.

For each retained line $\ell$ its reduction meets $h$ at a unique
residue point $z_\ell$. Every prescribed incident point outside $A$
reduces to $z_\ell$. Partition the retained lines by $z_\ell$ and
the points of $(P\setminus A)\cap D$ by their reductions. If the
matching classes have sizes $m_z,k_z$, respectively, then
$\max_z m_z=o(M)$. Applying Szemerédi--Trotter to corresponding
classes, their total incidences are at most
\[
  O\left( k+CM/u+\sum_z (k_z m_z)^{2/3}\right)
  \lesssim_{u,C} k+M+k^{2/3}\left(\sum_z m_z^2\right)^{1/3}
  =o(ks).
\]
This contradicts the lower bound $uH$ for each of the retained lines
and proves the fact.

\paragraph{Two applications of Szemerédi--Trotter.}
Pass to a subsequence along which $|(A\cap D^-)\setminus Z|/k$ tends to its upper limit
$\gamma$. Suppose $\gamma>0$. By the chord estimate preceding \eqref{disk:sqrt}, each of these
points has $\gtrsim_{\mathcal B} s$ lines carrying at least $b\eta H$ prescribed incidences in
$P'\cap D$, with $b>0$ fixed. Apply the preceding fact with $u=b\eta/2$. There remain
$\gtrsim_{\mathcal B}\gamma ks$ incidences on lines carrying at least $uH$ points of $A\cap D$.

Let $M'$ be the number of these lines. Since $M'\le CM/u$ and $H,s\to\infty$, the linear terms
in Szemerédi--Trotter are $o(ks)$. Applied to the $\le 2\gamma k$ points outside $Z$ and these
lines, the bound gives
\[
 \gamma ks\lesssim_{\mathcal B}(\gamma k M')^{2/3},\qquad
 M'\gtrsim_{\mathcal B}\sqrt\gamma\,M.
\]
On the other hand the rich-line bound on all of $A\cap D$ gives
\[
 M'\lesssim_{\mathcal B}\frac{(\alpha k)^2}{(uH)^3}+\frac{\alpha k}{uH}
     \lesssim_{\mathcal B}\alpha^2\eta^{-3}M+o(M).
\]
Combining the bounds and squaring proves the lemma.
\end{proof}

\section{Keeping the disks small}\label{sec:localize}

We will enlarge a disk centered at an assigned point $p$ until the proportion of points in
$A_t$ drops to a prescribed level. For many assigned pairs $(p,t)$ we need all these disks to
have radii at most $R_0/r$. The number $R_0$ may depend on the levels, but the fraction of
pairs we keep, measured by weight, must be independent of them.

\paragraph{1. Choose the centers and the mesh.}
Fix $c_4>0$ so that the total weight in \eqref{mark:bounds} is at least $2c_4nE$. Keep only centers satisfying
\begin{equation}\label{mark:density}
 c_2 n u^2\le |P\cap B(p,u)|\lesssim_{\mathcal B} n u^2
                     \qquad (1/r\le u\le 1).
\end{equation}
The upper bound follows by covering with $O(r^2u^2)$ disks of radius $1/r$. For each center
failing the lower bound choose a witnessing disk. The Besicovitch covering lemma gives a
subfamily of bounded overlap covering these centers. Its total area is bounded, so there are
only $O(c_2 n)$ such points. Choose $c_2>0$ small enough to lose weight at most $c_4 nE/4$ by
\eqref{mark:bounds}.

Partition the chart into half-open squares of side $1/r$. Let $U$ denote the points in a square
and $P'$ the union of the groups $U$ with $|U|\ge\sigma s$. At most $O(\sigma n)$ points are
omitted. Use \eqref{disk:bad-points} once for this $P'$ with parameter $\eta$, and exclude
centers in $Z$. The loss is at most $c_4nE/4$ for all sufficiently small fixed $\sigma,\eta$.
Choose them small enough also for Section~\ref{sec:conclusion}, independently of the number of
levels. All densities still use the original $P$, $A_t$ and $C_t$.

\paragraph{2. Enlarge the disk in fixed steps.}
For each surviving pair $(p,t)$ start with its marking disk of radius $B_1/r$, taking
$B_1\ge1$. Multiply the radius successively by $1/\theta$ while it stays at most one. Thus the
predecessor of any enlarged disk $D$ is exactly $D^-$. For $S=A_t$ or $C_t$ and any fixed level
$\alpha$ below the initial density, let $D$ be the first disk with $|S\cap D|\le\alpha k_D$,
where $k_D=|P\cap D|$. This disk exists for late inputs, since the last radius is at least
$\theta$ and $\sup_t|C_t|=o(n)$. We have
\begin{equation}\label{mark:exit}
 c_1s\le |S\cap D^-|,\qquad
 \alpha k_D\ge |S\cap D|\ge |S\cap D^-|
        >\alpha k_{D^-}\gtrsim_{\mathcal B,c_2}\alpha k_D .
\end{equation}
Indeed $D^-$ contains the marking disk, and \eqref{mark:density} compares the two populations.

\paragraph{3. Bound the radii for full classes.}
Fix $J$ levels $\alpha_i=\alpha_*4^{-i}$, $0\le i<J$, with $\alpha_*>0$ below both $c_1$ and
the uniform initial density. First use $S=C_t$ at a still smaller level
$0<\alpha<\alpha_{J-1}$. Constants in what follows can depend on the fixed geometric and
marking bounds, independently of $J,\alpha,\sigma,\eta$. The input size required may depend on
all of them.

We claim that, for $\alpha$ sufficiently small in terms of $\eta$
and the fixed constants, the weight of pairs with exit radius above
$R_0/r$ is at most $c_4 nE/2$ for some fixed $R_0$ and all late inputs.
Otherwise along a subsequence there are such pairs of weight at least
$c_4 nE/2$ with radii at least $R_N/r$, where $R_N\to\infty$.
For each $t$ choose a subfamily $\mathcal D_t$ of these disks so that the \emph{inner disks}
$D^-$ cover the centers with bounded overlap, by the Besicovitch covering lemma. By
\eqref{mark:density},
$k_D/s\to\infty$ uniformly. Lemma~\ref{local:class} gives
\[
       |(C_t\cap D^-)\setminus Z|
       \le (C\eta^{-6}\alpha^4+o(1))k_D
             \qquad(D\in\mathcal D_t),
\]
uniformly by taking a worst disk at each input. Each covered center
lies in this set for its label.

To sum the estimate with the required dependence on $\alpha$, we
prove
\begin{equation}\label{mark:area}
      \sum_t w_t\sum_{D\in\mathcal D_t} k_D
                         \lesssim_{\mathcal B,c_2} \alpha^{-3} nE .
\end{equation}
A disk $D$ of radius $u$ in the family meets $O(1+r^2u^2)=O(k_D/s)$ squares by
\eqref{mark:density}. By \eqref{mark:exit} there are $\gtrsim_{\mathcal B,c_2}\alpha k_D$
points of $C_t$ in $D^-$. At least half lie in squares with $|C_t\cap U|\ge c_3\alpha s$, for a
sufficiently small fixed $c_3>0$. Put
$\mathcal T_U=\{t:|C_t\cap U|\ge c_3\alpha s\}$. Summing and using
bounded overlap at each point for each $t$ gives
\[
   \alpha\sum_t w_t\sum_{D\in\mathcal D_t} k_D
        \lesssim_{\mathcal B,c_2} \sum_U\sum_{t\in\mathcal T_U} w_t |C_t\cap U| .
\]
Here we use every mesh square, including those omitted from $P'$.

For $\mathcal T_U\ne\varnothing$ we have $c_3\alpha s\le |U|\lesssim_{\mathcal B,c_2} s$.
At each prime represented in $\mathcal T_U$ choose one class at the
largest exponent $h_\pa$ and take all its prefixes. Assign each line
every chosen condition it meets. At a prime these form a single chain,
and each has assigned probability $\gtrsim_{\mathcal B,c_2}\alpha$ under $\nu_U$ using
$L(p)$, since all lines at the points in the chosen class meet it.
Hence Lemma~\ref{lem:budget} gives
\[
                \sum_\pa h_\pa\log q_\pa\lesssim_{\mathcal B,c_2}\alpha^{-2} E .
\]
The constant is independent of $\alpha$ and the estimate holds
uniformly over the squares for each fixed $\alpha$. At any one layer
the sets $C_t\cap U$ are disjoint. Therefore the inner sum over
$\mathcal T_U$ is at most $|U|$ times this last bound.
Summing over $U$ proves \eqref{mark:area}.

The weight of the covered centers is now at most
$(C'\eta^{-6}\alpha+o(1))nE$ for fixed $\alpha$. Choosing $\alpha$
small enough that $C'\eta^{-6}\alpha<c_4/4$ gives the contradiction
and proves the claim.

\paragraph{4. Return to the assigned sets.}
For the remaining pairs let $D(p,t,i)$ be the first disk with $S=A_t$ and level $\alpha_i$ in
part 2. Its radius is at most $R_0/r$ since $A_t\subseteq C_t$ and $\alpha<\alpha_i$. These
pairs carry weight at least $c_4 nE$, independently of $J$.

\section{Summing over the density levels}\label{sec:conclusion}

Keep $\sigma,\eta$ fixed independently of $J$. Use as groups $U$ the mesh squares making up
$P'$. We will obtain a lower bound of order $J nE$ for a quantity bounded by $O(nE)$ in
Lemma~\ref{collision:nearby}. All implicit constants here are independent of $J$. The
neighborhood radius and the reciprocal of the minimum line probability may grow with $J$.

\paragraph{1. Recover line incidences at one level.}
For a given label $t$, discard a center if for some $i$ more than half of the points of $A_t$
in the inner disk $D(p,t,i)^-$ lie in $Z$. Choose one offending inner disk per such center and
cover the centers by a subfamily of bounded overlap. The loss is $O(|A_t\cap Z|)$ centers
because they belong to $A_t$. Summing with weights costs $O(E|Z|)$ by \eqref{mark:bounds}. Thus
for sufficiently small $\sigma,\eta$ we retain weight at least $c_4 n E/2$, independently of
$J$.

Fix $t,i$, let $\alpha=\alpha_i$ and take a remaining $D=D(p,t,i)$. By \eqref{mark:exit} we
have $k_D\ge c_1s/\alpha\ge s$, and $|(A_t\cap D^-)\setminus Z|$ is at least $c_1s/2$ and
$\gtrsim_{\mathcal B,c_2,\eta}\alpha k_D$. Hence \eqref{disk:sqrt} gives
\[
           \sum_{q\in P'\cap D} b_t(q)\ge c_5\sqrt\alpha\, k_D .
\]
The constant $c_5>0$ is independent of $J$. The union of the groups meeting $D$ has size at
most $C_5 k_D$ with $C_5$ independent of $J$. Indeed if $u$ is its radius, the number of mesh
squares touched is $O(1+r^2u^2)$, each has $O(s)$ points, and $k_D\gtrsim_{\mathcal B,c_2,\eta}
s+n u^2$ by the initial marking and \eqref{mark:density}.

Write $f_t(q)$ for the mean of $b_t$ in the group containing $q\in P'$. In the last displayed
sum the contribution where $f_t(q)<c_6\sqrt\alpha$, for $c_6=c_5/(2C_5)$, is at most
$c_5\sqrt\alpha k_D/2$ by summing over the whole groups. Hence
\[
 \sum_{q\in P'\cap D} b_t(q)
       \mathbf1_{\{f_t(q)\ge c_6\sqrt\alpha\}}
       \gtrsim_{\mathcal B,c_2,\eta} \sqrt\alpha\,k_D
       \ge |A_t\cap D|/\sqrt\alpha .
\]
Each group meeting $D$ has at least $c_1s$ representatives of the full class $C_t$ within
distance $2R_0/r$, by \eqref{mark:exit}. Call the set of labels satisfying this last proximity
condition at $U$ the list $\mathcal S_U$. For each $t$ cover its remaining centers by a
bounded-overlap subfamily of the \emph{outer disks} $D$ at this level. Sum, counting overlap
only on points in the original disks. Multiply by $w_t$ and sum over $t$. Writing $U(q)$ for
the group of $q$, we obtain
\[
  \sqrt\alpha\sum_{q\in P'}\ \sum_{t\in\mathcal S_{U(q)}}
          w_t\, b_t(q)\mathbf1_{\{f_t(q)\ge c_6\sqrt\alpha\}}
          \gtrsim_{\mathcal B,c_2,\eta} n E .
\]
\paragraph{2. Sum over all levels.}
Now sum over the $J$ thresholds. For each $q,t$ the sum of the included values of $\sqrt\alpha$
is at most $2f_t(q)/c_6$ by geometric decay. Values of $f_t(q)$ below $c_6\sqrt{\alpha_{J-1}}$
never contribute. Regrouping over $U$ gives
\[
 J n E\lesssim_{\mathcal B,c_2,\eta}
   \sum_U |U|\sum_{\substack{t\in\mathcal S_U\\
                  f_t(U)\ge c_6\sqrt{\alpha_{J-1}}}}
                       w_t\, f_t(U)^2 ,
\]
where $f_t(U)$ is the constant value in $U$. The implicit constant is independent of $J$.

\paragraph{3. Apply the upper bound.}
We verify the hypotheses of Lemma~\ref{collision:nearby}. Use $Q=Q_N$ and $C_0\ge\max(6,C_j)$
in the allowed layers of Section~\ref{sec:global-line-collisions}. A prime ideal with norm at
least $Q_N$ has residue characteristic at least $Q_N^{1/d}$. Every label in use is on an
allowed layer. For $\mathcal L_0$ take all the retained lines of the full fixed-stage graph of
excess at most $C_j E$ as in Lemma~\ref{endgame:choice}. Each has $\gtrsim_j r$ point neighbors
in that full graph by the marginal floor and the incidence bound. There are $\gtrsim_j m$ such
lines by the positive incidence mass of the low sets. Their line labels modulo any allowed
prime have maximal relative frequency $o(1)$ by Theorem~\ref{twostage:main} and the marginal
floor. The point cap and real angle hypothesis in Lemma~\ref{collision:cells} concern the
groups and the points used in them. They hold for the current $P$ and $L(p)$, by
Theorem~\ref{heat:main} and Lemma~\ref{endgame:choice}. The full graph supplies the rich-line
hypothesis of Lemma~\ref{collision:global}, which need not use the smaller point set. By
definition $f_t(U)=\nu_U(B_t)$. Thus Lemma~\ref{collision:nearby} bounds the last display's
right hand side by $C_6 nE$ for all sufficiently late inputs, with $C_6$ independent of $J$.
Here the lower threshold for $\nu_U(B_t)$ and the neighborhood multiplier $2R_0$ can depend on
$J$, as can the input size threshold. Choosing $J$ large before taking that limit gives the
contradiction.

It follows that the excess cutoff is bounded above along a subsequence at the fixed stage. The
two low sets have bounded normalized heights and bounded field discriminant by
\eqref{endgame:disc}. It remains to convert these data to the prescribed boxes.

\proofstep{7}{The two projective boxes}
It remains to pass from bounded heights to the exact products of the six side lengths. We
construct a basis for the field, choose compatible lattices of point and line coordinates and
impose one congruence to make room for rounding the widths.

\section{Lattices and the six side lengths}\label{endgame:boxes}

We prove the final implication with the product normalization of the
local matrices used in Section~\ref{endgame:heights}. Suppose the points
and lines over $F$ of heights
\[
            H(p)\le C_H n^{1/3},\qquad H^*(\ell)\le C_H m^{1/3}
\]
support at least $cT^2$ incidences, where $c>0$, $C_H<\infty$ are fixed.
As in Section~\ref{endgame:heights}, $n,m$ are the original sizes,
$d=[F:\Q]$ is fixed and $D=|\operatorname{disc} F|$ is bounded. Write $(X_1,X_2,X_3)=(X,Y,Z)$ and $(A_1,A_2,A_3)=(A,B,C)$
for the side lengths we seek. Constants in this section may depend on $c,C_H$ and the bounds for $d,D$.
The coefficient bounds below will be uniform in the auxiliary prime $p_0$.

\paragraph{1. Choose a basis for the field.}
Fix an integral basis $\Lambda$ of $\OO_F$ with all conjugates of
its elements bounded. Such a choice is uniform by Hermite's finiteness
theorem \cite[Theorem~8.43]{Milne}, since there are only finitely many fields up to isomorphism
with these bounds. Thus the integer multiplication constants of
$\Lambda$ are bounded, and the absolute values of the coefficients of
any $z\in\OO_F$ in this basis are at most a fixed constant times the
maximum modulus of its archimedean conjugates. This last assertion
also follows from the inverse matrix of the embeddings. Use the
distinguished real embedding to obtain a real $K$-nice basis for every sufficiently large $K$.

\paragraph{2. Choose integral lifts.}
Let $\Gamma$ be the $\OO_F$-module of vectors $v\in F^3$ with
$M_wv\in\OO_w^3$ at every finite place $w$. Write $\Gamma^*$ for
the corresponding module using $M_w^{-\mathsf T}$. These modules
pair into $\OO_F$. Their localizations after completion are the
specified full local lattices. Indeed one can sandwich the finite
conditions between $b\OO_F^3$ and $b^{-1}\OO_F^3$ for an integer $b$,
then use the Chinese remainder theorem on the finite quotient.
In archimedean space, with real and imaginary parts as real coordinates,
put
\[
 \|v\|=\max_{w\mid\infty}\|M_wv\|_2,\qquad
 \|y\|_* =\max_{w\mid\infty}\|M_w^{-\mathsf T}y\|_2 .
\]
In the transformed coordinates the covolume of $\Gamma$ is
$(2^{-r_2}\sqrt D)^3$, where $r_2$ counts complex places. In fact the
finite index factors relative to $\OO_F^3$ are
$|\det M_w|_w^{d_w}$, and the archimedean transformation contributes
the product of the same factors at infinity. Their product over all
places is one.

Each retained point admits a lift $v\in\Gamma$ with
$\|v\|\lesssim_{d,D,C_H} n^{1/(3d)}$. To see this, start with a lift $x$
and consider the fractional ideal of $a\in F$ for which $ax\in\Gamma$.
Its norm is $\prod_{w\nmid\infty}\|M_wx\|_w^{d_w}$. By Minkowski's
convex body theorem there is a nonzero such $a$ with
$|a|_w\le R/\|M_wx\|_w$ at infinity, taking
$R^d=C_d\sqrt D H([x])$ with a sufficiently large degree-dependent
constant $C_d$. Indeed the scalar lattice has covolume
$2^{-r_2}\sqrt D$ times the ideal norm. Taking $v=ax$ gives the
claimed bound and also
\[
 \prod_{w\nmid\infty}\|M_wv\|_w^{-d_w}
       =\frac{\prod_{w\mid\infty}\|M_wv\|_w^{d_w}}{H([x])}
       \le C_d\sqrt D .
\]
Fix one lift for each point. In the same way fix line lifts
$y\in\Gamma^*$ with $\|y\|_*\lesssim_{d,D,C_H} m^{1/(3d)}$ and the same estimate
for their finite factors.

\paragraph{3. Impose a common congruence.}
Choose a large rational prime $p_0>C_d\sqrt D$. Its exact size will
be fixed below. At every prime over $p_0$ the transformed line lifts
are primitive, since otherwise their product of reciprocal finite
factors would be at least $p_0$. There are $p_0^{3d}$ residue classes
modulo $p_0\Gamma^*$, so one class $y_0+p_0\Gamma^*$ accounts for at
least $cT^2/p_0^{3d}$ incidences. Keep just these incidences and set
\[
        \Gamma_1=\{v\in\Gamma:y_0^{\mathsf T}v\in p_0\OO_F\}.
\]
The index of $\Gamma_1$ in $\Gamma$ is $p_0^d$. Indeed the linear
map to $\OO_F/p_0\OO_F$ is onto by primitivity at every prime above
$p_0$ and the Chinese remainder theorem, including any prime powers
in the factorization of $p_0\OO_F$. The point lifts in the selected
incidences all belong to $\Gamma_1$. Their line lifts divided by $p_0$
pair integrally with all of $\Gamma_1$.

\paragraph{4. Choose three independent vectors.}
Choose $v_i\in\Gamma_1$ for $1\le i\le3$ successively, minimizing
$\rho_i=\|v_i\|$ outside the $F$-span of the earlier choices.
Put $V=(v_1,v_2,v_3)$ and $J=[\Gamma_1:V\OO_F^3]$.
The $((i-1)d+1)$-st ordinary successive minimum of this lattice in
real dimension $3d$ is at least $\rho_i$. Indeed the vectors strictly
shorter than $\rho_i$ lie in a space of real dimension at most
$(i-1)d$ in the simultaneous embedding. Minkowski's second theorem \cite[Chapter~VIII, Theorem~V]{Cassels}
therefore gives $\prod_i\rho_i^d\lesssim_{d,D,C_H} p_0^d$. Comparing covolumes,
\[
 Jp_0^d=\prod_{w\mid\infty}|\det(M_wV)|_w^{d_w}
       \le\prod_i\rho_i^d\lesssim_{d,D,C_H} p_0^d.
\]
In particular $J\lesssim_{d,D,C_H}1$ and $\prod_i\rho_i\asymp p_0$.
At every archimedean place
$|\det(M_wV)|_w\gtrsim_{d,D,C_H}\prod_i\rho_i$, since the reverse inequality
holds separately at every place in this product.

For each retained incidence with lifts $v,y$ use the new columns
\[
                 u=JV^{-1}v,\qquad z=V^{\mathsf T}y/p_0 .
\]
Both are integral, by the definition of $J$ and the preceding
pairing property. By Cramer's rule and the bounds on the chosen
lifts, the coefficients of $u_i,z_i$ in $\Lambda$ have absolute
values at most
\[
 B_0 n^{1/(3d)}/\rho_i,\qquad B_0 m^{1/(3d)}\rho_i/p_0
\]
respectively, with a fixed $B_0$ independent of $p_0$.

\newpage
\paragraph{5. Obtain the exact widths.}
Write $U=(\rho_1\rho_2\rho_3)^{1/3}$ and set
\[
 X_i=n^{1/3}(U/\rho_i)^d,\qquad
 A_i=m^{1/3}(\rho_i/U)^d .
\]
Then $\prod_i X_i=n$, $\prod_i A_i=m$, and $X_iA_i=T$ for all $i$.
Since $U\asymp p_0^{1/3}$, we can fix $p_0$ so large that
$B_0\le U$ and $B_0 U\le p_0$ uniformly. Thus the two bounds for the coefficients become
\[
 B_0 n^{1/(3d)}/\rho_i\le X_i^{1/d},\qquad
 B_0 m^{1/(3d)}\rho_i/p_0\le A_i^{1/d}.
\]
The congruence leaves at least $c p_0^{-3d}T^2$ incidences, whereas points on a
line or lines through a point account for at most $n+m=o(T^2)$. Thus for all
sufficiently late inputs the retained point and line columns each span $\R^3$.
Each coordinate is therefore nonzero on some column on its side. At least one
integer coefficient of that coordinate has absolute value at least one, which
forces $X_i,A_i\ge1$ for every $i$. In particular, for every retained incidence,
\[
 u\in G_X(\Lambda)\times G_Y(\Lambda)\times G_Z(\Lambda),\qquad
 z\in G_A(\Lambda)\times G_B(\Lambda)\times G_C(\Lambda).
\]

\paragraph{6. Return to the original configuration.}
Work first in the orientation used to construct the boxes. Let $R\in\GL_3(\R)$
carry the given drawing to the field coordinates in the
distinguished real embedding. In those coordinates the lifts satisfy
$[v]=[Vu]$ and $[y]=[V^{-\mathsf T}z]$. Set $M=R^{-1}V$. Since
$M^{-\mathsf T}=R^{\mathsf T}V^{-\mathsf T}$, the corresponding point and line in
the given drawing are $[Mu]$ and $\ell_{M^{-\mathsf T}z}$, respectively.
If we applied duality, interchange the two triples of widths and replace $M$ by
$M^{-\mathsf T}$. This restores the original roles of points and lines.

\paragraph{7. Count points, lines and incidences.}
Let $\cP',\cL'$ consist of \emph{all} members of the original sets represented
by the two boxes. Every incidence retained by the congruence modulo $p_0$
belongs to $\cP'\times\cL'$. Since $p_0$ and $d$ are fixed, we have
\[
 c_0T^2\le I(\cP',\cL')
 \le C_{\rm ST}\big((|\cP'|\,|\cL'|)^{2/3}+n+m\big),
 \qquad c_0=c\,p_0^{-3d}>0,
\]
where the upper bound is Szemerédi--Trotter \cite{ST}. Since
$(n+m)/T^2=1/s+1/r\to0$, for all sufficiently late inputs
\[
 \frac{|\cP'|}{n}\,\frac{|\cL'|}{m}
 \ge \left(\frac{c_0}{2C_{\rm ST}}\right)^{3/2}.
\]
Each fraction is at most one, so the same lower bound holds for each separately.

The degree and the multiplication constants of $\Lambda$ are bounded on the
subsequence. As $K\to\infty$, eventually $\Lambda$ is $K$-nice and $1/K$ is at most
both $c_0$ and $(c_0/(2C_{\rm ST}))^{3/2}$. Since $T^2=m^{2/3}n^{2/3}$,
all three inequalities in the theorem hold for this same $K$, contradicting the
choice of counterexamples.\hfill$\square$

\clearpage
\markright{References}
\phantomsection
\end{document}